\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt,headsep=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,array,enumitem,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksdepth=3,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Unsplittable Flow Rounding and Weighted Discrepancy},
 pdfauthor={Naveen Garg, Siyue Liu, R. Ravi, Victor Reis, Mohit Singh},
 pdfsubject={Two-sided unsplittable flow rounding and weighted discrepancy}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\setlist{topsep=4pt,parsep=0pt,itemsep=3pt,leftmargin=2em}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}{1.6ex plus .4ex minus .2ex}{-.65em}{\normalfont\normalsize\bfseries}}
\makeatother
\begin{document}
\hypersetup{pageanchor=false}
\thispagestyle{empty}
\begingroup
\centering
\setlength{\parskip}{0pt}
\vspace*{26.2944pt}
{\LARGE Unsplittable Flow Rounding and Weighted Discrepancy\par}
\vspace{25pt}
{\large
 Naveen Garg\textsuperscript{a}\kern.084bp\quad
 Siyue Liu\textsuperscript{b}\quad
 R.~Ravi\textsuperscript{b}\\[4pt]
 Victor Reis\textsuperscript{c}\quad
 Mohit Singh\textsuperscript{d}\par}
\vspace{41pt}

\small
\hbox to \linewidth{\hfil\kern.31bp\textbf{Abstract}\hfil}\par
\vspace{6.25pt}
\hspace*{.54597bp}\begin{minipage}[t]{5.75in}
\setlength{\parindent}{14.43598bp}
\setlength{\parskip}{0pt}
\setlength{\abovedisplayshortskip}{0pt}
\setlength{\belowdisplayshortskip}{6pt}
Let a single source supply $k$ demands of size at most one through a flow with acyclic support.
Morell and Skutella conjectured the existence of an \emph{unsplittable flow} that routes each demand on a single path while changing the
flow on every arc by at most one.  B\'erczi,
Liu, Reis and Tarnawski disproved that conjecture. We show the existence of an unsplittable flow which differs on each arc by at most $O((\log\log k)^{7/2})$ from the original flow. Whether a constant suffices remains open.

We also show that the worst column-weighted discrepancy of totally unimodular matrices
with $n$ columns is within a constant factor of that of two permutations with common weights in
$[0,1]$, which is a special case of the unsplittable flow problem. We then show that both are upper bounded by $O((\log\log n)^{7/2}/\log\log\log n)$. When each column may have a different weight in
each permutation, we obtain an upper bound of $O((\log\log n)^5/(\log\log\log n)^2)$.
\end{minipage}\par
\vspace{35.744pt}

\hspace*{.54597bp}\begin{minipage}[t]{5.75in}
\textbf{AI disclosure.}\enspace This research draft was developed after a series of conversations with\linebreak
\mbox{GPT-6 Astra} through \mbox{GPT-6.3 Astra} from September to December 2026. The authors will\linebreak
work on producing a human-written version.
\end{minipage}\par

\vfill
\raggedright
\hrule
\vspace{7pt}
\textsuperscript{a}\kern.0162bp\ Indian Institute of Technology Delhi. \texttt{naveen@cse.iitd.ac.in}\\
\textsuperscript{b} Tepper School of Business, Carnegie Mellon University. \texttt{\{siyueliu,ravi\}@andrew.cmu.edu}\\
\textsuperscript{c} Microsoft Research, Redmond. \texttt{victorol@microsoft.com}\\
\textsuperscript{d} Georgia Institute of Technology. \texttt{mohit.singh@isye.gatech.edu}\par
\vspace*{-3.2778pt}
\endgroup
\clearpage
\hypersetup{pageanchor=true}
\pagenumbering{roman}
\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup
\clearpage
\pagenumbering{arabic}
\pagestyle{fancy}

\section{Introduction}\label{sec:1}

In single-source unsplittable flow (SSUF), a source $s$ supplies demands $0<d_i\le 1$ at
terminals $t_i$, $i\in[k]$. We are given a nonnegative flow $x$ with acyclic support in a
finite directed multigraph. We seek one path $P_i$ from $s$ to each $t_i$ in this support.
Writing $\partial$ for inflow minus outflow, the given balances and the resulting load are
\[
  \partial x=\sum_{i=1}^k d_i(\mathbf 1_{t_i}-\mathbf 1_s),
  \qquad y=\sum_{i=1}^k d_i\mathbf 1_{P_i}.
\]
Terminals may coincide or have outgoing arcs. We take $P_i$ empty if $t_i=s$.

Dinitz, Garg and Goemans \cite{DGG99} showed that $y_e\le x_e+1$ on every arc is
always possible. This leaves room for a large loss on one arc. For example, split each of
$k$ unit demands equally between a private direct arc and a path through a shared arc.
Routing everything directly adds only $1/2$ to each direct load and loses $k/2$ on the shared arc.

Morell and Skutella \cite[Theorems 3--5]{MS22} proved the reverse bound $y_e\ge x_e-1$
for a possibly different routing. They obtained both bounds at once for demands forming
a divisibility chain, and $x_e/2-1\le y_e\le 2x_e+1$ in general. Their conjecture that
$\|y-x\|_\infty\le 1$ always suffices \cite[Conjecture 1]{MS22} was disproved by
B\'erczi, Liu, Reis and Tarnawski \cite[Section 7]{BLRT26} who constructed a flow for which any rounding incurs error approaching 9/8 on some arc. Whether a constant suffices in general remains open.

\begin{theorem}[Two-sided flow rounding]\label{thm:1.1}
There are paths $P_i$ in the positive support of $x$ with
\[
                 \|y-x\|_\infty\le C(\log\log k)^{7/2}.
\]
For any given nonnegative arc costs $c$, we may also require $c^\top y\le c^\top x$.
\end{theorem}

The constant is absolute. In particular the bound is independent of the network size and
the smallest demand. Section~\ref{sec:4.11} gives a distribution on such bounded-error routings with
mean load $x$. We use natural logarithms unless indicated and take iterated logarithms to be at least one.

\paragraph{Previous bounds.}
Garg, Liu, Ravi, Reis and Singh \cite{GLRRS} and Kumar and Swamy
\cite[Theorems 4.5 and 4.6]{KS26} independently gave polynomial-time algorithms with
two-sided error $O(\log k)$ and cost preservation. For planar DAGs, Traub, Vargas Koch and
Zenklusen \cite[Theorems 1.7 and 1.8]{TVZ23} obtained error one, or two with costs.
For series-parallel digraphs, Majthoub Almoghrabi, Skutella and Warode
\cite[Theorem 2]{MSW24} decomposed the flow into unsplittable loads of error below one,
even with multiple sources.

\paragraph{Summary of results.}
Here $n$ counts items or columns and $k$ counts demands.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\textbf{Problem}&\textbf{Discrepancy or error}&\textbf{Theorem}\\
Two permutations, common weights & $O((\log\log n)^{7/2}/\log\log\log n)$&\ref{thm:2.1}\\
Two permutations, different weights & $O((\log\log n)^5/(\log\log\log n)^2)$&\ref{thm:3.1}\\
Column-weighted totally unimodular matrices & $O((\log\log n)^{7/2}/\log\log\log n)$&\ref{thm:2.1}\\
General SSUF with costs & $O((\log\log k)^{7/2})$&\ref{thm:1.1}
\end{tabular*}
\end{center}

\paragraph{Algorithms.}
These bounds are existential. The cut sampling lemma used in Sections~\ref{sec:3} and \ref{sec:4}
relies on a fixed point in Proposition~\ref{thm:A.3}, for which the proof gives no polynomial-time construction.

\subsection{Flow rounding and discrepancy in two orders}\label{sec:1.1}

Give item $i$ weights $a_i,b_i\in[-1,1]$ in two permutations $\pi,\rho$ of $[n]$.
We want one signing $\chi\in\{-1,1\}^n$ that makes
\[
      \sum_{j\le t} a_{\pi(j)}\chi_{\pi(j)}
      \qquad\text{and}\qquad
      \sum_{j\le t} b_{\rho(j)}\chi_{\rho(j)}
\]
small in absolute value for every $t$. With common weights $a_i=b_i=w_i\in[0,1]$
this is the problem of Bansal, Rohwedder and Svensson \cite[Definition 19]{BRS22}.
Write $D_2(n)$ for the best universal bound in this case.

For unit weights, pair consecutive positions in each order. The two matchings form paths
and even cycles. Alternating signs leave at most one unpaired item in any prefix, giving
discrepancy one in linear time.

\paragraph{From flows to prefixes.}
Make two chains starting at $s$, with the items in reverse order along each chain.
Join both occurrences of $i$ to a private sink of demand $w_i$, omitting zero weights.
Send half of each demand along each chain. Choosing a chain now chooses a sign.
On the arc entering $\pi(t)$ the load changes by
$\tfrac12\sum_{j\le t}w_{\pi(j)}\chi_{\pi(j)}$,
and on the other chain we get the analogous sum with the opposite sign.
Thus any nondecreasing SSUF error bound $F(k)$ gives $D_2(n)\le 2F(n)$.

\paragraph{From prefixes to flows.}
Moving supply between two vertices of a tree changes the load along their connecting path.
Order the moves by their starts and by their ends in depth-first preorder.
A subtree is an interval, so the change across its boundary is a difference of two interval sums.
This costs at most $4D_2(n)$ for $n$ moves of weight at most one. Theorem~\ref{thm:2.3} gives the same
bound when rounding binary choices with prescribed means.

\paragraph{Totally unimodular matrices.}
Let $D_{\rm TU}(n)$ be the worst signing discrepancy after multiplying the columns of a
totally unimodular matrix by weights in $[0,1]$. We prove in Section 2 that
\[
                  D_2(n)\le D_{\rm TU}(n)\le 200D_2(n).
\]
This comparison addresses the problem in \cite[Chapter 8]{Rei23}. For unit weights the
integral polytope $0\le z\le 1$, $\lfloor A\mathbf1/2\rfloor\le Az\le\lceil A\mathbf1/2\rceil$
contains $\mathbf1/2$. Any vertex gives discrepancy at most one via $\chi=2z-\mathbf1$
\cite{Sch03}. For general weights, absolute minors only decrease. The determinant bound
of Jiang and Reis \cite{JR22} and Heller's bound of $\binom{n+1}{2}$ distinct nonzero
rows up to sign \cite{Hel57} give $O(\log n)$. Section~\ref{sec:2.2} uses regular matroid
decomposition to reduce the weighted problem to two orders.

\paragraph{Different weights.}
Theorem~\ref{thm:3.1} allows the two weights to vary independently and also gives rounding with
prescribed means. A single division of the items into weight classes need no longer work
in both orders. We instead group the two occurrences separately and join them by a chord
so that they receive the same sign.

\paragraph{Reading the flow proof.}
After Section~\ref{sec:2.1} one can go directly to Section~\ref{sec:4}. The inputs are the two common-weight
bounds, Lemma~\ref{thm:3.8} for signing and \eqref{eq:19} in Lemma~\ref{thm:3.11} for integer rounding, together
with Proposition~\ref{thm:3.10} on thin spanning trees and Lemma~\ref{thm:A.2} on cut sampling.
The general TU reduction and the independent-weight bound can be read separately.

\subsection{Flow rounding with two weight bands}\label{sec:1.2}

If all demands equal $d$, divide $x$ by $d$, round within floors and ceilings preserving
balances, and decompose into paths. This gives error at most $d$ in polynomial time.

For unequal demands we must also track which labels travel on an arc.
Suppose their weights are $P+\sigma_i\lambda+\xi_i$, with $\sigma_i\in\{-1,1\}$
and small deviations $\xi_i$. If an arc carries $K$ labels, $N$ of them positive, its load is
\[
                   PK+\lambda(2N-K)+\sum_{i\text{ on the arc}}\xi_i.
\]
The first term may be large. We round $K$ once and keep it fixed.
Changing $N$ by one then costs only $2\lambda$. The last term still needs attention,
since even tiny deviations can add up over $k$ labels.

\paragraph{Two rounding bounds.}
We build paths backwards. Each label has a fixed suffix and the remaining flow supplies
its starting vertex. Extending many suffixes at once changes these supplies.
Lemma~\ref{thm:4.7} lets us measure the changes on a tree and lift them to the upstream graph
with constant loss. Its relative bound keeps the flow nonnegative.

Two estimates govern the cost on the tree. Rounding all binary attachment choices at once costs
$O(h)$ by Theorem~\ref{thm:2.3}, where
\[
         h=\frac{(\log\log k)^{7/2}}{\log\log\log k},
         \qquad I=(\log\log k)^{5/2}.
\]
With many interchangeable labels we can round a real count to an integer for just $O(I)$
on the tree if we allow $O(I/\log\log k)$ error in each count (Lemma~\ref{thm:3.11}).
Pairing odd numerators on a dyadic mesh turns both operations into rounding paths on
the same tree, even for several networks at once (Lemma~\ref{thm:4.1}).

\paragraph{Correcting the deviations.}
We first round a flow in large units, leaving enough single pairs to absorb the count errors.
Once the counts are fixed, we subtract $P$ and work in units of $\lambda$.
The error in the deviations is a circulation, since the labels at each terminal are unchanged.
Save some buckets with equally many labels of either sign. Their nominal signs cancel,
and exchanging the prefixes of two labels in the same band changes a load by exactly
the difference of their deviations.

To find useful exchanges, sort the labels in a band and pair equal ranks in the two halves.
Every pair straddles the median. Group their gaps by widths
$D,D^{1+a/2},D^{(1+a/2)^2},\ldots$ down to $k^{-4}$, for a fixed $a>0$.
At a meeting we exchange labels so that a fixed fraction of the new pairs have larger gaps.
This gives $O(\log\log k)$ widths. Sections~\ref{sec:4.6}--\ref{sec:4.9} first treat very narrow bands,
then use adjustable subset sums to form nearly equal buckets in wider bands.
Including the initial count rounding, the cost for a gap of order $\lambda$ is
\[
                        O\bigl(PI+\lambda I\log\log k\bigr).
\]

\paragraph{Why the gaps sum to a constant.}
By dyadic scaling it suffices to treat demands in $[1/2,1]$. At each site, round
the available weights down to a fine grid to get a \emph{palette}. Choose two bucket sums
from this palette and keep the true weights when routing. Trace the flow backwards
until different types meet. Only one type continues on each arc, so we can round all types
together. The union of the meeting palettes lets us move to a later stage.

There are two cases. If no short integer combination gives a small nonzero difference
at the required precision, all weights are close to multiples of one spacing.
Indeed, their ratios to the smallest weight have rational approximations with small
denominators. The first time their common denominator grows too large, a short
combination already gives a small difference. In this case we use consecutive multiples
as the bucket sums, and the spacing decreases geometrically at meetings.
Once a small difference is available, Lemma~\ref{thm:4.28} gives common targets with gap
$O(1/\log\log\log k)$ for the remaining $O(\log\log\log k)$ stages.

Thus the largest half-gaps $\Lambda_j$ satisfy $\sum_j\Lambda_j=O(1)$.
Collecting labels costs $O(h)$ per stage. So does rounding counts, since bucket weights
are $O((\log\log k)^{1/4})$ and there are only $O(\log\log\log k)$ dyadic gap ranges.
The total error is
\[
       O\left(h\log\log\log k+I\log\log k\sum_j\Lambda_j\right)
                 = O\bigl((\log\log k)^{7/2}\bigr).
\]

\subsection{Successive corrections for prefix discrepancy}\label{sec:1.3}

With common weights, list the starts of the chords in order $\pi$ and their ends in
reverse order $\rho$. The active chords run through the prefixes of both permutations.
In general a chord $i$ contributes $a_i$ at position $p_i$ and $-b_i$ at $q_i$.
For a real labeling $y$ put $\ell_i(y)=a_i y_{p_i}-b_i y_{q_i}$.
We seek one signing satisfying, simultaneously for all $y$,
\[
       \left|\sum_i\chi_i\ell_i(y)\right|
       \le P(u)\operatorname{TV}(y)+e^{-u}\sum_i|\ell_i(y)|.
\]
Variation includes zero at both ends. A prefix indicator has variation two, so
$u=\log(2+n)$ suffices after normalization.

The second term is the largest error from fractional coefficients of magnitude
at most $e^{-u}$. Before signing the other chords, reserve some to cancel this error.
With $K$ identical copies of one chord we would round $(K+f)/2$ to the number of
positive copies needed for a target $f$. The rounding error in this count need only
fit within the available copies. In Section~\ref{sec:3.4} short routes through nearby endpoints
serve as copies. The key to iterating is that the old variation term keeps coefficient one.

For equal magnitudes, Lemma~\ref{thm:3.11} bounds the prefix error of this rounding by
$O((\log\log n)^{5/2})$ and the count error by a factor $\log\log n$ less.
The proof rescales the coordinate constraints by that factor. The covering estimate
\cite{LRR26} costs $O(\sqrt{\log\log n})$, and Section~\ref{sec:3.10} bounds the relevant trace
by $O((\log\log n)^2)$ by canceling common parts of routes and charging each curve
increment across all depths at once.

Starting at $u=(\log\log n)^2$, each correction multiplies $u$ by
$\log\log n/\log\log\log n$ until it reaches $\log(2+n)$. This takes
$O(\log\log n/\log\log\log n)$ corrections. For independent magnitudes each costs
$O((\log\log n)^4/\log\log\log n)$. Multiplying by the number of corrections gives
the two prefix bounds above.

\section{Two permutations and weighted TU discrepancy}\label{sec:2}

For two permutations $\pi,\rho$ and common weights $w_i\in[0,1]$, recall that
\[
 D_2(n)=\sup_{\pi,\rho,w}\ \min_{\chi\in\{-1,1\}^n}
 \max_{\substack{\nu\in\{\pi,\rho\}\\0\le t\le n}}
 \left|\sum_{j=1}^t w_{\nu(j)}\chi_{\nu(j)}\right|.
\]
A matrix is \emph{totally unimodular} (TU) if every square minor is $0$ or $\pm1$.
Write $D_{\rm TU}(n)$ for the supremum of
$\min_{\chi\in\{-1,1\}^n}\|A\operatorname{diag}(w)\chi\|_\infty$
over TU matrices with $n$ columns and $w\in[0,1]^n$. Restricting to zero--one matrices
gives $D_{01}(n)$. Set $h_n=(\log\log n)^{7/2}/\log\log\log n$.

\begin{theorem}[Weighted discrepancy]\label{thm:2.1}
For every $n\ge1$,
\[
 1\le D_2(n)\le D_{01}(n)\le D_{\rm TU}(n)\le 200D_2(n),
 \qquad D_2(n)=O(h_n).
\]
\end{theorem}

\subsection{Prefixes, intervals and signed paths}\label{sec:2.1}
List the starts of $n$ intervals in order $\pi$ and their ends in reverse order $\rho$.
The active sets are exactly the prefixes we need. Their incidence matrix has consecutive
ones in each column, even on restriction to a square submatrix. Differencing successive rows
from the bottom up leaves at most one $+1$ and one $-1$ per column. Expand along a column
with at most one entry, or observe that the rows sum to zero
if every column has two entries. This proves total unimodularity by induction. Thus
$1\le D_2(n)\le D_{01}(n)$, the first inequality using one unit weight.
Conversely, for arbitrary intervals the active sum is a difference of prefixes in the start
and end orders, so $2D_2(n)$ suffices.

For the estimate on $D_2(n)$ give each start coefficient $w_i$ and each end coefficient
$-w_i$. In each band $2^{-j-1}<w_i\le2^{-j}$, multiply by $2^j$ and apply Lemma~\ref{thm:3.8}
to the induced endpoint order. Each prefix restricts to a prefix. Scaling back and summing
costs $O(h_n)\sum_{j\ge0}2^{-j}=O(h_n)$. We ignore zero weights throughout.

\begin{lemma}[Rounding with a prescribed mean]\label{thm:2.2}
Suppose every column restriction $M_J$ admits a signing with
$\|M_J\chi\|_\infty\le L$. For $p\in[0,1]^n$ there is a random
$z\in\{0,1\}^n$ of mean $p$ with $\|M(z-p)\|_\infty\le L$ in every outcome.
For signs of prescribed mean $f\in[-1,1]^n$ the error is at most $2L$.
\end{lemma}
\begin{proof}
On a mesh $2^{-j}$ sign the coordinates with odd numerators. Add or subtract $2^{-j}$
times this signing with equal probabilities. This preserves the conditional mean, stays in
the cube and doubles the mesh. The errors sum to at most $L\sum_{j\ge1}2^{-j}=L$.
For general $p$ take a convergent subsequence of the laws for dyadic approximations.
The outcome space is finite and the bound is closed. For signs take $p=(1+f)/2$ and
return $2z-1$.
\end{proof}

\begin{theorem}[Signed paths on an oriented tree]\label{thm:2.3}
Let $P_i$ be paths from $u_i$ to $v_i$ in an arbitrarily oriented tree, with entries
$+1$ on forward edges, $-1$ on backward edges and zero elsewhere. For $n$ such paths
and $w_i\in[0,1]$ there are signs with
\[
             \left\|\sum_i\chi_i w_i P_i\right\|_\infty\le4D_2(n)=O(h_n).
\]
For every $p\in[0,1]^n$ the same bound holds with $z_i-p_i$ in place of $\chi_i$ in
every outcome of some random binary vector $z$ of mean $p$.
\end{theorem}
\begin{proof}
Order the $u_i$ and the $v_i$ separately by depth-first preorder, breaking ties arbitrarily.
Up to sign, the load on a tree edge is the sum for ends in its subtree minus the sum for
starts there. Each is an interval sum bounded by $2D_2(n)$. Deletions amount to zero
weights, so Lemma~\ref{thm:2.2} applies.
\end{proof}

\subsection{From two orders to all totally unimodular matrices}\label{sec:2.2}

\begin{theorem}\label{thm:2.4}
For every $n\ge1$, $D_2(n)\le D_{01}(n)\le D_{\rm TU}(n)\le200D_2(n)$.
\end{theorem}

Only the last inequality remains. Put $H=D_2(n)\ge1$ and $M=200H$.
We decompose the graph of $x\mapsto Ax$ into a tree of linear spaces.
Adjacent spaces share either a scalar or a triple $(s,q,-q-s)$.
The difficulty is a chain of triples in which one side chooses $s$ and the other chooses $q$.
Rounding each $s$ separately could repeatedly add to the same $q$. Instead we express
all these additions as steps in two orders and sign them together.

\subsubsection{Two elementary signing tools}\label{sec:2.2.1}
A \emph{choice} has alternatives $\ell_i\le0\le r_i$ with $r_i-\ell_i\le2$.
For at most $n$ independent choices in two orders we can bound all prefix sums by $2H$
in absolute value. Indeed choose $p_i$ so that $\ell_i+(r_i-\ell_i)p_i=0$
and apply Lemma~\ref{thm:2.2} with weights $(r_i-\ell_i)/2$.

\begin{lemma}[One-sided prefixes]\label{thm:2.5}
There are two assignments with totals $s^-\le0\le s^+$ of gap at most two.
In either assignment of total $s$, every first-order prefix $P$ satisfies
$-20H\le P\le\max(0,s)$ and every interval in either order has sum of magnitude
at most $20H$.
\end{lemma}
\begin{proof}
Start with the $2H$ bound. While a first-order prefix is positive, switch the earliest
positive term. Just before the last switch any positive prefix contains all previous switches.
Their total decrease is therefore at most $2H$, or $2H+2$ including the last.

Now all first-order prefixes are nonpositive. Until the total reaches zero or more, switch the
last negative term. Every changed prefix is followed only by nonnegative terms, so is at most
the new total. Take the two assignments bracketing zero, duplicating an exact zero if needed.
This stage increases the total by at most $4H+4$. In either order the original interval bound
plus both changes is at most $4H+(2H+2)+(4H+4)\le20H$.
\end{proof}

In a graph with oriented edges and a spanning forest, prescribing the remaining edges, called
\emph{chords}, determines a unique circulation. Each forest edge balances its fundamental cut.

\begin{lemma}[Protecting a path]\label{thm:2.6}
For independent chord choices we can bound every tree flow by $8H$ in magnitude.
Given a traversal of a simple tree path, we can instead bound all tree flows by $50H$
and require nonpositive flow along the traversal, or nonnegative flow.
\end{lemma}
\begin{proof}
Use the two orders of tails and heads as in Theorem~\ref{thm:2.3}. Each tree flow is a difference
of two interval sums, giving $8H$.

Each chord contributing positively along the path does so on an interval. Switching it
decreases the flow there by its gap. Switching all such chords suffices for nonpositivity,
so choose an inclusion-minimal sufficient set. Every selected interval has a witness edge
where omitting it fails. The total selected gap there is less than $8H+2$.

We use a simple interval observation. Among selected intervals covering an edge,
those with witnesses to its left or at it
all contain the rightmost such witness. The others all contain the leftmost witness to its
right. Thus the change on the path is at most $2(8H+2)$. In a branch at $v$, each
switched chord using a branch edge also uses a path edge incident to $v$, of which there
are at most two. Hence $8H+4(8H+2)\le50H$ suffices everywhere. Reverse the traversal
for the other sign.
\end{proof}

\subsubsection{A tree of real linear spaces}\label{sec:2.2.2}
Fix a TU matrix $A$ and write
\[
              L=\{(x,Ax):x\in\mathbb R^n\}=\ker[-A\ I].
\]
We call the first $n$ coordinates \emph{inputs}. We seek a vector with input magnitudes
$w_i$ and all other magnitudes at most $M$. We may reverse coordinate signs freely.
The values on a separator are its \emph{trace}.

\begin{lemma}[Real pieces and their traces]\label{thm:2.7}
Up to coordinate signs, $L$ is obtained by matching traces on a tree of pieces and
deleting the matched coordinates. Treat independent components separately.
Graphic pieces are circulations, cographic pieces are gradients of vertex potentials,
and exceptional pieces are TU kernels on ten coordinates with only singleton joins.

Either side of a join supplies all of $\mathbb R$ at a singleton and all of
$V=\{t\in\mathbb R^3:\sum_i t_i=0\}$ at a triple. Triples are outward stars at new
degree-three vertices on graphic pieces and cyclically oriented triangles on cographic
pieces. Lifts are unique and preserve integrality. If zeroing the inputs on one side
leaves a line of traces in $V$, that line is given by $t_i=0$ for some $i$.
\end{lemma}
\begin{proof}
\emph{Binary decomposition.}
Every column rank of $[-A\ I]$ survives reduction modulo two. Apply the tree form
of the regular matroid decomposition \cite[Proposition 2.2 and Appendix A]{Str26} to
its binary kernel. First split by direct sums and proper 2-sums into 3-connected factors,
allowing small graphic pieces \cite{Sey80}. For each factor other than $R_{10}$ use the
tree of graphic and cographic pieces joined by proper 3-sums
\cite[Section 2 and Appendix C]{AF22}. Reattach singleton joins where their elements
occur. The triples are disjoint triangles in graphic pieces and degree-three stars in
cographic pieces, using a graphic model when possible.

In a binary sum we match on the separator and then delete it. Each side projects onto
the whole separator, and the kernel supported there is zero at a singleton and generated
by $(1,1,1)$ at a triple. Indeed a proper singleton is neither loop nor coloop and a proper
triple is a circuit containing no cocircuit. These statements persist at disjoint joins.
Every vector extends across a join by surjectivity, and a vector confined to one side
can be lifted with zero trace by subtracting the common separator cycle.

\emph{Eliminating ambiguity.}
At every triple on both sides replace $t$ by
\begin{equation}
                         (t_2-t_3,t_3-t_1,t_1-t_2). \label{eq:1}
\end{equation}
This maps onto the zero-sum plane with kernel the constants over either field.
Binary matching is unchanged, since equal new traces let us match the old ones by
adding a triangle cycle. No nonzero vector now lives on just one separator. Indeed,
subtract the constant cycles on all other separators and apply \eqref{eq:1} on the remaining one.

Over the reals orient a graphic triangle $2\to3,3\to1,1\to2$. Its net inflows are \eqref{eq:1},
so replace it by three outward spokes. On the cographic side take the three differences
from the old center, then replace its star by the triangle on the neighbors.
These neighbors are distinct by full projection, and the old stars are disjoint.
Use a TU representation for $R_{10}$.

\emph{Passing to the reals.}
In each new piece the minimal nonempty supports agree over the two fields, and
each real vector of minimal support scales to entries $0,\pm1$. Call such a normalized
vector a signed circuit. For TU kernels this follows by rank preservation and Cramer's
rule. For gradients a threshold between unequal potentials gives a cut within the
support, so a minimal support is a minimal cut and its gradient is constant up to sign
there.

Here is why both properties survive a join. Restrict the outside support on side $i$
to $F_i$, let $U_i$ be its trace space and $K_i$ the kernel of the trace. Vectors on
any allowed support are spanned by circuits there, by canceling one entry at a time.
Thus a triple trace space is zero, a pair line spanned by $e_j-e_k$, or the full plane,
with the same case over both fields. This also proves the assertion for zero inputs.
After matching, the dimension on $F_1\cup F_2$ is
\[
                    \dim K_1+\dim K_2+\dim(U_1\cap U_2).
\]
Deletion is injective because neither side supports a vector on the separator alone.
The kernel dimensions agree by the common minimal supports, which determine independence.
The trace description gives the same intersection dimension. Hence the minimal supports
still agree. At unused separators full projection and injectivity persist by extension
and restriction as before.

A circuit meeting both sides has $K_1=K_2=0$ and a one-dimensional intersection.
Prescribe its unit singleton or pair direction. Each lift is a circuit, since a smaller
support inside it would have either zero trace or a proportional trace, contradicting
injectivity. The lifts are already normalized and join integrally. A circuit confined
to one side lifts with zero trace. This proves the two properties by induction.

\emph{Recovering signs.}
Write a row basis of the joined space as $[I\ X]$. Each row is a signed circuit
by minimality of its support, so integral vectors lift integrally. Also $X$ is TU.
Indeed, in every such basis nonzero pivots are $\pm1$, so all nonzero maximal minors
have magnitude one by basis exchange. Every minor of $X$ extends to a maximal one.

The joined space and $L$ have the same minimal supports, hence the same possible
basis columns, whose complements contain no circuit. Normalize both on the same basis.
The two resulting $X$ matrices have the same support, since the support of each row
is determined by its identity coordinate and the other identity zeros. On any chordless
cycle in the bipartite support graph the corresponding minor has two terms, which must
cancel by total unimodularity. The sign ratios therefore multiply to one around that
cycle, hence around every cycle by splitting at chords. Propagating signs along a
spanning forest factors the ratios into row and column signs. Absorb the row signs in
the identity columns.
\end{proof}

\subsubsection{Traces at the parent join}\label{sec:2.2.3}

Root each tree of pieces. For a subtree $S$ let $K_S$ be the traces at its parent join
with all inputs in $S$ zero. For fixed inputs the traces form a nonempty translate of $K_S$,
since all inputs extend globally. The inputs and trace determine the vector inside $S$.
A difference with both zero would extend by zero to a global vector with zero inputs.

There are three cases. An \emph{incoming} subtree has full $K_S$, so the parent supplies
the trace. An \emph{outgoing} subtree has $K_S=0$, so its inputs supply the trace.
We include the root here. Otherwise $S$ is \emph{mixed}. By Lemma~\ref{thm:2.7} it supplies one
coordinate $s$ and the parent supplies $q$, giving $(s,q,-q-s)$ up to permutation
and common sign.

\paragraph{Free coordinates.}
At a node take the local inputs and the coordinates supplied by its children and parent,
using two for each full triple. These parametrize the local space bijectively.
Indeed, realize the requested child data by full projection, extend the inputs globally
and use $K_S$ to adjust the parent data. Conversely, a difference with zero data extends
into the children with zero inputs. Its parent trace lies in $K_S$ with zero supplied
coordinates, so vanishes. Uniqueness in $S$ applies.

At an outgoing child triple we shall obtain three independent scalars multiplying
\begin{equation}
                    e_1-e_2,\qquad e_2-e_3,\qquad e_3-e_1. \label{eq:2}
\end{equation}
Use all three as free coordinates. In a graphic parent replace the star by free chords
from neighbor $j$ to neighbor $i$ for $e_i-e_j$. In a cographic parent replace the
triangle by free increments from a new center, ordered to recover the triangle by
differences. These are the inverse operations to \eqref{eq:1}, with the common shift of the
three scalars as the one additional degree of freedom.

For circulations the nonfree edges now form a spanning forest. A cycle violates uniqueness
and a failure to span imposes a cut equation on free values. For gradients it is the
free edges that form a spanning forest, since a cycle gives a dependence and failure to
span leaves a potential shift undetermined. In either model a unit change of a free
coordinate changes each entry by $0$ or $\pm1$, by the cut or path formula.
The normalized row basis gives the same fact for $R_{10}$.

\paragraph{Induction.}
A realization is bounded if inputs have their required magnitudes and all original and
separator coordinates have magnitude at most $M$. We prove the following assertions.
\begin{enumerate}
\item An incoming subtree realizes every trace of norm at most $M$ in $\ell_\infty$.
\item An outgoing subtree supplies a symmetric choice $\pm a$, $0\le a\le1$, at a singleton
or three independent such choices in \eqref{eq:2} at a triple. It realizes every combination.
At the root one realization suffices.
\item A mixed subtree supplies a choice $s^-\le0\le s^+$ of gap at most two. Either
value $s$ can be realized for every $q$ with
\begin{equation}
              -M/2\le q\le M,\qquad |q+s|\le M. \label{eq:3}
\end{equation}
\end{enumerate}
All realizations must be bounded. The signs inside a mixed subtree may depend on $q$.
Negation reflects \eqref{eq:3} to the range $[-M,M/2]$. Thus for $|q|\le M/2$ we may use the
smaller of $|s^-|,|s^+|$ with either sign, a symmetric choice of magnitude at most one.
Given a prediction $q_0$ within $M/2$ of $q$, use \eqref{eq:3} for $q_0\ge0$ and
its reflection otherwise. It then suffices to check that the actual triple is bounded.

Every list below has at most $n$ nonzero choices. Initially each uses one input.
Combining choices uses their union, and the three scalars in \eqref{eq:2} use disjoint groups.
When expanding a choice into a list we remove the choice itself.

\subsubsection{Outgoing and incoming nodes}\label{sec:2.2.4}
\paragraph{Outgoing nodes and the root.}
Use symmetric choices for mixed children. Group free coordinates by their effect on
the parent trace. A unit change has effect zero or, up to sign, a direction in \eqref{eq:2},
since the entries are $0,\pm1$ and sum to zero. A singleton has only one nonzero
direction, the root none.

Sign each group separately with the others zero. For circulations use Lemma~\ref{thm:2.6}.
For gradients start each root at zero and choose symmetric increments to keep potentials
in $[-1,1]$. For $R_{10}$ use arbitrary signs. All coordinates are bounded by $10H$.
In a nonzero group flip terms of the sign of its total until it crosses zero. The closer
of the two bracketing values has magnitude at most one. The total change in absolute
increments is at most $10H+2$, which also bounds the change to any coordinate.
Negating a whole group gives either sign. All four groups together cost at most
$4(20H+2)<M/2$, validating the symmetric choices. Recover outgoing child triples by
differences, of magnitude at most two.

\paragraph{Incoming nodes.}
Fix the trace and predict each mixed child's $q$ from the prescribed coordinates alone.
Choose its alternatives by the prediction rule. We check the trace bounds and the
prediction errors in the three models.

For circulations remove the prescribed singleton chord or the prescribed star.
At the star two spokes were free and the third a forest leaf edge. What remains is an
injection of two or three values summing to zero in one tree, ignoring loops.
Their flow runs on the arms to the tree median. Protect the path from the largest
positive injection to the most negative, along the flow. Off it the prescribed flow
is at most $M/2$ in magnitude, since the smaller of two like-signed injections
has at most half their combined magnitude. Lemma~\ref{thm:2.6} adds at most $50H$ everywhere,
nonpositively along this path. For zero flow omit protection. Thus $M$ suffices,
and predictions err by at most $50H$.

For gradients remove the prescribed edge or the two free edges of the triangle.
Root the resulting trees at the separated endpoints or triangle vertices.
The prescribed potential differences fit the roots in one interval of length $M$.
Place unaffected roots there too. Within each tree choose a subinterval of length
two containing its root potential and stay inside it greedily. This works because
each pair of increments straddles zero and has gap at most two. Differences are
bounded by $M$ and predictions err by at most four.

In $R_{10}$ only a singleton can be prescribed. Reverse affected rows of the TU map
from free to all coordinates so that the prescribed column is $+1$ there.
Each other column has just one sign among its nonzeros on these rows, since opposite
signs give a minor of magnitude two. Choose it to oppose the prescribed value.
The other terms together cost at most ten on each row. This completes the incoming case.

\subsubsection{Mixed nodes and their two orders}\label{sec:2.2.5}
A free coordinate other than $q$ is \emph{active} if it contributes to $s$.
Its signed contribution is a \emph{step}. A mixed child is \emph{sensitive} if changing
$q$ alone changes its adjustable coordinates. Set inactive coordinates to zero for now.

\paragraph{Circulations.}
Write $A,B,C$ for the neighbors of the parent star in trace order $(s,q,-q-s)$.
The $B$ spoke is free. Its fundamental path uses the $C$ spoke and avoids the $A$
spoke, since varying $q$ leaves $s$ fixed. Removing the star therefore separates
$A$ from $B,C$. Active chords cross between these trees. Count them positively
from the $A$ side to the $B,C$ side, so their steps sum to $s$.

On the path from $B$ to $C$, each step enters at the attachment of its endpoint
on this side. The flow is $q$ plus the steps encountered so far. Order these endpoints
by depth-first preorder from $B$, visiting the next path vertex last. Order the other
endpoints by preorder from $A$. Each tree edge off the path sees an interval of one
order, up to sign.
\begin{center}
\begin{tikzpicture}[x=1.51cm,y=.78cm,>=stealth,thick,font=\small]
\node[left] at (0,0) {$B$};
\node[right] at (5.8,0) {$C$};
\foreach \p/\t in {1.2/\alpha,2.9/t,4.6/\beta} {
 \fill (\p,0) circle (1.45pt);
 \draw[->] (\p,.81) node[above] {$\t$} -- (\p,.07);}
\draw[->] (0,0) -- node[above] {$q$} (1.16,0);
\draw[->] (1.2,0) -- node[above] {$Q$} (2.86,0);
\draw[->] (2.9,0) -- node[above] {$Q+t$} (4.56,0);
\draw[->] (4.6,0) -- node[above] {$q+s$} (5.8,0);
\node at (2.9,-.64) {$Q=q+\alpha,\qquad s=\alpha+t+\beta$};
\end{tikzpicture}
\end{center}
A mixed child has one free and two tree spokes. It is sensitive exactly when its
center is on the path, necessarily in its interior. If also active, its two tree spokes
straddle its step. Inactive flows change their readings equally by conservation.

\paragraph{Gradients.}
Label the parent triangle so that $s=p_C-p_B$, $q=p_B-p_W$ and $-q-s=p_W-p_C$,
reversing signs if needed. Removing the free $q$ edge separates $W$ from $B,C$
because varying $q$ leaves $s$ unchanged. The steps are the increments on the path
from $B$ to $C$, in that order. Their sum is $s$, and the potential relative to $W$
is $q$ plus the prefix sum. Every difference within a tree sees a signed interval.
The second order can be arbitrary. An active mixed child's free edge lies on the path.
It is sensitive exactly when its third vertex is in the $W$ tree.

\paragraph{Matching the readings.}
In either model a sensitive active child with step $t$ sees $Q,Q+t$ before and after
the step. For gradients use the child's third vertex as reference, shifting both
readings equally. The triple is $(t,Q,-Q-t)$ up to order and common sign.
Thus $t$ is the child's total and $Q$ its initial reading. This convention works
even when the two models meet.

\subsubsection{Balancing a whole collection of mixed nodes}\label{sec:2.2.6}
Start at the given node and recursively include every mixed child that is both active
and sensitive. In each order replace each included child's step by its own corresponding
list. Retain the boundary of an empty list. Each node occupies a block in both expanded
orders, each local interval remains an interval, and each substituted list sums to
the step it replaced. The remaining choices are independent. For active mixed children
outside the collection use symmetric choices, since they are insensitive.

Apply Lemma~\ref{thm:2.5} once. Its two totals give the choices at the top. Fix either assignment,
with total $s$ and first-order prefixes $P_i$, $P_0=0$. For each interval $J$ in either
order,
\begin{equation}
 |s|\le2,\qquad -20H\le P_i\le\max(0,s),\qquad
 \left|\sum_{i\in J}\mathrm{step}_i\right|\le20H. \label{eq:4}
\end{equation}

\paragraph{The invariant.}
Now fix $q$ satisfying \eqref{eq:3}. At a node occupying positions $j+1,\ldots,k$ of the
first order we maintain the two readings
\begin{equation}
           b+P_j,\qquad b+P_k,\qquad -M/2\le b\le M-\max(0,s). \label{eq:5}
\end{equation}
All prefixes and $s$ refer to the top assignment. Initially $b=q$.
By \eqref{eq:4} every $b+P_i$ lies in $[-M,M]$. Since $M=200H$, the range for $b$ is
preserved by adding any $d$ with
\begin{equation}
          -50H\le d\le0\ \text{if } b\ge0,\qquad
           0\le d\le50H\ \text{if } b<0. \label{eq:6}
\end{equation}
Thus it suffices to shift both readings of each included child by the same such $d$.
Predict each inactive mixed child's adjustable coordinate using $b$ alone, setting all
steps and inactive coordinates to zero. This gives $0,b$ or $-b$.

\paragraph{Circulations.}
Inactive chords stay in their respective trees. Apply Lemma~\ref{thm:2.6} to them, protecting
the path with the sign in \eqref{eq:6}. The flow at each step boundary is $b+P_i+d$.
The same $d$ applies on both sides of an included child's step, so pass $b+d$ to it.
Off the path the active contribution is an interval sum. Both the off-path magnitudes
and all prediction errors are at most $20H+50H$. Active insensitive children have
both tree spokes off the path.

\paragraph{Gradients.}
Set $p_W=0$ and give the path vertices potentials $b+P_i$ at their step boundaries.
For $b\ge0$ keep branches off the path in $[-2,0]$ relative to their attachment
and the $W$ tree in $[0,2]$. For $b<0$ reverse the signs of both intervals.
Extend greedily as before, keeping unaffected trees in $[0,2]$.
Within a tree differences cost at most $20H+4$. From the $W$ tree to the path tree
each difference is $b+P_i+d$ with $|d|\le4$ and sign as in \eqref{eq:6}.
For an included child, $d$ is minus the potential of its third vertex for both readings.
Pass $b+d$ to it. Prediction errors are at most $20H+4$, and an active insensitive
child has all three vertices in the path tree.

In both cases every trace is bounded, the prediction errors are less than $M/2$ and
the symmetric choices are valid. Children outside the collection realize their traces
by induction, recovering outgoing triples by differences. Inside the collection \eqref{eq:5}
persists to the bottom. Negation gives the reflected assertion. This completes the
induction and proves Theorems~\ref{thm:2.4} and \ref{thm:2.1}. \hfill$\square$

\section{Two permutations with independent weights}\label{sec:3}

\begin{theorem}[Independently weighted permutations]\label{thm:3.1}
For permutations $\pi,\rho$ of $[n]$ and $a,b\in[-1,1]^n$ there are signs $\chi_i$ with
\[
 \max_{0\le t\le n}\max\left\{
 \left|\sum_{j\le t} a_{\pi(j)}\chi_{\pi(j)}\right|,
 \left|\sum_{j\le t} b_{\rho(j)}\chi_{\rho(j)}\right|\right\}
 \le C\frac{(\log\log n)^5}{(\log\log\log n)^2}.
\]
For any $p\in[0,1]^n$ there is a random $z\in\{0,1\}^n$ of mean $p$ satisfying the same bound with
$z-p$ in place of $\chi$ in every outcome.
\end{theorem}

\subsection{One order of endpoints}\label{sec:3.1}
Put $m=\log(2+n)$ and $g=\log\log n$, fixed on all subinstances. We may assume $n$ sufficiently large.
A \emph{chord} $i$ joins two occurrences $p_i,q_i$ of coefficients $a_i,-b_i$ with $a_i,b_i>0$ in a
single order. Each occurrence belongs to one chord. For real labels $y$ on the $N$ occurrences write
\[
 \ell_i(y)=a_i y_{p_i}-b_i y_{q_i},\qquad
 T_J(y)=\sum_{i\in J}|\ell_i(y)|,\qquad
 \operatorname{TV}(y)=\sum_{j=0}^N|y_{j+1}-y_j|,
 \quad y_0=y_{N+1}=0.
\]
Restriction cannot increase this variation. A nonempty prefix indicator has variation two.

\paragraph{Independent normalization.}
It suffices to sign orders with $a_i,b_i\in[1/2,1]$. Indeed, in each permutation separately, group
nonzero weights by sign and band $(2^{-j-1},2^{-j}]$ of their absolute values, keeping their order
within groups. Concatenate all groups. Use $2^j$ times the magnitude at each end, choosing $j$
independently at the two ends. Give the first order positive coefficients and the second negative
ones. Append dummy ends of the appropriate sign and unit magnitude for zeros. If all prefixes now have
discrepancy at most $D$, each original prefix meets each group in an interval, costing at most
$2D\,2^{-j}$ after rescaling. The two signs together cost at most $4D\sum_{j\ge0}2^{-j}=8D$. The
prescribed means then follow from Lemma~\ref{thm:2.2} by restriction.

\paragraph{Successive corrections.}
For a family $F$ of at most $n$ normalized chords seek one signing satisfying
\begin{equation}
 \left|\sum_{i\in F}\chi_i\ell_i(y)\right|
 \le P(u)\operatorname{TV}(y)+e^{-u}T_F(y)\qquad\text{for all }y. \label{eq:7}
\end{equation}
Let $P(u)$ be the least uniform bound, first for equal magnitudes $a_i=b_i$, then for arbitrary ones.
At $u=m$ this gives prefix discrepancy at most $2P(m)+1$. Put
\[
 u_0=g^2,\qquad \alpha_0=g/\log g,\qquad D_{\rm int}=g^3/\log g,
 \qquad D_0=gD_{\rm int},\qquad I=g^{5/2}.
\]
With $\Delta=I$ in the first case and $\Delta=D_0$ in the second, we prove
\begin{equation}
 P(u_0)=O(\Delta),\qquad P(v)\le P(u)+O(\Delta),
 \quad u_0\le u\le m,\quad v=\min\{\alpha_0 u,m\}. \label{eq:8}
\end{equation}
The $\lceil\log(m/u_0)/\log\alpha_0\rceil=O(\alpha_0)$ steps cost $O(g^{7/2}/\log g)$ for equal
magnitudes (Lemma~\ref{thm:3.8}) and $O(g^5/(\log g)^2)$ in general. The second proof uses the first,
since $\alpha_0 I=O(D_0)$.

To pass from $u$ to $v$, reserve some chords before applying \eqref{eq:7} to the others. We use small
fractional coefficients on the reserve to cancel the error allowed by the second term of \eqref{eq:7},
then round those coefficients to signs. Only this correction increases the coefficient of variation.
Sections~\ref{sec:3.2} and \ref{sec:3.3} give the argument, Sections~\ref{sec:3.4}--\ref{sec:3.6}
construct the reserves and trees it needs, and Sections~\ref{sec:3.7}--\ref{sec:3.10} prove the
integer rounding estimate used to sign the reserve.

\subsection{Local estimates for one correction}\label{sec:3.2}
Take $u=v=u_0$ initially, and use \eqref{eq:8} thereafter. Set
\[
 \beta=e^{u/2},\qquad \lambda=e^{-3v},\qquad h=e^{4v},\qquad \tau=h^{-8}.
\]
Write $O=F\setminus R$ for the ordinary chords, $R$ for the reserve, and $P\subseteq R$ for the
pivots. For prescribed $|f_i|\le1/16$ on $P$, the error on the reserve is
\begin{equation}
 L(y)=\sum_{i\in R}\chi_i\ell_i(y)-\sum_{i\in P}f_i\ell_i(y). \label{eq:9}
\end{equation}
Its load on $A$ is $L(\mathbf1_A)$. Initially $R=F$ and $P=\varnothing$.

\subsubsection{Orders with short lists}\label{sec:3.2.1}
Partition the order into consecutive lists. A local prefix starts at the beginning of its list and a
global one at the beginning of the order.

\begin{lemma}[Merging prefix constraints]\label{thm:3.2}
On at most $3n$ occurrences with coefficients in $[-1,1]$, at most $d$ per variable and at most $H$
per list, any assignment in $[-1,1]$ rounds to signs with errors $O(d\log(2+H))$ on local prefixes and
$O(dm)$ on global prefixes.
\end{lemma}
\begin{proof}
In each list and in the full order keep a representative of each cluster of prefix cuts, initially
singletons, including the empty cut. Preserve its starting sum. Whenever fewer than $4d$ unfrozen
occurrences separate adjacent representatives, merge their clusters, keeping the representative of the
larger, with priority to the empty cut. If $N>0$ variables remain unfrozen after merging, the local
and global nonempty constraints each number at most $N/4$. Move in a common null direction until a
variable freezes at a sign and repeat.

At each change of representative the final errors of the two representatives differ by at most $8d$,
since both have zero error at the merger. The cluster at least doubles except on a final move to the
empty cut. Summing along this chain gives both bounds.
\end{proof}

\begin{lemma}[Reserve on an order]\label{thm:3.3}
Let $|F|\le n$, $a_i,b_i\in[1/4,1]$ and the maximum list length $H$ satisfy $\log(2+H)=O(\alpha_0 u)$.
There exist $P\subseteq R\subseteq F$ with
\[
 T_O(y)\le C\beta\big(\operatorname{TV}(y)+T_P(y)\big)\quad\text{for every }y.
\]
For every prescription in \eqref{eq:9} one can sign $R$ with absolute loads $O(\Delta)$ on local
prefixes and $O(m\Delta)$ on global prefixes.
\end{lemma}

\subsubsection{Trees with bounded congestion}\label{sec:3.2.2}
On a tree $Q$ rooted at $r$, with light and heavy edges, write
\[
 \operatorname{TV}_Q(y)=|y_r|+\sum_{jk\in E(Q)}|y_j-y_k|=V_\ell(y)+V_H(y),
\]
including $|y_r|$ in the light part $V_\ell$. An edge tests its descendant subtree and the root tests
the whole tree. Expanding $y$ in subtree indicators shows that light and root loads bounded by $D$ and
heavy loads bounded by $D'$ give $|L(y)|\le D V_\ell(y)+D'V_H(y)$.

Suppose $Q$ has $n^{O(1)}$ vertices and contains the ends of at most $n$ chords with magnitudes in
$[1/4,1]$ differing by at most $\tau$ on each chord. At most $h$ chord paths use any light edge.

\begin{lemma}[Initial signing on a tree]\label{thm:3.4}
At $v=u_0$ one can sign all chords with light and root loads $O(\Delta)$ and heavy loads $O(m\Delta)$.
\end{lemma}
\begin{lemma}[Reserve on a tree]\label{thm:3.5}
For a correction there are $P\subseteq R\subseteq F$ with $T_O\le C\beta(\operatorname{TV}_Q+T_P)$.
For every prescription in \eqref{eq:9} the same load bounds as in Lemma~\ref{thm:3.4} hold for a
signing of $R$.
\end{lemma}

\subsection{Rescaling the labels and proving the iteration}\label{sec:3.3}
Put $Q(y)=\operatorname{TV}(y)+\lambda T_F(y)$. We will partition the original chords, with
$a_i,b_i\in[1/2,1]$, between short lists and trees. The key is a single change of variables
$y_j=\phi_j z_j$ valid for every test $y$.

\paragraph{A simultaneous scaling.}
Use chain edges of weight $c_e=1$ and chords of weight $c_e=\lambda$. Denote the endpoint magnitudes
of $e=jk$ by $a_{ej},a_{ek}$, both one on the chain. For any vector $x$ put
\[
 \rho_k(x)=\sum_{e=jk}c_e\big(a_{ej}e^{x_j-x_k}-a_{ek}\big)_+ .
\]
Here the sum runs over all edges incident to $k$. For each $\psi\ge0$ with $Q(\psi)\le1$, taking
$x_j=\log(\psi_j+\epsilon)$ gives $\langle\rho(x),\psi\rangle\le Q(\psi)+o(1)$ as
$\epsilon\downarrow0$, by replacing each multiplier $\psi_k$ by $\psi_k+\epsilon$. The test set is
compact and convex, and the payoff linear in $\psi$ and convex in $x$. The convex minimax theorem
therefore gives one $x$ with payoff at most two for all tests.

Take $\phi_j=e^{x_j}$, or simply $\phi_j=1$ for equal magnitudes. On $e=jk$ set $A=a_{ej}\phi_j$,
$A'=a_{ek}\phi_k$ and $R_e=(A-A')_+|z_k|+(A'-A)_+|z_j|$. Testing $|y|$ gives the first inequality
below, since $Q(|y|)\le Q(y)$. The second is the triangle inequality.
\begin{equation}
 \sum_e c_e R_e\le 2 Q(y),\qquad
 \max(A,A')|z_j-z_k|\le |Az_j-A'z_k|+R_e . \label{eq:10}
\end{equation}

\paragraph{Chords with a large difference.}
If $A-A'>\tau A$, then
$\tau(|y_j|+|y_k|)\le2\tau A(|z_j-z_k|+2|z_k|)\le 2|\ell_i(y)|+6R_e$.
Thus over both orientations of chords with $|A-A'|>\tau\max(A,A')$, the sum of absolute endpoint
labels is $O(Q(y)/(\lambda\tau))$.
Split their inherited order into lists of length $\lceil1/(\lambda\tau)\rceil$. Their grounded
variations sum to $O(Q(y))$, since each boundary label is bounded by the list average of $|y|$ plus
its internal variation, and the last short list costs at most $\operatorname{TV}(y)$. Initially
Lemma~\ref{thm:3.2} gives local error $O(v)=O(\Delta)$, and subsequently Lemma~\ref{thm:3.3} gives
$O(\Delta)$ since $v\le\alpha_0u$. Summation by parts thus costs $O(\Delta)Q(y)$, and the reserve
estimate uses the variation of the whole restricted order.

\paragraph{Nearly equal scaled coefficients.}
Group the remaining chords by the power of two $s$ with $s\le\max(A,A')<2s$. In $F_s$ use magnitudes
$A/(2s),A'/(2s)$ and labels $Y_j^{(s)}=2sz_j$. This preserves $\ell_i(y)$ and gives magnitudes in
$[1/4,1]$ differing by at most $\tau$. We claim
\begin{equation}
 \sum_s\left(\operatorname{TV}(Y^{(s)})+
 \lambda\sum_{i\in F_s}|Y_{p_i}^{(s)}-Y_{q_i}^{(s)}|\right)\le C Q(y). \label{eq:11}
\end{equation}
The chord terms follow from \eqref{eq:10}. For the chain, extend $Y^{(s)}$ to all positions by
$H_s(\phi_j)z_j$, where $H_s$ equals $2s$ on $[s/2,4s]$, vanishes outside $[s/4,8s]$ and interpolates
linearly. Indeed $\phi_j\in[s/2,4s]$ at the required positions. Bounded overlap gives $\sum_s
H_s(t)=O(t)$ and $\sum_s|H_s(t)-H_s(t')|=O(|t-t'|)$ by integration. For $\phi_j\ge\phi_k$ the total
change over $jk$ is therefore
$O(\phi_j|z_j-z_k|+(\phi_j-\phi_k)|z_k|)$. Apply \eqref{eq:10} and charge the two outer ends directly
to their absolute labels.

\paragraph{Trees for the scaled groups.}
In each group prepend a zero to the unit chain and add the chords with weight $\lambda$. Apply
Lemma~\ref{thm:3.9}, rooting the resulting tree at the zero. Its light edges carry at most
$m^{O(1)}/\lambda\le h$ paths. Every $Y^{(s)}$ extends to labels $\widetilde Y^{(s)}$ with
\begin{equation}
 \sum_s \big(V_\ell(\widetilde Y^{(s)})+m^2 V_H(\widetilde Y^{(s)})\big)\le C Q(y). \label{eq:12}
\end{equation}
Indeed, extend each threshold labeling $\mathbf1_{\{Y^{(s)}>t\}}$ by that lemma, preserving constants
and using the same extension for identical labelings. Integrate after subtracting
$\mathbf1_{\{0>t\}}$. Each original edge contributes its weight times the absolute label difference,
so \eqref{eq:11} gives \eqref{eq:12}. Only this extension depends on the test. Apply
Lemma~\ref{thm:3.4} initially and Lemma~\ref{thm:3.5} thereafter.

\subsubsection{Finishing the iteration}\label{sec:3.3.1}
By \eqref{eq:12} and the short-list estimate, for every prescription we can achieve $|L|\le C\Delta
Q$. This proves the initial bound since $C\Delta\lambda\le e^{-v}/4$. In a correction the unions of
the reserves and pivots also give $T_O\le C\beta(Q+T_P)$. Apply \eqref{eq:7} to $O$ in the original
order. Its signed functional $b$ satisfies
\[
 |b|\le P(u)\operatorname{TV}+C\beta^{-1}(Q+T_P)
 \le (P(u)+1)\operatorname{TV}+\tfrac1{16}T_P+\tfrac14 e^{-v}T_F .
\]
For $d_j\ge0$ the sum $\sum_j d_j|\ell_j|$ is the support function of $\sum_j[-d_j\ell_j,d_j\ell_j]$.
Thus separation expresses $-b$ as a sum of the forms on the right with coefficients within the
indicated bounds. Use its pivot coefficients as the prescription in \eqref{eq:9}. Adding the signed
reserve cancels that part and costs at most $C\Delta Q$. This proves \eqref{eq:8}, with coefficient
exactly one on $P(u)$.

\subsection{Reserving copies of a chord}\label{sec:3.4}
To round a small coefficient on a pivot, we will simulate several copies of the pivot by short routes
between its ends. The prefix error and coordinate error in Lemma~\ref{thm:3.11} play different roles.
The prefix error is $O(\Delta)$. The coordinate error is $O(\Delta/g)$ and determines how many copies
we need.

\begin{lemma}[Grouped orders]\label{thm:3.6}
Partition an order of at most $n$ chords into consecutive groups containing both ends of each of their
chords, and each group into lists of length at most $H_0$, where $\log(2+H_0)=O(\alpha_0 u)$. Let
$a_i,b_i\in[1/4,1]$. Leaving out at most $\beta$ chords per group, one can partition the rest into
$O,R$, with $P\subseteq R$, so that
\[
 T_O\le C\beta(\operatorname{TV}+T_P).
\]
For each prescription in \eqref{eq:9} one can sign $R$ with errors $O(\Delta)$ on local prefixes and
prefixes of whole groups and $O(m\Delta)$ on global prefixes. For equal magnitudes one can include the
leftovers in $O$ and omit grounding in the variation.
\end{lemma}

With a single group this implies Lemma~\ref{thm:3.3}, since the leftovers cost at most
$2\beta\operatorname{TV}$. For equal magnitudes in any number of groups their cost is bounded by
$\beta$ times the sum of the internal variations.

\subsubsection{Sampling sums of absolute linear forms}\label{sec:3.4.1}
We sample pivots to control $T_O$ and auxiliary cycles to cancel the error of the simulated copies.
The same estimate controls both samples and the losses from removing conflicts.

Take at most $n^3$ rows $v_i\in\mathbb R^d$, $d\le 2n$, of norm at most $n^2$. For a rate
$p\in[n^{-1},1]$ put $q=pm^{-20}$. Adjoin fixed rows $n^{-20}e_j$, each split into $\lceil1/q\rceil$
equal parts. On the current rows maximize
\[
 \Phi=\max_{Q\succ0}\Big(\log\det Q-2\sum_i\sqrt{v_i^\top Qv_i}\Big).
\]
The fixed terms in the sum dominate $n^{-20}\sqrt{\operatorname{tr}Q}$, so $\det
Q\le(\operatorname{tr}Q/d)^d$ gives $\Phi\le O(dm)$ and forces attainment away from singularity and
infinity. Testing $n^{-20}I$ gives $\Phi\ge-O(dm)$. Write $Q^{1/2}v_i=\lambda_i u_i$ with
$\lambda_i\ge0$, $\|u_i\|=1$, ignoring zero rows. Differentiation gives $\sum_i\lambda_i u_i
u_i^\top=I$. Hence each fixed part has $\lambda_i\le q$. Delete any row with $\lambda_i>q$ and
recompute. Each such deletion increases $\Phi$ by at least $2q$ by retaining the old $Q$. Even
interspersed with arbitrary other deletions, there are at most $O(dm/q)$ of these.

When all $\lambda_i\le q$, put $A(x)=\sum_i|\langle v_i,x\rangle|$. For independent indicators
$\zeta_i$ of means $p_i\le p$, allowing zero means, with probability at least $1-n^{-40}$,
\begin{equation}
 \left|\sum_i(\zeta_i-p_i)|\langle v_i,x\rangle|\right|\le pm^{-8}A(x)
 \quad\text{for all }x. \label{eq:13}
\end{equation}
Indeed set $x=Q^{1/2}z$. By symmetrization and the Rademacher contraction principle, the $L^k$ norm of
the supremum on $A(x)\le1$, for $k=\lceil100m\rceil$, is at most four times that of
\[
 \sup_{A(x)\le1}|\langle Z,z\rangle|\le \max_j|\langle Z,u_j\rangle|,
 \qquad Z=\sum_i\varepsilon_i\zeta_i\lambda_i u_i
\]
for independent fair signs. The inequality follows from the identity decomposition. Each scalar sum
has summands bounded by $q$ and variance at most $pq\sum_i\lambda_i\langle u_i,u_j\rangle^2=pq$.
Bernstein's inequality gives $L^k$ norm $O(\sqrt{kpq}+kq)=o(pm^{-8})$ even for the maximum over
polynomially many rows. Apply Markov's inequality. The same proof works at any increased rate up to
one.

\subsubsection{Packing and pruning}\label{sec:3.4.2}
\begin{proof}[Proof of Lemma~\ref{thm:3.6}]
Set $B=\beta^{1/150}=e^{u/300}$, larger than any fixed power of $m$, and
\[
 K=2\lceil C_*\Delta/g+1\rceil,\; L=\lceil10m\rceil,\; T=4KL,\;
 b=\lceil B^{24}\rceil,\; M=\lceil B^{70}\rceil,\; p=B^{-64},\; p'=p/B .
\]
Take $C_*$ larger than the coordinate constant in Lemma~\ref{thm:3.11}. At each stage put aside as
leftovers all remaining chords in groups with at most $\beta$ remaining. If $N>0$ chords remain
elsewhere, split their ends within each group into blocks of $b$ and combine $\lceil M/b\rceil$
successive blocks into a large block, allowing shorter final blocks. There are $O(N/b)$ small and
$O(N/M)$ large blocks.

Make two vertices per small block, one per sign, joined by the chords as a bipartite multigraph.
Divide each magnitude range into $\lceil B^{10}\rceil$ equal classes. For each pair of classes
greedily pack simple cycles of length at most $L$ (including parallel pairs), using each edge at most
$T$ times and allowing any two cycles at most one common edge. In each pair only $O(TLN/b)$ edges are
below capacity. Indeed greedily select at least a $1/(1+TL)$ fraction of these edges with no two on a
packed cycle. They have girth above $L$ by maximality, hence only $O(N/b)$ edges. Otherwise repeatedly
deleting vertices of degree below three leaves a nonempty graph of minimum degree three, whose
breadth-first tree to depth $\lfloor L/2\rfloor$ would exceed $4n$ vertices.

Alternating signs $\sigma_{Ci}$ around $C$ give a vector of charges
\[
 D_C=\sum_{i\in C}\sigma_{Ci}\ell_i=D_C^0+D_C^1 .
\]
In $D_C^0$ use the two class representatives. It sums to zero in each small block, with at most four
charges there. Each remaining charge in $D_C^1$ is at most $B^{-10}$ in magnitude. Sum $D_C$ and
$\ell_i$ over the large blocks to obtain rows $v_C$ and $w_i$ respectively. Apply
Section~\ref{sec:3.4.1} separately at rates $p,p'$ (the size bounds hold as $n>\beta$ and there are at
most $NT$ cycles).

Delete cycles or edges failing their respective $\lambda$ tests, and remove edges left in fewer than
$K$ cycles. Removing an edge destroys its cycles. Repeat to exhaustion. The two tests delete at most
$d_C=O(Nm^{21}/(Mp))$ cycles and $d_E=O(Nm^{21}/(Mp'))$ edges. If $a'$ edges were removed, count their
initial incidences against all destroyed cycle incidences to get
\[
 T\big(a'-O(B^{20}TLN/b)\big)\le L(Ka'+Td_E+d_C).
\]
Thus $a'\le N/B$. Only the removed edges proceed to the next stage. There are $O(m)$ stages, with
disjoint surviving edge sets.

For each surviving edge $i$ choose $K-1$ surviving cycles $\mathcal C_i$ through it. Its \emph{family}
consists of $i$ and the complementary routes around those cycles. These $K$ routes are edge-disjoint,
and each edge belongs to at most $1+TL$ families.

\subsubsection{Two samples with conflicts}\label{sec:3.4.3}
Sample all families at rate $p'$ and all surviving cycles at rate $p$, independently across objects
and stages. An object visits the small blocks of its edges. We apply two deletion rules to the
original sample.
\begin{enumerate}
\item Delete both objects of every sampled pair visiting a common small block in the same stage.
\item At any gap of a list, including the two exterior gaps, consider blocks straddling the gap with
at least one end in the list. For every choice of one such visited block from each of
\[
 a=\left\lceil20+20\frac{\log(2+H_0)}{\log B}\right\rceil=O(\alpha_0)
\]
distinct sampled objects across all stages, delete the object with longest chosen block span in the
original order, breaking ties consistently.
\end{enumerate}
Let $P$ be the set of edges indexing retained families and $\mathcal S$ the retained cycles. In each
stage let $A_C,A_E$ be the two absolute sums after pruning, including fixed rows. We claim that in
each stage simultaneously, for all tests,
\begin{align}
 \sum_{i\in P}\sum_{C\in\mathcal C_i}|\langle v_C,x\rangle|&\le \tfrac14 pA_C(x),\label{eq:14}\\
 \sum_{C\in\mathcal S}|\langle v_C,x\rangle|+pn^{-20}\|x\|_1&\ge \tfrac12 pA_C(x),\label{eq:15}\\
 \sum_{i\in P}|\langle w_i,y\rangle|+p'n^{-20}\|y\|_1&\ge \tfrac12 p'A_E(y).\label{eq:16}
\end{align}
For \eqref{eq:14} use the original sample. Greedily color incidences $(i,C)$ with $C\in\mathcal C_i$
into at most $2(K+L)$ matchings. Within each matching the cycle rows are independently sampled at rate
$p'$. By \eqref{eq:13} each matching costs at most $(p'+pm^{-8})A_C$, proving \eqref{eq:14}. Before
deletions, \eqref{eq:13} also gives \eqref{eq:15} and \eqref{eq:16} with $1-m^{-8}$ in place of $1/2$.

\paragraph{Cost of deletions.}
Each object visits at most $2KL$ small blocks, each visited by $O(b(1+TL))$ objects. At a fixed gap at
most one block straddles it per stage. Thus a block or gap sees at most $B^{26}$ objects.

A deletion has at most $a-1$ witnesses. Fix $O(a^2m)$ bipartitions $(U,V)$ of the objects such that
every possible target and witnesses lie respectively in $U$ and $V$ for some partition. Independent
membership in $U$ with probability $1/a$ works by a union bound over $n^{O(a)}$ choices, since each
succeeds with probability at least $1/(4a)$.

Fix a partition, a stage and one row system of rate $\pi\in\{p,p'\}$ and sum $A$. Expose the sample in
$V$. A target in $U$ is threatened at a visited block if exposed witnesses there would delete it. The
probability is at most
\[
 B^{26}p+b(H_0+1)(B^{26}p)^{a-1}\le 2B^{26}p,
\]
counting the gaps of the at most $b$ lists met by the block.

For independence, mark on each object in $V$ one endpoint of one visited block span. Count a threat
only when every witness is marked at an endpoint of its witnessing span inside the target span. Such
an endpoint exists by the longest-span rule. We can fix $O(am)(4KL)^{a-1}\le B$ markings covering all
witness choices, by independent uniform marks and a union bound. Here $a\log(4KL)=o(g^2)$.

Greedily split the target--block incidences into at most $B^{26}$ matchings. For one matching and
marking, threat indicators are independent since target spans are disjoint and an exposed coin affects
only the span containing its mark. Apply \eqref{eq:13} at rate $2B^{26}p$ to bound the threatened sum
by $3B^{26}pA$, hence by $3B^{53}pA$ over all markings and matchings. Now expose $U$. Conditional on
$V$, \eqref{eq:13} bounds the sampled loss by $\pi(3B^{53}p+m^{-8})A$. Summing over partitions costs
$o(\pi)A$, proving \eqref{eq:15} and \eqref{eq:16}. All these estimates hold together with high
probability by a union bound over fewer than $n^3$ applications, using $\beta<n$ whenever there is an
active stage.

Each large block meets $O(Mm^3)$ objects by counting ends. Chernoff's inequality and $pM\ge B^6$
ensure that simultaneously only $O(pMm^3)$ per block are sampled before deletion. Fix such a sample
satisfying \eqref{eq:14}--\eqref{eq:16} and let $R$ be the union of the retained families and cycles.

\paragraph{Covering the ordinary forms.}
At one stage replace each endpoint label by the first in its large block. On any subfamily the
absolute sum changes by at most $2MV$, where $V$ is grounded variation, or internal variation for
equal magnitudes after subtracting the first label. Indeed the block spans are disjoint. The
representative labels have absolute sum at most $2nV$. By \eqref{eq:16} the surviving edge set $J$ of
this stage therefore satisfies
\[
 T_J\le 2(p')^{-1} T_{P\cap J}+O(M/p')V .
\]
Sum over stages, using $mM/p'=O(mB^{135})=o(\beta)$.

\subsubsection{Realizing the prescriptions}\label{sec:3.4.4}
Apply Lemma~\ref{thm:3.11} once to all pivots in the original order at $x_i=(K+f_i)/2$. The coordinate
bound gives integers $z_i=x_i+w_i\in[0,K]$. Give $z_i$ routes positive sign and the rest negative
sign. A positive complementary route on $C$ realizes $\ell_i-\sigma_{Ci}D_C$. Thus apart from signed
cycle vectors the error is $2\sum_{i\in P}w_i\ell_i$, bounded by $O(\Delta)$ on every prefix by the
same lemma.

At each stage cancel the large-block sums of the signed cycles to within $pn^{-20}$ per block by
fractional coefficients in $[-1,1]$ on $\mathcal S$. This follows by separation, since \eqref{eq:14}
and \eqref{eq:15} bound the support needed in every direction by that of $\sum_{C\in\mathcal
S}[-v_C,v_C]+pn^{-20}[-1,1]^d$.

For $D_C^1$ the completed large blocks now cost $o(1)$ in total, as $D_C^0$ vanishes there. A global
prefix cuts at most one large block per stage, costing $O(KLB^{-10}pMm^3)$ per stage, again $o(1)$ in
total. Round the auxiliary coefficients to signs on the $D_C^1$ terms by Lemma~\ref{thm:3.2} after
multiplying by $B^{10}$. The retained cycles are edge-disjoint, so $d=2L$ suffices and the additional
error is $O(LmB^{-10})=o(1)$. Subtraction gives the same bounds locally.

Finally each $D_C^0$ has at most four charges per small block and vanishes on completed blocks. At the
two boundaries of a local prefix only $O(a)$ objects contribute, each with at most $K$ cycles. This
costs $O(aK)=O(\Delta)$. A global prefix cuts at most one block per stage with at most one object,
costing $O(mK)$. A prefix of whole groups cuts none. All signs are consistent by edge-disjointness.
\end{proof}

\subsection{Signing on the auxiliary trees}\label{sec:3.5}
We prove Lemmas~\ref{thm:3.4} and \ref{thm:3.5} by separating paths that fit in grouped lists from
paths that have bounded depth in a single order.

\subsubsection{A decomposition and two orders}\label{sec:3.5.1}
Contract all heavy edges. Start with a single vertex $S$ of the contracted tree. Assign all paths
whose projections meet $S$, delete $S$, and recurse on the components. In each component take $S$ to
be the minimal subtree spanning the attachment vertex and all ends there of earlier projected paths.
Again assign all remaining paths meeting $S$ and continue.

At most $h$ earlier paths use the attachment edge, so $S$ has at most $h+1$ leaves. The preimage of
$S$ together with the assigned paths is the support of this step. Each vertex belongs to at most two
supports. Indeed each assigned path entering a new component stays there within the preimage of the
next $S$, since the latter contains its entry and end.

For each vertex of $S$ combine its heavy preimage with all branches of the support hanging there off
$S$. Call this a location. Distinct locations of this step are joined by the light edges of $S$.

\paragraph{Within locations.}
Root each location at a representative in its heavy preimage. List its internal path ends in preorder,
giving each hanging branch one list and all other ends singleton lists. At most $h$ ends lie in a
branch, since their paths meet the preimage of $S$ through its light attachment. The side of a cut
edge away from the representative gives an interval, within a single list for a light edge.

\paragraph{Between locations.}
A path between locations through a given vertex must use one of at most $h+1$ incident edges of $S$ at
its location. With two supports this bounds the number through the vertex by $2(h+1)h$, or
$2((h+1)h+M)$ if we also keep up to $M$ internal paths per location.

List these ends in preorder of the original tree, visiting a child with most ends below it last. At most
\[
 H=Cm\big((h+1)h+M\big)
\]
intervals cover any gap. Indeed a crossing path meets the last visited vertex with an end or one of
its ancestors with an unvisited child. At each such ancestor the descent to that vertex halves the
number of ends, since the last child is still unvisited. Thus only $O(m)$ vertices matter. We take
$M=\beta\le h$, so $H\le h^3$ and $\tau H^2\le h^{-2}$.

\subsubsection{From short lists to a long order}\label{sec:3.5.2}
\begin{lemma}[Intervals of bounded depth]\label{thm:3.7}
Suppose intervals with equal endpoint magnitudes in $[1/4,1]$ have depth at most $H$ at every gap.
Assume that on every subfamily of at most $(2H+1)(H+1)$ intervals we have one of the following
guarantees with prefix error $J\ge1$.
\begin{enumerate}
\item An initial signing.
\item A reserve realizing all prescriptions with $T_O\le A(r+T_P)$, where $A\ge1$ and $r$ is the variation without grounding.
\end{enumerate}
The same guarantee holds on the full order with $O(J),O(A)$ in place of $J,A$.
\end{lemma}
\begin{proof}
Orient intervals to the right, adjusting signs and targets. In the current segment mark all ends of
earlier assigned intervals and one unassigned end, stopping if none remains. Assign all unassigned
intervals meeting a mark to this node $w$ and recurse on the gaps between and outside the marks. In
each child the only old ends come from the parent, at most $2H$ since their intervals cross a
boundary. At most $H+1$ intervals meet each mark, so the family $L_w$ at $w$ is small enough.

Put $k=\lceil6J\rceil$. From $L_w$ remove intervals greedily, keeping at each gap depth at least the
smaller of $k$ and its original depth. Each interval in the minimal remaining family $F_w$ has a
witness gap of retained depth at most $k$. Depth is at most $2k$ everywhere, since the intervals
through a gap are covered by the nearest witnesses on either side, allowing the gap itself.

Use the short guarantee on $L_w\setminus F_w$. In case 2 add $F_w$ to both reserve and pivots. With a
common choice of sign, each selected interval contributes error in that direction of magnitude at
least $3/16$ throughout its span. Where selected depth is below $k$, no other intervals of $L_w$
contribute. Elsewhere $3k/16\ge J$. Thus the contribution of $w$ may be chosen throughout in $[0,J']$
or $[-J',0]$, where $J'=J+3k$.

Visit parents before children. On the current segment only the parent can vary among previous
contributions, so their sum has range of length at most $J'$. If one-sided, oppose it. Otherwise
either sign works. This keeps the sum in $[-2J',2J']$ throughout.

For the reserve estimate it suffices to test binary labels by integration over thresholds. Let $r_w$
count changes on the ends of $L_w$. When $r_w=0$ there is no contribution. When $r_w=1$ and any
ordinary interval crosses the change, at least $k$ selected pivots cross too, paying for $r_w$ through
$T_P$. Finally $\sum_{w:r_w\ge2}r_w\le4r$. Indeed each of the $r_w-1$ middle runs on the restricted
order contains an end in a distinct original run bracketed by changes inside the segment. Charge that
run. Segments charging it contain the entire run and are nested, and a grandchild segment contains no
end of its grandparent. Thus each run is charged at most twice. Summing the short estimates proves the
claim.
\end{proof}

\subsubsection{Using the two orders}\label{sec:3.5.3}
\paragraph{Within locations.}
Concatenate the location groups in preorder of their representatives. Traverse the tree from the root
and back, inserting a closed traversal of each location at its representative. Each edge belongs to at
most two locations, so restriction gives grounded variation at most $6\operatorname{TV}_Q$.

For a correction use Lemma~\ref{thm:3.6} since $\log(2+h)=O(v)$, passing leftovers to the second
order. Initially use Lemma~\ref{thm:3.2} with $d=3$, appending a third occurrence of every chord in
group order with coefficient $(a_i-b_i)/\tau$ in a singleton list. Local and global errors are then
$O(u_0)$ and $O(m)$, and prefixes of whole groups cost $O(m\tau)$ by the appended sequence.

First place every group at its representative. Any subtree tests an interval of whole groups, costing
$O(\Delta)$. Restoring the ends only affects a cut edge in at most two locations. In each we add or
subtract the interval away from its representative, costing $O(\Delta)$ on a light edge and
$O(m\Delta)$ on a heavy one.

\paragraph{Between locations.}
Include the leftovers as above. Each subtree tests an interval and variation is at most
$2\operatorname{TV}_Q$ by traversal. For equal magnitudes use Lemma~\ref{thm:3.7}. Its short families
have size polynomial in $H$ and $\log(2+H)=O(v)$, so Lemma~\ref{thm:3.2} initially costs $O(u_0)$ and
Lemma~\ref{thm:3.6} with one list gives corrections costing $O(I)$ with factor $C\beta$. This proves
both tree lemmas for equal magnitudes.

\begin{lemma}\label{thm:3.8}
For equal magnitudes $d_i\in[1/4,1]$ there is a signing with prefix discrepancy $O(\alpha_0 I)$. For
any $f\in[-1,1]^n$ there is a random signing of mean $f$ with the same order of prefix error from $f$
in every outcome.
\end{lemma}
\begin{proof}
Apply \eqref{eq:8} to magnitudes in $[1/2,1]$, separately doubling the smaller magnitudes first. Use
Lemma~\ref{thm:2.2} for prescribed means.
\end{proof}

\paragraph{The remaining case.}
For unequal magnitudes make every chord in the second order a pivot, so $T_O=0$ there. We can handle
any prescription, including $f=0$ initially. Write
\[
 \ell_i(y)=a_i(y_{p_i}-y_{q_i})+\delta_i y_{q_i},\qquad \delta_i=a_i-b_i .
\]
Lemma~\ref{thm:3.8} signs the first terms with error $O(\alpha_0 I)=O(D_0)$ around any desired means.
Choose the means to balance the residuals.

Give $q_i$ mass $|\delta_i|$ and end a part whenever its mass reaches one. Each full part has mass in
$[1,1+\tau]$. Sign all chords between parts together with mean $f$. Their mass per part is at most
$2H\tau$ by depth at its boundaries.

Process full parts in order. For internal chords of the current part choose means
$f_i\pm\operatorname{sign}(\delta_i)/(2H)$, opposing the accumulated residual error. This shifts every
prefix of the first terms by at most $1/2$. The expected shift in the residual sum is at least
$(1-2H\tau)/(2H)>4H\tau$ in the desired direction, since $\tau H^2=o(1)$. Choose an outcome attaining
at least this much. It outweighs the previously signed residuals of the part, so the part opposes the
accumulated error while adding at most $2(1+\tau)$ in magnitude. Use unshifted means for a final short
part.

Thus residual error stays bounded even within parts. For the first terms only chords between parts and
those inside the current part contribute, giving error $O(D_0)$ and completing Lemmas~\ref{thm:3.4}
and \ref{thm:3.5}.

\subsection{A tree for all cuts}\label{sec:3.6}
\begin{lemma}[One tree for all cuts]\label{thm:3.9}
Let $H$ be a positively weighted graph on at most $2n+1$ terminals with a unit spanning chain and
weighted degree at most three. Write $t_H(y)$ for the weight of the cut of a binary labeling $y$.
There is a tree $Q$ containing the terminals, with light edges of cost one and heavy edges of cost
$m^2$, such that every $y$ extends to $Q$ with cost $O(t_H(y))$ on changing edges. Every light edge
separates a terminal cut of weight $m^{O(1)}$ in $H$.
\end{lemma}

\subsubsection{Thin spanning trees}\label{sec:3.6.1}
We deduce the form of the strong thin tree theorem \cite{OAI26} that we need from Appendix~\ref{sec:A}.
\begin{proposition}[Thin spanning tree]\label{thm:3.10}
A weighted undirected graph of minimum cut at least one contains a spanning tree crossing each cut at
most a constant times its weight.
\end{proposition}
\begin{proof}
Ignore zero weights. For an integer $b$ larger than the number of edges, replace weight $w$ by $\lceil
bw\rceil$ copies. A nontrivial cut of weight $z$ has between $bz$ and $2bz$ copies. Take $b$ large
enough to choose a dyadic sampling rate with $4(C+1)\le qb<8(C+1)$ in Lemma~\ref{thm:A.2}, using the
original graph as auxiliary graph. The sample crosses every such cut at least once and $O(z)$ times.
Take any spanning tree of it.
\end{proof}

\subsubsection{From a hierarchy to a tree}\label{sec:3.6.2}
\begin{proof}[Proof of Lemma~\ref{thm:3.9}]
First keep the chain and replace each remaining weight $w$ by $\lceil w/q\rceil$ copies, with dyadic
$q$ below all positive weights. Sample these copies at rate $q$ by Lemma~\ref{thm:A.2} with the chain
as auxiliary graph. The cut values in the resulting unweighted graph are within constant factors of
the original ones, since the chain cut bounding the additive error is present in both. Continue to
call this graph $H$. Its degrees are bounded by a constant, hence below $K=\lceil m^6\rceil$.

\paragraph{A hierarchy of connected sets.}
Following \cite{BKR03,Che24}, write $e(A,B)$ for the number of edges between disjoint sets and
$\partial C$ for the edges leaving $C$. Take $L=10\lceil\log_{4/3}(2n+1)\rceil$. Call $C$ good if
\[
 e(A,V(H)\setminus C)\le L e(A,C\setminus A)
 \qquad(A\subseteq C,\ |A|\le3|C|/4).
\]
Every nonempty good set is connected, by testing a smallest component. Any $U$ partitions into good
parts of total boundary at most $2|\partial U|$. Indeed split bad parts along violating sets $A$,
charging the new cut equally to external ends in $A$. Each end pays less than $1/L$ at most $L/10$
times, as its part shrinks by a factor of $4/3$ each time. Thus the number $z$ of newly cut edges
satisfies $z\le(|\partial U|+2z)/10$.

Starting at $V(H)$ partition each nonsingleton good $C$ into good children of size at most $2|C|/3$,
minimizing total boundary. Let $W_C$ be the multiset of ends in $C$ of edges leaving their child,
including edges leaving $C$. For any $y$, let $a_C$ count minority ends in $W_C$. Then
\begin{equation}
 \sum_C a_C=O(m^2)t_H(y). \label{eq:17}
\end{equation}
Indeed take the smaller color class $A$ in $C$, set $d=e(A,C\setminus A)$, and let $U$ unite the
children with more than three quarters of their vertices in $A$. Then $|U|\le2|C|/3$. Goodness of the
children gives $W_C(A\triangle U)\le Ld$. Each edge leaving $U$ is counted here, in $d$, or among
edges from $A$ leaving $C$. Thus $|\partial U|\le(2L+1)d$ by goodness of $C$. Repartitioning $U$
respects the size bound, so minimality gives $W_C(U)\le2|\partial U|$. Hence $a_C\le
W_C(A)\le(5L+2)d$. Sum over the $O(m)$ depths.

\paragraph{Building the tree.}
For $|W_C|\ge K$ make a hub labeled by the majority of $W_C$. For $|\partial C|\ge K$ join the hub to
its parent's by a heavy edge. Both multisets contain the ends of $\partial C$ inside $C$. If the
labels differ, each such end is a minority at one hub. Siblings use disjoint ends, so the heavy cost
is at most $2m^2\sum_C a_C/K$.

Contract the heavy links in the hierarchy for bookkeeping. Each resulting node is a connected cluster
$p$ with boundary below $K$. Build its tree from its children's trees, starting at singletons.
Contract the children in $H[p]$ and take a spanning tree, of degree below $K$. If there are fewer than
$K$ children use these edges as light links, discarding the hubs and heavy edges contracted at $p$.

Otherwise partition the spanning tree into branches of $K$ to $2K^2$ children. Repeatedly cut off a
lowest rooted subtree of size at least $K$, hence at most $K^2$ by the degree bound. Merge a small
remainder into an adjacent branch. Use tree edges within branches as light links. The hubs contracted
at $p$ form a tree, possibly a single hub. Indeed each child $U$ has a boundary end in its original
parent's multiset, and that parent either participates in a contraction or has at least $K$ children.

Join each branch to the hub tree by one light link. For now choose a uniform child $U$ of the branch
and join a fixed boundary end in $U$ to the hub of its original parent. These ends are distinct
multiset occurrences, so the sum of changing probabilities is at most $\sum_C a_C/K$.

\paragraph{Fixing endpoints.}
Let $D$ count changes on fixed links plus the changing probabilities. The fixed light links are
distinct graph edges, so \eqref{eq:17} gives $D=O(t_H(y))$. We may choose the two ends of each random
link separately, as each joins the same two components regardless of the choices.

Augment $H$ by a star of total weight one from each retained hub uniformly to its multiset. For each
random link add two new vertices, one per side, joining each to its possible endpoints with their
marginal probabilities. Each added vertex has weight one to earlier vertices, so the minimum cut is at
least one. Take a thin tree by Proposition~\ref{thm:3.10} and choose one tree neighbor of each new
vertex as the corresponding endpoint.

Call a component mixed if it contains both bits. During construction two pure components merge into a
mixed one at most $D$ times, since every such merger certainly changes bit. Hence at most $D$ mergers
join two mixed components. Give the two new vertices of each link a common bit, that of a pure side if
present. Their stars cost exactly the changing probability if a side is pure, and at most two
otherwise. The augmented cut therefore costs at most $t_H(y)+\sum_C a_C/K+3D=O(t_H(y))$. Each chosen
link changing bit uses a distinct crossing thin-tree edge.

\paragraph{Light cuts.}
After deleting a light link introduced at $p$, assign each crossing edge of $H$ to the lowest node
containing both ends. This is $p$ or an ancestor. Its ends lie in distinct children. Outside at most
one branch all children lie on the same side, since the hub tree is intact and only one branch can
contain the deletion or lose its attachment. Without hubs there are fewer than $K$ children. Thus at
each of $O(m)$ nodes at most $2K^2$ child boundaries of size below $K$ suffice, giving $O(mK^3)$.
\end{proof}

\subsection{Integer rounding by a change of coordinates}\label{sec:3.7}
Put $H=m^{10}$, $G=2+\log H$, $A_0=G^{1/4}$ and $R=2\lceil10\log H/\log A_0\rceil+2$.

\begin{lemma}[Integer rounding]\label{thm:3.11}
Let $A$ be the prefix matrix of a list of $r\le n$ chords with coefficients $a_i,-b_i$, where
$a_i,b_i\in[1/4,1]$. Thus $A_{hi}$ sums the coefficients of chord $i$ among the first $h$ occurrences.
For any $x\in\mathbb R^r$ there is $w$ with $x+w\in\mathbb Z^r$ and
\[
 \|w\|_\infty=O(D_{\rm int}),\qquad \|Aw\|_\infty=O(\alpha_0D_{\rm int}).
\]
Both errors can be bounded by $O(D_{\rm int})$ if
\begin{equation}
 \left|\frac{a_i}{b_i}-1\right|\le\frac1{100R}\qquad\text{for every }i. \label{eq:18}
\end{equation}
For $a_i=b_i$ throughout, one can achieve
\begin{equation}
 \|w\|_\infty=O(I/g),\qquad \|Aw\|_\infty=O(I). \label{eq:19}
\end{equation}
\end{lemma}

\paragraph{Reduction to close ratios.}
Group chords by which magnitude is larger and by the ratio of larger to smaller in bands
$[q,q\gamma)$, where $\gamma=1+1/(200R)$ and $q$ ranges over its nonnegative integer powers. There are
$O(R)=O(\alpha_0)$ groups. Within each group divide the larger side by $q$ and place positive
occurrences first, keeping each sign in its original order. The magnitudes stay in $[1/4,1]$ and
satisfy \eqref{eq:18}. In an original prefix each side gives an interval in this order. Restoring
$q\le4$ therefore costs a constant factor, and only prefix errors add across groups.

Assume \eqref{eq:18} and $r>0$. Stack $A$ above $I_r$ to form $M$. We seek an invertible $V$ such that
a covering theorem gives $y\in V^{-1}(\mathbb Z^r-x)$ with small $\|MVy\|_\infty$. Then $w=Vy$
suffices. The key is to choose $V$ so that its cost is a weighted sum of ranks. Section~\ref{sec:3.10}
sharpens that estimate for \eqref{eq:19}.

\subsubsection{Determinants and a covering estimate}\label{sec:3.7.1}
A lattice has \emph{determinant bound} $b$ if every rank-$k$ sublattice has determinant at least
$b^k$. Determinants are basis volumes, one in rank zero, and duals are taken within the span. For a
lattice-spanned subspace $U$, a basis of the intersection lattice extends to a lattice basis. Hence
the determinants of the intersection with $U$ and the projection onto $U^\perp$ multiply to the
original determinant. Duality exchanges intersection and projection onto the same space.

\begin{lemma}[Two families of strips]\label{thm:3.12}
Suppose the dual of a full lattice $\Lambda$ has determinant bound one. For $i=1,2$ let $T_i$ have row
norms at most one and operator norm at most $K_i\ge1$. In every translate of $\Lambda$ there is $y$
with $\|T_i y\|_\infty\le C\sqrt{\log(2K_i)}$ for both $i$.
\end{lemma}
\begin{proof}
By \cite[Theorem 4.1]{LRR26}, $\Lambda+2D=\mathbb R^r$ if the convex body $D$ supports a nonnegative
Lipschitz function $f$ with $\int f^2=1$ and $\int\nabla f\nabla f^\top\preceq I$. Append the identity
to $T_1$ for boundedness, at most doubling $K_1$. For $L_i=C'\sqrt{\log(2K_i)}$ with $C'$ large, take
the body of strips $|az|\le L_i$ over rows $a$ of $T_i$ and normalize
\[
 f(z)\propto e^{-\|z\|^2/4}\prod_{i=1}^2\prod_{a\in T_i}\psi(az/L_i),
 \qquad \psi(t)=\mathbf1_{\{|t|\le1\}}\cos\big(\pi(|t|-1/2)_+\big).
\]
Omit one factor $\psi^2(az/L_i)$ from $f^2$ and renormalize. This is a Gaussian times an even
log-concave function. Translating the Gaussian only decreases the integral by Prékopa's theorem
\cite{Pr73}, since the convolution is even and log-concave. Completing the square gives $\mathbb E
e^{taz}\le e^{t^2/2}$. Thus $|az|>L_i/2$ has probability at most $2e^{-L_i^2/8}$ and restoring the
factor keeps at least half the mass.

On $(-1,1)$ let $u=-\log\psi^2$. Since $u''\psi^2\le2\pi^2\mathbf1_{\{|t|>1/2\}}$ almost everywhere,
$\mathbb E_{f^2}u''(az/L_i)=O(e^{-L_i^2/8})$. Integrating by parts, as $f^2$ is $C^1$ and piecewise
smooth, gives
\[
 \int\nabla f\nabla f^\top=\tfrac14\int_{D^\circ} f^2(-\nabla^2\log f^2)
 \preceq \tfrac14 I+C\sum_i L_i^{-2}e^{-L_i^2/8}T_i^\top T_i\preceq I .
\]
The covering theorem now applies.
\end{proof}

\subsubsection{The rank estimate we need}\label{sec:3.7.2}
Allow any sufficiently large $H$, defining $G,A_0,R$ from it as above. A finite list of vectors $u$ is
\emph{admissible} if $\|u\|\le1$ and $\sum_u uu^\top\preceq H^{90000}I$. For a piecewise linear curve
$X$ on a finite union of intervals and a threshold function $b$, its excess for this list is
\[
 e_b(X)=\int\big(\max_u|\langle u,X'\rangle|-b\big)_+ ,
\]
with empty maximum zero.

\begin{theorem}[Weighted rank sum]\label{thm:3.13}
Take at most $H$ distinct dyadic scales $s$, powers of two times a common positive factor. Divide
their integer exponents into consecutive blocks of $J=\lceil10000\log_2 H\rceil$ positions, retaining
the indices of empty blocks. At each $s$ let $X_s$ be a continuous piecewise linear curve on $[0,1]$
starting at zero. In each block $D$ suppose $X_D=\bigoplus_{s\in D}X_s$ satisfies
\begin{equation}
 \|X_D'\|\le H^2\ \text{a.e.},\qquad
 e_1(X_D)\le H^{-100000}\ \text{for every admissible list}. \label{eq:20}
\end{equation}
Use a common finite chord list with $x_i,y_i\in[0,1]$ and $a_i,b_i\in[1/4,1]$ satisfying
\eqref{eq:18}. If at each $s$ the columns
$q_{si}=s^{-1}(a_i X_s(x_i)-b_i X_s(y_i))$
generate a lattice of rank $r_s$ with determinant bound one, then
$\sum_s sr_s=O(G^{5/2}/\log G)$.
\end{theorem}

\subsubsection{Choosing the matrix}\label{sec:3.7.3}
Take $Q=m^3$, $H=m^{10}$ and $\eta=H^{-110000}$. An atom $D$ has the shape of $MV$. Its rows are zero
or signed members of one admissible list, allowing reuse. Only that list will be tested in
Lemma~\ref{thm:3.12}. With subscripts denoting rows, define
\begin{equation}
 R_*(V)=\min_{MV=U+\sum_D c_DD}
 \left\{\max_h\left(Q\|U_h\|+\sum_D c_D\|D_h\|\right)+\eta\sum_D c_D\right\}. \label{eq:21}
\end{equation}
Use finite sums with $c_D\ge0$. The triples $(D,(\|D_h\|)_h,1)$ form a compact set, since one can
discard unused entries. Their convex hull is compact, and bounded cost bounds the coefficient sum, $U$
and $V$ since $M$ includes $I_r$. Thus the minimum is attained and sublevel sets are compact.

\paragraph{Dual form.}
We have $R_*(V)=\max\langle M^\top F,V\rangle$, over probability vectors $\lambda$ on rows and matrices $F$ satisfying
\begin{equation}
 \|F_h\|\le Q\lambda_h,\qquad
 \langle F,D\rangle\le\sum_h\lambda_h\|D_h\|+\eta
 \quad\text{for every atom }D. \label{eq:22}
\end{equation}
Indeed write the row maximum as a maximum over $\lambda$ and the weighted norms of $U_h$ as maxima
over $F_h$ with these row bounds. Substitute $U=MV-\sum c_DD$ and apply bilinear minimax between the
compact convex set of $(\lambda,F)$ with the row bounds and the cone of sums of triples. Minimizing
over the cone requires each coefficient of $c_D$ to be nonnegative, exactly \eqref{eq:22}.

\paragraph{Optimality.}
Minimize $R_*(V)$ subject to $L=V^\top\mathbb Z^r$ having full rank and determinant bound one. The
identity is feasible, and the constraints $\operatorname{vol}(V^\top B)\ge1$ for independent integer
columns $B$ are closed, including $|\det V|\ge1$. Fix a minimizer. Locally only finitely many distinct
constraints can be tight or violated, since their integer exterior products must have bounded norm
near this invertible $V$. The derivative of $\log\operatorname{vol}(V^\top B)$ is
$\operatorname{tr}(P_B V^{-1}\dot V)$ by the Gram determinant formula, with $P_B$ projecting onto the
span of $V^\top B$.

Some maximizing form in \eqref{eq:22} lies in the cone of tight derivatives. Otherwise separation
gives a direction decreasing all maximizing forms strictly and having nonnegative tight derivatives.
Adding a small positive multiple of $V$ makes those derivatives positive. A short step then improves
the minimum, since by compactness any limit of maximizers along shrinking steps is a maximizer at $V$.
Consequently for some maximizing $F$,
\[
 S=\sum_{B\ \mathrm{tight}}\theta_B P_B,\qquad \theta_B\ge0,\qquad
 Y=F^\top M=SV^{-1},\qquad R_*:=R_*(V)=\operatorname{tr} S .
\]
The final equality follows by evaluating at $V$.

\paragraph{Spectral projections.}
Call a lattice-spanned subspace $U$ tight if $\det(L\cap U)=1$. Each $P_B$ above has tight range by
the determinant bound. For two tight spaces extend a basis of their intersection lattice to a basis in
each. Combining the bases without repeating the intersection gives volume at least one, and by
projection at most the reciprocal of the common basis volume, hence at most one. Equality shows that
the sum and intersection are tight and that the parts perpendicular to the intersection are mutually
orthogonal. Thus the projections commute.

Let $P_s=\mathbf1_{[s,\infty)}(S)$, of rank $r_s$, for $s>0$. In a common eigenbasis its range is the
sum of the intersections of ranges over subfamilies of total weight at least $s$, hence tight. The
lattice $P_s V^{-1}\mathbb Z^r$ is dual to the intersection lattice there and has determinant bound
one. Indeed, projecting a tight lattice onto a lattice-spanned subspace gives determinant at most one
by the product rule. The dual intersection therefore has determinant at least one, and passing to any
finite-index sublattice can only increase it. Since $S$ expands lengths by at least $s$ on this space,
$P_sY\mathbb Z^r$ has determinant bound $s$.

\paragraph{A single curve including the coordinate rows.}
Let $j(i)$ denote the coordinate row for $i$. Column $i$ of $Y$ is
\[
 Y_{\cdot i}=a_i\sum_{h=p_i}^{2r} F_h^\top
       -b_i\sum_{h=q_i}^{2r} F_h^\top+F_{j(i)}^\top .
\]
We include the final term by a detour. Starting at zero, trace the prefix rows $F_h^\top$ in
decreasing order of $h$, in times $\lambda_h$. Just after row $p_i$, go out by $F_{j(i)}^\top/a_i$ and
back, in time $\lambda_{j(i)}/a_i$ each way. Mark the tip for the positive end and the point after row
$q_i$ for the negative end. Zero times have zero increments. Pad constantly to duration eight,
possible since $2/a_i\le8$, and divide time and values by eight. The resulting curve $X$ has speed at
most $Q$ and marked times $x_i,y_i$ satisfying $a_i X(x_i)-b_i X(y_i)=Y_{\cdot i}/8$.

For any admissible list choose a maximizing signed test in each row where the following summand is
positive, and zero otherwise. By \eqref{eq:22},
\[
 \sum_h\big(\max_u|\langle F_h,u\rangle|-\lambda_h\big)_+
 \le\langle F,D\rangle-\sum_h\lambda_h\|D_h\|\le\eta .
\]
Each prefix row contributes $1/8$ of its summand to $e_1(X)$ and each detour contributes
$2/(8a_i)\le1$ times its summand. Hence $e_1(X)\le\eta$.

\paragraph{Bounding the trace.}
Retain dyadic $n^{-2}\le s\le4Q$, at most $O(m)\le H$ scales. Smaller scales cost $O(1)$ in $\sum_s
sr_s$ since $r_s\le n$. Larger scales have rank zero since every column of $Y$ has norm at most $Q$ by
\eqref{eq:22}, while every nonzero vector of $P_sY\mathbb Z^r$ has norm at least $s$.

On eigenvectors of eigenvalue $\sigma$ let $T_s$ act by $s/\sigma$ for $\sigma\ge s$ and by zero
otherwise. Then $T_sS=sP_s$ and $\sum_s T_s^\top T_s\preceq(4/3)I$ by a geometric series. Use
$X_{s/16}=T_s X/2$ at scale $s/16$. Its normalized columns are
\[
 \frac{a_i X_{s/16}(x_i)-b_i X_{s/16}(y_i)}{s/16}
 =T_sY_{\cdot i}/s=P_sV^{-1}e_i .
\]
They generate a rank-$r_s$ lattice with determinant bound one. In any block the map
$z\mapsto\bigoplus_{s/16\in D}T_s z/2$ has norm at most one. Pulling tests back by its adjoint
preserves admissibility, so \eqref{eq:20} holds by the speed and excess bounds on $X$. Summing dyadic
scales up to each eigenvalue and applying Theorem~\ref{thm:3.13} gives
\begin{equation}
 R_*=\operatorname{tr}S\le O(1)+\sum_{n^{-2}\le s\le4Q}sr_s
 =O(g^{5/2}/\log g). \label{eq:23}
\end{equation}

\subsubsection{Applying the covering estimate}\label{sec:3.7.4}
In a minimizing decomposition \eqref{eq:21} set $B=\sum_D c_D\le R_*/\eta$. Replace the sum by
$N=\lceil m^2Q^2/\eta^2\rceil$ independent atoms drawn with probabilities $c_D/B$ and weighted by
$B/N$, using zeros if $B=0$. In each row the vector sum and sum of norms are unbiased, with expected
error in norm at most $B/\sqrt N$ by variance. Changing one sample changes either error by at most
$2B/N$. Bounded differences and a union bound over $3n$ rows therefore allow all errors at most
$R_*/Q$. Absorb vector errors into $U'$ so $\|U'_h\|\le 2R_*/Q$, with total sampled row norms at most
$2R_*$ in each row.

For each sampled atom take its underlying list, scaled by $B/N$, once per entry. Stack
$b/\max\{\|b\|,R_*/N\}$ over these entries $b$ into $T_1$. Before division the stacked norm is at most
$BH^{45000}$, so $K_1=H^{45000}N/\eta$ suffices. Take $T_2=U'/(2R_*/Q)$ with $K_2=3n$. Apply
Lemma~\ref{thm:3.12} to $V^{-1}(\mathbb Z^r-x)$, whose lattice has dual $L$. At each row the divisors
for $T_1$ sum to at most $2R_*+R_*=3R_*$. Since $K_1$ is polynomial in $m$, $w=Vy$ satisfies
\[
 \|Mw\|_\infty=O\big(R_*(\sqrt m/Q+\sqrt{\log(2m)})\big)
 =O(\sqrt G\,R_*)=O(D_{\rm int})
\]
by \eqref{eq:23}, and $x+w$ is integral. This proves the general bounds of Lemma~\ref{thm:3.11}
subject to Theorem~\ref{thm:3.13}.

\subsection{Charging a family of scales}\label{sec:3.8}

At a single scale the lattice gives a lower bound on the volume of independent columns. To get an
upper bound, we subtract two walks ending in the same short interval. The intermediate terms
telescope, leaving only jumps and the two terminal values. A walk whose terminals are far apart will
be useful again at larger scales, where it expresses a long displacement as a sum of short ones.

\subsubsection{Contracting a curve}\label{sec:3.8.1}
A \emph{contraction} is an invertible linear map $T$ of norm at most one. Its cost $-\log_2|\det T|$
bounds the loss in base-two log volume on every subspace, by completing an orthonormal basis. At scale
$s$ we weight this cost by $s$. Write $\Delta_I X$ for the endpoint increment on $I$. Disjoint
intervals may share endpoints.

\paragraph{The scan estimate.}
Suppose that for disjoint intervals $I$ within the pieces of a curve and orthonormal $u_I$,
\[
 \sum_I|\langle u_I,\Delta_I X\rangle|\le B+\lambda\,\#\{I\}.
\]
For $\delta>0$ with $\delta\ge100\lambda$, a contraction of cost $O(B/\delta)$ makes every
within-piece increment at most $\delta$ in norm. The hypothesis persists after contractions, since
every contraction is a convex combination of orthogonal maps by singular value decomposition.

Translate each piece to start at zero. Start with the zero subspace and scan the pieces, adjoining the
normalized orthogonal residual whenever the distance to the current space reaches $t\ge\delta/10$.
Each residual tests an increment of size $t$ since the last addition or the start of the piece. The
tests are orthonormal, so the dimension is at most $B/(t-\lambda)$. For $t_j=2^j\delta/10$, let $V_j$
sum the spaces obtained at all tolerances $t_i$, $i\ge j$. Then $\dim V_j=O(B/t_j)$. Shrink
$V_j\ominus V_{j+1}$ by $2^{-2j-2}$ for $j\ge0$, fixing $V_0^\perp$. The cost is $2\sum_j\dim
V_j=O(B/\delta)$ and each translated value now has norm at most
$t_0+\sum_{j\ge0}2^{-2j-2}t_{j+1}\le\delta/2$.

\paragraph{Interpolation in a block.}
We will repeatedly use the following consequence. Call the supremum of $e_b$ over admissible lists the
\emph{tested excess} at threshold $b$. For a block $D$, put $\rho_D=H^{-500}\min D$. If the tested
excess is at most $\epsilon$, then at weighted cost
\[
 O(J\epsilon\max D/\rho_D)
\]
we can approximate the contracted block curve to within $O(\rho_D)$ by a curve of speed at most
$100b$. Indeed, cut each component into pieces of $b$-mass $\rho_D$ and a possible shorter remainder.
Orthonormal tests are admissible, so the scan applies with $B=\epsilon$, $\lambda=\rho_D$. Use
$\delta=100\rho_D$, adjoining all scale projections of each residual to make the contraction act
separately at each scale. The residuals remain orthogonal and dimensions grow by at most a factor $J$.
Interpolate between cuts in $b$-mass, staying constant on the remainder. This proves the claim,
including on intervals where $b$ vanishes. Recall that $\max D/\min D\le H^{10001}$.

\begin{lemma}[Stacking columns]\label{thm:3.14}
Let at most $H$ scales be separated by factors at least $H^{80000}$. At $s$, let $Q_s$ have $k$
columns of norm at most $3H^4$ in a lattice with determinant bound $1/2$. If $\|sQ_sv\|\le H^{10}U$ at
all these scales for a fixed $v\in\mathbb R^k$, then $\|sQ_sv\|\le H^{-2000}U$ except at most $4k$
times.
\end{lemma}
\begin{proof}
Stack the matrices from largest to smallest scale. For a partial stack $A$, $L=A\mathbb Z^k$ is
discrete in the direct sum of the lattices. The quantity $2^{\operatorname{rank}L}\det L$ starts at
one and is at most $H^{7k}$ by taking independent columns. Appending $Q_s$ cannot decrease it. Indeed,
projection onto the old coordinates is onto $L$, its rank-$d$ kernel has determinant at least
$2^{-d}$, and lifts of an old basis together with a kernel basis give the claim by projection.

At unchanged rank the new span is a graph, $Q_s=TA$. The volume ratio is $\sqrt{\det(I+T^\top
T)}\ge\|T\|_{\rm op}$. Hence at most $k$ steps increase rank and at most $k$ others have $\|T\|_{\rm
op}>H^{100}$. At every remaining step
\[
 \|sQ_sv\|\le H^{100}s\|Av\|
 \le H^{110}U\Big(\sum_{f>s}(s/f)^2\Big)^{1/2}\le H^{-2000}U.
\]
\end{proof}

\noindent In particular, on separated blocks we may select one violating scale per block. Outside $4k$
blocks the estimate then holds in every factor. There is no bound on the size of $v$.

\subsubsection{The charging lemma}\label{sec:3.8.2}
Write $K=100R$, $h=G^{-6}$ and retain $A_0=G^{1/4}$ and $R$ from Section~\ref{sec:3.7}. Work on
interval components of total time $\tau\le1$. All distances are in time within a component. Curves are
continuous and piecewise linear there, with arbitrary starting values. Use the chords of
Theorem~\ref{thm:3.13}, in particular \eqref{eq:18}.

A walk traverses chords in either direction, possibly repeatedly, jumping within a component between
consecutive chords. For a traversal from magnitude $\alpha$ to $\beta$, sign its column positively at
departure and divide by $\alpha$. Multiply it by the product of the preceding gains $\beta/\alpha$.
For at most $2R$ traversals all partial products lie in $[1/2,2]$. The resulting sum $W_s$ from $z$ to
$z'$ with total gain $c$ satisfies
\begin{equation}
 s W_s=X_s(z)-cX_s(z')+\sum_{\text{jumps }(p,q)} c_{p,q}\big(X_s(q)-X_s(p)\big), \label{eq:24}
\end{equation}
where $c_{p,q}$ is the gain up to the jump.

\begin{lemma}[Charging projections]\label{thm:3.15}
Use at most $H$ dyadic scales, in blocks as in Theorem~\ref{thm:3.13}, with maximum $M\le H^{-200}$
and factors at least $H^{80000}$ between blocks. Suppose $\|X_s\|\le H^4s$, and on every block $D$,
\[
 \|X_D'\|\le H^4,\qquad e_{1+\nu_D}(X_D)\le H^{-100000}
\]
for all admissible lists, with piecewise constant $\nu_D\ge0$ satisfying $\sum_D\nu_D\le K$. The
normalized columns of a common chord list lie in lattices $L_s$ with determinant bound $1/2$. Give
each chord a fixed start. Active sublists $I_s$ increase with $s$. At most $O(H^{-8}/s)$ components
contain active starts or either end of a nonzero active column.

Label each component in consecutive intervals of fixed dyadic width $w\in[H^{100}M,2H^{100}M]$,
clipping the last one. Consider walks at $t$ of at most $2R$ active chords with jumps of length at
most $Gt$ and outer ends active starts in the same label. Suppose each such walk satisfies one of the
following.
\begin{enumerate}
\item The ends are at distance at most $H^{150}t$ and $|1-c|\le H^{-5000}t/M$.
\item Both ends lie in an exceptional set fixed for all such walks at $t$, a union of $O(H^{-8}/t)$
intervals of total length at most $H^{-50}$.
\end{enumerate}
Then for $U_s=\operatorname{span}\{q_{si}:i\in I_s\}$,
\[
 P=\sum_s s c_s(U_s)=O(R\sqrt J\,\tau+H^{-3}),\qquad
 c_s(U)=2\dim U+\log_2\det(L_s\cap U).
\]
\end{lemma}
\begin{proof}
Write $k_s=\dim U_s\le c_s(U_s)$. We first build walks with a common continuation whenever they meet.
This permits us to count the jumps of a whole family by the lengths of the intervals on which its
continuations are defined.

\paragraph{Routes.}
Pad each component on the right to a power of two for counting, keeping singletons. Use dyadic cells
of mesh in $[Gs/2,Gs)$ and fine cells of mesh in $[hs/2,hs)$, capping both at the padded length.
Assign boundary points consistently. Make a bipartite graph on two copies of the occupied coarse
cells, joining each active start on the first side to the other endpoint on the second. Coarse cells
refine labels.

Give each start label $D$ an independent even priority $L_D$, common to all scales, with
$\Pr(L_D\ge2i)=A_0^{-i}$ up to the cap $R-2$. Mark the labels attaining the cap, each with probability
at most $H^{-10}$. Score a cell by the maximum of $L_D-d$ over graph walks of length $d$ to a start
cell in $D$, allowing $d=0$. The score is at least $-1$, increases weakly with scale at each point,
and differs by exactly one across each edge by parity. Orient the edges upward.

Process scales in increasing order and cells in decreasing score. In a cell retain the intervals from
the previous scale with the same score, extending them over the gaps by assigning each gap to a
neighbor. If none survive, start one interval on the whole cell. A new interval on the start side
whose label attains its score is terminal. Otherwise choose an upward edge for it. In such a
nonterminal interval, called a state, jump to the chosen departure, traverse the edge and continue at
its landing. A terminal interval stops at its input. Old choices persist while scores stay fixed,
since an increase at the landing of the chosen edge would force one at its departure.

For each edge take the walk beginning with this edge upward and then following the route at its
landing. Its length is at most $R$ and each proper nonempty suffix is itself a shorter chosen walk.
Group walks by origin side, length and terminal label, merging all marked labels. Split each group
further by the maximal dyadic cells among its origin cells over all scales. Within such a cell every
walk persists up to the scale of that cell, since the group fixes the score.

Let $Z$ count these maximal cells with multiplicity on both sides and $W=\int Z$ on the padded intervals. Then
\begin{equation}
 \mathbb E W=O(A_0 R\tau),\qquad \mathbb E\int Z^2=O(A_0^2R^2\tau). \label{eq:25}
\end{equation}
Indeed, fix a point, side and score $a$. At most one marked group contributes. For each contributing
unmarked pair $(D,d)$ we have $L_D=a+d$ and, when $D$ first became reachable in $d$ steps, no label
had attained score $a+2$. If $N$ pairs contribute, choose $j=1,2$ of them and raise their priorities
by two. The chosen labels now form the first $j$ distinct labels reaching $a+2$, with ties ordered
deterministically. Their priorities recover the lengths. This injection gives $\mathbb E\binom Nj\le
A_0^j$. Sum over $O(R)$ scores and sides using Cauchy--Schwarz and integrate over length at most
$2\tau$. At a single cell and scale the expected group count is $O(A_0)$, since raising one winning
unmarked label makes it the unique winner and its shortest distance fixes its length.

\paragraph{The basis.}
Order the walks by increasing length, then group and origin. Split runs at gaps larger than $Gs$.
Select a walk if its first column is independent of earlier selections. Of the $k_s$ selections let
$r_s$ begin runs. Then
\begin{equation}
 \mathbb E\sum_s sr_s=O(A_0R\tau/G+H^{-6}). \label{eq:26}
\end{equation}
A maximal cell of length $d$ pays $O(d/G)$ over all scales whose mesh fits in it for the first run.
For components shorter than the mesh use the single-cell bound and the component count for nonzero
columns, paying $O(A_0H^{-8})$ per scale. Spread the price $s$ of each later beginning uniformly over
the preceding gap. As scales decrease, origin lists only lose points within a maximal cell. A gap at a
point can therefore only grow until the point leaves the range. The first density is at most $1/G$ and
subsequent densities decrease geometrically. Now apply \eqref{eq:25}.

From each selected $W_s$ subtract its immediate predecessor in the run, if any, selected or not. In
the resulting vectors $u_i$ the suffix columns and predecessor's first column lie in the earlier span.
The transformation is triangular with diagonal magnitudes $1/\alpha\ge1$, so
\begin{equation}
 \operatorname{vol}(u_1,\ldots,u_{k_s})\ge\det(L_s\cap U_s),\qquad \|u_i\|\le H^6. \label{eq:27}
\end{equation}
Reversing the first walk, jumping across the origin gap and following the second gives a walk between
terminals with gain $c_2/c_1$. Its sum times $c_1$ equals the difference up to sign, by \eqref{eq:24}.

\paragraph{Terminal values.}
Move marked terminals to one active start per fine cell, adding jumps of length at most $hs$. Let
$M_s$ span the representative values. As there are $O(\tau/(hs)+H^{-8}/s)$ relevant cells before
marking, $\mathbb E\sum_s s\dim M_s=O(H^{-7})$.

For unmarked pairs the terminals lie in the same label. Use alternative 1 whenever possible. The gain
error after division by $s$ is $O(H^{-4996})$. Count terminal intervals shorter than $hs$ as extra
jumps. For each remaining \emph{long} interval $I$ at $t$, $ht\le |I|\le H^{150}t$. Write the joined
sum at any scale $f$ as $Q_fv$, using one column per traversal with the same coefficients at every
scale. If $b\le2RGt$ is the total jump length, \eqref{eq:24} gives
\[
 \|fQ_fv\|\le H^{10}(|I|+b+t),
\]
since $|1-c|\|X_f\|\le H^{-4996}t$. By Lemma~\ref{thm:3.14}, outside at most $8R$ blocks, $\Delta_I
X_f$ is the signed sum of the jump increments with coefficients of magnitude at most two, up to
$H^{-1800}t$ in every factor. Here the columns need only belong to the common list. For alternative 2
merge overlapping exceptional intervals and fix one representative in each.

\paragraph{Counting jumps.}
In each state call the part within $hs$ of its departure the core. Let $B_s$ sum the lengths outside
the cores and of within-run origin gaps longer than $hs$, with multiplicity. Then
\begin{equation}
 \sum_s B_s=O((R\tau+W)\log G). \label{eq:28}
\end{equation}
A point first attaining a score at $t$ has jump length at most $Gt$, fixed until the next increase. It
lies outside the core for $O(\log G)$ scales per score. For gaps use the same count, since their
length divided by scale increases at least geometrically as scales decrease and must lie in $(h,G]$.

Give a long interval $I$ at $t$ mass $m(I)$ equal to $10Rht$ plus its suffix travel outside cores and
its origin gap if longer than $ht$. This covers all travel. For $d$ disjoint such intervals,
\begin{equation}
 \sum_I m(I)\le10Rhtd+4B_t. \label{eq:29}
\end{equation}
Each gap occurs once per group. Every state determines one terminal, shared by at most two disjoint
intervals with at most two routes each.

\paragraph{Paying for terminal intervals.}
We describe a rule also used in Section~\ref{sec:3.10.7}. Process blocks from small to large, keeping
nested or disjoint intervals, initially none. Before block $D$ use the measure $\mu_D$ of density
$m(I)/|I|$ on each maximal interval (root) and one elsewhere. Put $q(I)=\mu_D(I)$ for candidates in
$D$. From any specified candidates we can choose disjoint ones covering half their union in this
measure, by taking alternate members of a minimal cover in order of left endpoints and choosing the
better parity.

Insert the chosen intervals as roots, keeping enclosed roots as children. Discard partially
intersected roots with their histories. At an insertion at $t$, at most two old roots extend across
its boundaries, each of length $o(ht)$ by block separation. Thus the total mass increases by at most
$2m(I)-q(I)$ per insertion, including restoration of density one on uncovered fragments. To test a
block use the roots \emph{before} insertion. Temporarily open every root exceptional for that block,
recursively exposing children until no exceptional root remains. Opening $I$ puts back at most
$q(I)+2m(I)$ in positive density change by the same boundary estimate. Each inserted interval opens in
at most $8R$ blocks.

Here take as candidates the long intervals with $q(I)\ge4m(I)$. Density never exceeds one, and
$\sum_{\rm inserted} q(I)\le2\tau$. Write $F_s$ for the union of all long intervals at $s$ and
$k_D=\sum_{s\in D}\mathbf1_{F_s}$. Before opening, the integral of $\sqrt{k_D}$ on the candidate union
costs at most $2\sqrt J$ times the sum of inserted $q(I)$ in $D$. For the rest, take disjoint half
covers separately at each scale $s$. Their union costs at most eight times the sum of masses in the
cover. Use \eqref{eq:29} with $d\le k_s$.

Off the exposed roots set $a_D=1$, $v_D=\nu_D$. On an exposed root $I$ put
\[
 a_D=3m(I)/|I|,\qquad v_D=\frac2{|I|}\sum_{\text{jumps }T\text{ of }I}\int_T\nu_D.
\]
Thus $a_D\le1$ and is at most three times the density after opening. The cover and opening estimates give
\begin{equation}
 \sum_D\int\sqrt{k_D}\,a_D\le C\Big(R\sqrt J\,\tau+RhP+\sum_s B_s\Big),\qquad
 \sum_D\int v_D\le K\tau+2K\sum_{\rm inserted}m(I)=O(K\tau). \label{eq:30}
\end{equation}
For the latter charge the jumps even at every later block, using $\sum_D\nu_D\le K$.

\paragraph{One interpolation per block.}
Interpolate $X_D$ linearly on the exposed roots. The uniform change is $o(\rho_D)$ by speed and
separation. For an admissible list let $e$ be the original excess integrand at $1+\nu_D$. Then
$\|e\|_1\le H^{-100000}$ and $\|e\|_2\le H^{-49000}$ by speed. On $I$ the jump representation uses the
same coefficients in every factor, with error at most $\sqrt JH^{-1800}t\le m(I)$. Thus the largest
tested speed there is at most
\[
 a_D+v_D+\frac2{|I|}\sum_{\text{jumps }T}\int_T e.
\]
At each earlier scale the exposed intervals are disjoint. As in \eqref{eq:29}, suffix travel has
bounded multiplicity and origin gaps have multiplicity at most $Z$. Cauchy--Schwarz over the domain
and summation over at most $H$ scales bound the tested excess at $a_D+v_D$ by $H^{-48000}(1+\|Z\|_2)$.

Apply the block interpolation of Section~\ref{sec:3.8.1} and split its derivative in proportions
$a_D:v_D$. The contracted curve is within $O(\rho_D)$ of $\bar Y_D+\bar Z_D$ with
\begin{equation}
 \|\bar Y_D'\|\le100a_D,\qquad \|\bar Z_D'\|\le100v_D. \label{eq:31}
\end{equation}
Total weighted cost is at most $H^{-30000}(1+\|Z\|_2)$. At each $s$ also shrink by $H^{-10}$ the span
of the images of $M_s$, the exceptional representatives and the $r_s$ run beginnings. This costs
$O(G(\dim M_s+H^{-8}/s+r_s))$ before weighting. Apply each contraction also to the approximants.

\paragraph{Representing jumps by paths.}
In \eqref{eq:24} keep the $\bar Z_s$ part of all jumps and the $\bar Y_s$ part outside cores and on
origin gaps longer than $hs$. Keep both parts on long terminal intervals and on moves to exceptional
representatives. Short terminal intervals and marked moves need only $\bar Z_s$. The remainder after
division by $s$ has norm at most $1/32$. Indeed, omitted pieces cost $O(Rh)$, interpolation
$O(R\rho_D/s)$, and shrunken values and gain errors $O(H^{-6})$. A run beginning is wholly remainder.

Subdivide a separate copy of each state at all relevant points, including core boundaries. Connect its
departure to its landing in the successor state, if any, with a zero vector. This is a forest since
scores increase and each state has at most one successor. On state $A$ multiply the retained
increments by $p_A$, the reciprocal of the product of gains from $A$ to termination. Then $1/2\le
p_A\le2$ and $p_{A'}/p_A$ is the gain to the successor. A suffix is now one path with multiplier equal
to its arrival gain divided by $p_A$.

In each component add a line carrying all $\bar Z_s$ increments and a second carrying $\bar Y_s$
increments on $F_s$, long origin gaps and exceptional intervals, zero elsewhere. Each represented part
before division by $s$ uses at most eight paths with multipliers bounded by four, two for suffixes,
two for the origin gap and four for terminal terms. The sum $V_s$ of edge norms satisfies
\[
 V_s\le C\Big(B_s+H^{-50}+\int_{F_s}\|\bar Y_s'\|+\int\|\bar Z_s'\|\Big)
\]
since at most two state chains cover a point. Within $D$ the summed integrands are at most
$100\sqrt{k_D}\,a_D$ and $100\sqrt J\,v_D$. By \eqref{eq:25}, \eqref{eq:28}, \eqref{eq:30} and
$A_0\log G=O(\sqrt J)$,
\begin{equation}
 \mathbb E\sum_s V_s\le C(R\sqrt J\,\tau+RhP+H^{-10}). \label{eq:32}
\end{equation}

\paragraph{A volume bound.}
The signed path matrix of a forest has all minors bounded by one in magnitude. Complete the columns of
a minor by unit columns for omitted edges and multiply by the reduced incidence matrix, removing one
vertex per component. This multiplier has determinant $\pm1$ by leaf elimination, and the product is a
reduced incidence matrix with determinant $0,\pm1$ by column expansion or row dependence. Thus the
path combinations have order-$d$ minors bounded by $32^d$.

More generally, suppose $k$ vectors equal remainders of norm at most $1/32$ plus combinations of edge
vectors of norms $\ell_e$ divided by $s$, with coefficient minors bounded by $C^d$ in order $d$.
Expand their exterior product, collecting distinct edge sets. Its norm is at most
\[
 \sum_{d=0}^k\binom kd32^{d-k} C^d\!\sum_{|F|=d}\prod_{e\in F}\frac{\ell_e}s
 \le 16^{-k}\prod_e(1+32C\ell_e/s).
\]
Here the product is at most $\exp(1024 V_s/s)$. Compare with \eqref{eq:27}, adding the contraction
costs to the log volume loss. This yields
\[
 P\le C'\sum_s\big(V_s+Gs(\dim M_s+r_s)\big)+O(H^{-6}(1+\|Z\|_2)).
\]
Take expectations and use \eqref{eq:25}, \eqref{eq:26}, the marked dimension estimate and
\eqref{eq:32}. We obtain $P=O(R\sqrt J\,\tau+RhP+H^{-3})$. Absorb the term in $P$ since $Rh=o(1)$.
\end{proof}

\subsection{Records on a fixed family of curves}\label{sec:3.9}
We prove Theorem~\ref{thm:3.13}. When many larger blocks witness displacement at a point,
Lemma~\ref{thm:3.15} lets us discard nearby chords at smaller scales. The witnesses always use the
same curves, so they can test chords from any later part of the recursion.

\subsubsection{Rank accounting}\label{sec:3.9.1}
Halve all values and scales, preserving normalized columns. Split the blocks of $J=\lceil10000\log_2
H\rceil$ exponent positions by their original indices modulo ten. In each class distinct blocks are
separated by factors at least $H^{80000}$. Work in one class.

For the current lattice $L_s$ use potential $s(\operatorname{rank} L_s-D(L_s))$, where
\[
 D(L)=\max_{\Gamma\subseteq L}(-\log_2\det\Gamma)
\]
over sublattices, including rank zero. The maximum exists by discreteness of exterior powers and is
initially zero. A contraction lowers potential by at most its weighted cost. For a lattice-spanned
space $U$, lift a sublattice basis from the projection and adjoin a basis of $L_s\cap U$ to get
\[
 D(P_{U^\perp} L_s)\le D(L_s)+\log_2\det(L_s\cap U).
\]
Thus projecting away a rank-$d$ sublattice of determinant below $2^{-d}$ never lowers potential.
Repeat this operation whenever necessary to restore determinant bound $1/2$. Given this bound,
projecting away $U$ costs at most $sc_s(U)$ in the notation of Lemma~\ref{thm:3.15}. Also $c_s$ is
subadditive on sums. Indeed, extend a basis of the intersection lattice to a basis on either side. The
joined volume, counting common vectors once, is at most the product divided by the common volume, by
projection. This gives submodularity, and $c_s\ge0$.

\paragraph{The fixed curves.}
Initially $s\operatorname{rank} L_s=O(1)$ at each scale $s$. The tested bound gives scan budget
$1+H^{-100000}$ with zero allowance on $[0,1]$. Scanning at $s/16$ brings all generators below $1/4$
in norm since the curve starts at zero. Their independent volume was at least one, so the cost
$O(1/s)$ bounds the rank. This scan is only an estimate. By speed and minimum lattice length, nonzero
ranks have $s\le2H^2$. Drop zero ranks and all blocks still meeting $s>H^{-200}$, at cost $O(G)$ since
they occupy only $O(G)$ dyadic positions.

Now scan at $H^4s/4$ on the whole interval, paying $O(H^{-4})$ in potential per scale. Restore
determinant bound $1/2$. Fix these curves $X_s$ and lattices for testing throughout. Thus $\|X_s\|\le
H^4s/4$ and the block curves $X_F$ have speed at most $H^2/2$ and tested excess at threshold $1/2$ at
most $H^{-100000}$, since adjoints of contractions preserve admissibility.

\subsubsection{Recording displacement}\label{sec:3.9.2}
Bisect the ordered nonempty blocks as evenly as possible, with larger scales on the left. Visit the
left subtree completely before the right. Identify a node $N$ with its scales and put $m_N=\min N$.

At depth $j$ the node has disjoint closed components, possibly points, and a common chord list with
ends in the domain. The columns at $s\in N$ are contractions or projections of the fixed columns,
belong to the current lattice and span it over the reals. At most $1+jH^{-20}/s$ components contain
ends of nonzero columns at $s$. Start with $[0,1]$ and the fixed data. Retain just a union of real
column bases, one per scale, leaving the lattices unchanged. This keeps $O(1/m_N)$ chords by the
initial rank bound and dyadic spacing. Take each component to the hull of its retained ends,
discarding empty ones.

Cut at retained ends and at the grid of step $H^{-100}m_N$ from zero. Exclude relatively open strips
of radius $H^{-200}m_N$ around cuts, including singletons, in a set $Z_N$ of length $O(H^{-100})$.
Outside the strips in a segment $I$, a block $F$ of $N$ \emph{records} $x$ if some unit $u$ satisfies
\begin{equation}
 \langle u,X_F(x)-X_F(v)\rangle\ge\gamma(x-v)\quad(v\in I,\ v\le x),
 \qquad \gamma=H^{-40}. \label{eq:33}
\end{equation}
These sets are closed by compactness and finite unions of intervals and points. Within a linear piece
a witnessing direction continues to work to the right, since its slope is at least $\gamma$. Each
record tests at least the preceding $H^{-200}m_N$ units of length.

\paragraph{Curves used at this node.}
Call $F$ live on the union $S$ of its records and $Z_N$. We can replace its derivative on $I$ by
\[
 p X_F'+e,\qquad 0\le p\le\mathbf1_S,\qquad \|e\|\le\gamma
\]
while preserving both end values. Indeed, the running maximum of $\langle
u,X_F(x)\rangle-\gamma\|u\|x$ can increase only on $S$. Hence
\[
 \langle u,\Delta_I X_F\rangle\le\int_{S\cap I}\langle u,X_F'\rangle_++\gamma\|u\|\,|I|.
\]
The right side is the support function of the possible integrals of the displayed derivative, a
compact convex set since $p,e$ can be taken constant on a finite subdivision. This proves the
assertion.

Apply the node's linear maps to these curves. They agree with the current columns at retained ends,
have speed at most $H^2$ and tested excess at threshold one at most $H^{-100000}$. The grid ensures
$\|X_s^{\rm work}\|\le H^4s$ directly, since the distance to a cut is at most $H^{-100}m_N$. Each
child constructs its working curves anew from the fixed curves and the inherited linear maps.

\paragraph{Time.}
With $a$ live blocks at a point, take time density $\mu=\max\{H^{-2},\min(1,a/K)\}$ and total time
$\tau=\int\mu$. Put $\nu_F=\mu^{-1}-1$ where $F$ is live, zero elsewhere. Then $\sum_F\nu_F\le K$. In
time the working curves have speed at most $H^4$ and tested excess at $1+\nu_F$ at most $H^{-100000}$.
On live pieces both speed and threshold scale by $1/\mu$, and elsewhere the speed is at most
$H^2\gamma<1$.

\subsubsection{Processing the tree}\label{sec:3.9.3}
The history comprises all completed nodes, whose scales exceed the current ones. Let $r_C(x)$ count
blocks recording $x$ in node $C$, zero outside its domain. A point is saturated if at some depth $d$,
\begin{equation}
 \sum_{\substack{C\ \text{in the history}\\\operatorname{depth}(C)=d}}
          \min(K,r_C(x))\ge3K. \label{eq:34}
\end{equation}
This is a finite union of closed intervals and points. The cap allows us to ignore any one node at the
witnessing depth and still have $2K$ distinct recording blocks.

On entry the domain is unsaturated. Pass the list and maps to the left child $A$ and take bases and
hulls. When $A$ is complete, the newly saturated set $D$ in the parent domain lies in the domain of
$A$, since each point has a new record there. For the right child $B$, at each $s\in B$ project away
all columns with an end within parent time $H^{20}s$ of $D$ in its component. Restore the determinant
bound and take a surviving basis. Delete $D$ and take hulls in the remaining pieces for the union of
the bases. Both children thus enter with unsaturated domains. A newly cut piece containing an end of a
surviving nonzero column at $s$ had time at least $H^{20}s$ before taking hulls. This proves the
claimed component bound by induction.

\paragraph{Leaves.}
At a leaf $F$ interpolate the working curve at threshold $1+\nu_F$ by Section~\ref{sec:3.8.1}. The
weighted cost is $O(H^{-80000})$ and by Cauchy--Schwarz the factor lengths sum to at most $100\sqrt
J\int(1+\nu_F)=O(K\sqrt J\,\tau)$. Scan these factors within components at $s/16$ using length as
budget. Shrink by $H^{-10}$ the span of the images of one basepoint value per component with a nonzero
column end, costing $O(G(s+jH^{-20}))$ after weighting at $s$. Including the $O(\rho_F)$ interpolation
error each generator now has norm below $1/4$. Independent generators had volume at least
$2^{-\operatorname{rank} L_s}$, so the combined cost bounds the weighted rank. Discarding the leaf
costs $O(K\sqrt J\,\tau+H^{-4})$ in potential.

\subsubsection{Paying for a projection}\label{sec:3.9.4}
Apply Lemma~\ref{thm:3.15} to the parent working curves on $B$ twice, designating each end in turn as
start. Activate chords whose start is within parent time $H^{20}t$ of $D$ at $t$. The lists increase
with $t$, and subadditivity of $c_t$ pays for their sum. The component bound gives $O(H^{-8}/t)$
components with nonzero ends. A component containing an active start meets $D$, hence contains an end
retained by $A$. There are $O(1/m_A)=O(H^{-8}/t)$ such components.

Put $M=\max B$ and use the label width of Lemma~\ref{thm:3.15}. Check the walk condition on the
\emph{fixed} curves, where every original chord belongs to the lattice at every historical scale. For
a walk as in that lemma let $z,z'$ be its outer ends, $d$ their distance in parent time, $b\le2RGt$
the sum of jump lengths in that time, and $c$ the gain. Write $Q_fv$ for the sum in \eqref{eq:24}, and
$W_F=\bigoplus_{f\in F} fQ_fv$. Ordinary lengths are at most $H^2$ times the corresponding time
lengths, so
\begin{equation}
 \|W_F-X_F(z)+cX_F(z')\|\le H^5 b. \label{eq:35}
\end{equation}
Put $U=d+b+t$ and $\lambda=U/|1-c|$, taking infinity when $c=1$. Choose nearest points of $D$ for
$z,z'$ in their component and order them as $y_0\le y$. Their ordinary distance is at most
$H^2(2H^{100}M+2H^{20}t)$. Thus $y_0$ is in the segment of every historical record at $y$, since
$m_C\ge H^{80000}M$ for every historical node $C$.

At a depth witnessing \eqref{eq:34} for $y$, call a node small if $\max C\le H^{-10000}\lambda$ and
large if $m_C\ge H^{10000}\lambda$. At most one is neither by separation. Thus there are $K$ distinct
recording blocks of one kind.

\paragraph{Small nodes.}
On these blocks $|1-c|\,\|X_F(z')\|\le\sqrt J H^{-9996}U$, so \eqref{eq:35} gives $\|W_F\|\le
H^{10}U$. By Lemma~\ref{thm:3.14} at most $8R<K$ blocks are exceptional. On a remaining block
\eqref{eq:33} and \eqref{eq:35} give
\[
 H^{-40}(d-2H^{20}t)\le\|X_F(y)-X_F(y_0)\|
 \le 2H^{24}t+H^5b+2\sqrt J H^{-2000}U .
\]
Hence $d\le H^{150}t$. Also $\lambda\ge H^{10000}\max F\ge H^{90000}M$, so $|1-c|\le H^{-5000}t/M$. This is alternative 1.

\paragraph{Large nodes.}
Here division by $1-c$ lets us compare different walks. On every fixed block
\begin{equation}
 \left\|\frac{W_F}{1-c}-X_F(y)\right\|\le H^6\lambda+H^{24}t. \label{eq:36}
\end{equation}
Indeed, replace $X_F(z)$ by $X_F(z')$ before division at cost $H^4d$ in \eqref{eq:35}, then move $z'$
to $y$ after division over time at most $d+H^{20}t$. We used $d\le O(\lambda)$.

Choose $K$ large records at $y$ and let $C$ be their node of smallest minimum, so $\lambda\le
H^{-10000}m_C$. Group walks by $C$ and by the cell of $y$ on an ordinary mesh $H^{-250}m_C$. For two
in a group with $y_1\ge y_2$, put $\Delta=y_1-y_2$. The point $y_2$ is in every chosen segment at
$y_1$. On these $K$ blocks subtract the two normalized walks in \eqref{eq:36}. This combination of at
most $4R$ columns differs from $X_F(y_1)-X_F(y_2)$ by at most $H^{-9900}m_C$, since $t\le
H^{-80000}m_C$. Apply Lemma~\ref{thm:3.14} with $U'=\Delta+H^{-9900}m_C$, using ordinary speed for the
hypothesis. The coefficients may be arbitrarily large. On one of the $K>16R$ blocks,
\[
 H^{-40}\Delta\le\sqrt JH^{-2000}U'+H^{-9900}m_C,\qquad \Delta\le H^{-9800}m_C.
\]
Each walk's ends lie within ordinary distance $H^2(d+H^{20}t)\le H^{-9900}m_C$ of its point $y$. The
group therefore fits in an interval of length $H^{-9700}m_C$. There are $O(H^{250}/m_C)$ intervals per
node and $O(H)$ nodes. Their total length is below $H^{-50}$ and their number is $O(H^{-8}/t)$. Merge
overlaps and intersect with components containing active starts. This adds at most the number of such
components to the count, and passing to time only shortens the intervals. This proves alternative 2.

\subsubsection{Total time}\label{sec:3.9.5}
The floors cost $O(H^{-1})$ over all nodes, and even charging the union of all strips at every node
costs $O(H^{-98})$. Elsewhere fix a point and a depth. On entry to the last node there containing the
point, \eqref{eq:34} bounds the combined earlier density by three. This node adds at most one.
Integrate and sum over the $O(G)$ depths to obtain $\sum_N\tau_N=O(G)$.

Each internal node pays $O(R\sqrt J\,\tau_N+H^{-3})$ by Lemma~\ref{thm:3.15}, and each leaf pays
$O(K\sqrt J\,\tau_N+H^{-4})$. Initially the potential was the weighted rank sum and nothing remains.
Restoring the discarded scales, summing the ten classes and undoing the halving gives
\[
 \sum_s s r_s=O(R\sqrt J\,G)=O(G^{5/2}/\log G),
\]
as $K=100R$, $R=O(G/\log G)$ and $J=O(G)$. This proves Theorem~\ref{thm:3.13}.\hfill$\square$

\subsection{A sharper estimate for equal magnitudes}\label{sec:3.10}
We prove \eqref{eq:19} in Lemma~\ref{thm:3.11}. When $a_i=b_i$ every gain equals one, so the common
tail of two walks cancels exactly. We will charge a gap of length $d$ only $O(s\log(1+d/s))$ at scale
$s$. To avoid paying at every depth for the same displacement, we will share part of each increment
across the recursion.

\subsubsection{Reduction to a trace bound}\label{sec:3.10.1}
Keep $m=\log(2+n)$, $H=m^{10}$, $G=2+\log H$, $Q=m^3$ and $\eta=H^{-110000}$. In this subsection use
\[
 L=\lceil40\log_2 H\rceil,\quad R=L+4,\quad K=100R,\quad
 b_0=\lceil10\log_2 G\rceil,\quad\delta=\frac{\alpha}{100R}.
\]
Fix $0<\alpha<1/100$ sufficiently small at the end. Subscripts on $O$ specify dependence on $\alpha$.

Apply Section~\ref{sec:3.7} to $M=[A^\top,G I_r]^\top$. As there, $Y=F^\top M=SV^{-1}$, and for
$P_t=\mathbf1_{[t,\infty)}(S)$ the lattice $P_tV^{-1}\mathbb Z^r$ has determinant bound one.
Section~\ref{sec:3.7.4} gives $\|Mw\|_\infty=O(\sqrt G\operatorname{tr}S)$ with $x+w$ integral. Since
$G=\Theta(g)$, it suffices to show
\begin{equation}
 \operatorname{tr} S=O(G^2). \label{eq:37}
\end{equation}
By \eqref{eq:22}, $\|F_h\|\le Q\lambda_h$ and $\sum_h(\max_{u\in U}|\langle
u,F_h\rangle|-\lambda_h)_+\le\eta$ for each admissible list $U$, by choosing a maximizing signed test
in each contributing row. Trace just the prefix rows in reverse order from zero in times $\lambda_h$,
extending constantly to time one. This curve $X$ has speed at most $Q$ and tested excess at one at
most $\eta$. With $x_i,y_i$ the marked times of the two occurrences and $f_i,\lambda_i^*$ the
transposed coordinate row and its weight,
\[
 Y_{\cdot i}=a_i(X(x_i)-X(y_i))+G f_i,\qquad
 \|f_i\|\le Q\lambda_i^*,\quad\sum_i\lambda_i^*\le1.
\]

For dyadic $n^{-2}\le t\le4GQ$ put $s=t/2$. Let $B_s$ multiply an eigenvector of eigenvalue $\theta\ge
t$ by $t/(2\theta)$ and vanish otherwise. Then $B_sY=sP_t V^{-1}$ and $\bigoplus_s B_s$ has norm at
most one by geometric summation. There are $O(m)\le H$ scales. Smaller scales contribute $O(1)$ since
$r\le n$, and larger ones vanish since columns of $Y$ have norm at most $(G+1)Q$ and $P_tY\mathbb Z^r$
has minimum length at least $t$. Thus $\operatorname{tr} S\le O(1)+2\sum_s s\operatorname{rank}
P_{2s}$.

\subsubsection{Preparing the scales}\label{sec:3.10.2}
We first make the coordinate terms small. During preparation use the restoration of
Section~\ref{sec:3.9.1}, applying every map also to $B_s$ and $B_sX$. The total rank lost in
restorations is at most the total contraction cost, since a contraction increases the deficit by at
most its cost and each restoration reduces it by at least the rank removed.

\paragraph{Increasing lists.}
At $s$ take indices with $GQ\lambda_i^*>\delta s$ and put $v_i=B_s f_i/(Q\lambda_i^*)$. Shrink by
$1/Q$ the eigenspace of $\sum_i v_i v_i^\top$ above $H^{100}$. Its dimension is at most $GQ/(\delta s
H^{100})$ by trace, so total weighted cost is $o(1)$. In the complementary space normalize the
projections of $v_i$ of length at least $1/Q$. This gives an admissible list since the outer products
sum to at most $Q^2H^{100}I$. The dual test bound pulled back by $B_s^\top$ gives, after shrinking,
$\|B_s f_i\|\le2\lambda_i^*+e_{si}$ with $e_{si}\ge0$ and $\sum_i e_{si}\le\eta$. Indeed the shrunken
part and each ignored short projection contribute at most $\lambda_i^*$ each. Put $e_{si}=0$ for
indices outside the initial test.

Permit $i$ at $s$ if $G(2\lambda_i^*+\sum_f e_{fi})\le\delta s$. These lists increase, and $G\|B_s
f_i\|\le\delta s$ for each permitted index, directly for untested indices. The excluded columns cost
at most
\[
 \sum_s s\,\#\{\text{forbidden indices at }s\}
 \le (2G/\delta)\sum_i(2\lambda_i^*+\sum_f e_{fi})=O_\alpha(G^2)
\]
in weighted rank. Use the lattice generated by the permitted columns, which had determinant bound one
before shrinking, and restore bound $1/2$. Project all data onto its span if necessary.

\paragraph{Scans and blocks.}
As in Section~\ref{sec:3.9.1} halve the maps and scales, keep the normalized columns and form ten
block classes. The same scan at $s/16$ proves $s\operatorname{rank}=O(1)$, since the additional
normalized term has norm at most $2\delta$ and independent volume is at least
$2^{-\operatorname{rank}}$. Again nonzero ranks have $s=O(H^2)$. Discard blocks meeting $s>H^{-200}$
at cost $O(G)$, scan at $H^4s/4$ and restore determinant bound $1/2$.

\paragraph{Fixed data.}
At each remaining scale let $k_s$ be the rank. In one class we need
\begin{equation}
 P_{\rm tot}=\sum_s sk_s=O(G^2). \label{eq:38}
\end{equation}
Write $X_s^0=B_sX$ for the fixed curves with the updated maps. We have $sk_s=O(1)$, $\|X_s^0\|\le H^4s/4$ and
\begin{equation}
 sq_{si}=a_i(X_s^0(x_i)-X_s^0(y_i))+GB_s f_i,\quad
 G\lambda_i^*,\, G\|B_s f_i\|\le2\delta s,\quad \|f_i\|\le Q\lambda_i^* \label{eq:39}
\end{equation}
on permitted columns. Each is permitted at every larger scale. Every independent list of $d$ fixed
columns has volume at least $2^{-d}$. A block curve $X_D^0$ has speed at most $H^2/2$ and tested
excess at $1/2$ at most $\eta$. For $B_D=\bigoplus_{s\in D}B_s$ we also have
\begin{equation}
 \sum_i\big(\max_{u\in U}|\langle u,B_D f_i\rangle|-\lambda_i^*\big)_+\le\eta
 \quad\text{for every admissible }U. \label{eq:40}
\end{equation}

\paragraph{Plan for proving \eqref{eq:38}.}
Select $k_s$ independent columns at each $s$ and make triangular changes as in Lemma~\ref{thm:3.15}.
From now on all contractions are for the final volume estimate only. Each node of time $\tau$ can
spend $O_\alpha(G\tau)$ on local travel and terminal comparisons, plus a small multiple of its
selected weight. The increments shared across depths will cost $O(G^2)$ in all.

\subsubsection{Records and short walks}\label{sec:3.10.3}
\paragraph{Recursion and time.}
Use the tree, cuts, strips, records \eqref{eq:33} and working curves of Section~\ref{sec:3.9.2} with
the fixed $X_D^0$. Keep one common list per node, retaining a union of bases of the permitted columns
modulo previously charged spans, chosen from the incoming list. Again this retains $O(1/m_N)$ chords.
Take hulls as before. At node $N$ the ordinary derivative on each segment is
\[
 (X_{D,N})'=p_{D,N}(X_D^0)'+e_{D,N},\quad
 0\le p_{D,N}\le\mathbf1_{\{D\text{ live}\}},\quad\|e_{D,N}\|\le H^{-40}.
\]
It preserves values at the cuts. Use the same time density $\mu_N$, time $\tau_N$ and thresholds
$1+\nu_D$ as before. In node time the working block $X_D$ has speed at most $H^4$ and tested excess at
most $H^{-100000}$.

\paragraph{Charging columns.}
A point now saturates as soon as $2K$ \emph{distinct} blocks record it in completed nodes. Pass to the
left child as before. Upon its completion let $D_{\rm sat}$ be the newly saturated set in the parent
domain. At all right-child scales $s$ charge first the positive starts and then the negative starts.
Call each pass an activation. Its active chords are all permitted chords in the parent list whose
designated start lies within parent time $H^{20}s$ of $D_{\rm sat}$ in its component, including
previously charged chords. Their lists increase with scale. Charge their span by selecting independent
columns modulo earlier selections as in Section~\ref{sec:3.10.4}. Delete $D_{\rm sat}$, then take
bases and hulls for the right child. At leaves complete each basis. All domains and active lists
depend only on spans and can be fixed before random choices. If $P$ sums $s$ over selections in an
activation, then $\sum P\le P_{\rm tot}$ in every outcome.

The component counts of Section~\ref{sec:3.9.3} apply. At most $O(H^{-8}/s)$ components have active
starts since each meets the left child's domain. At depth $d$ at most $1+dH^{-20}/s$ have ends of
permitted columns outside the charged span at $s$, by counting newly cut pieces of parent time at
least $H^{20}s$.

\paragraph{Time over the whole tree.}
Let $E_D$ be the set where $D$ is ever live with fewer than $K$ live blocks in its node. In ordinary length,
\begin{equation}
 \sum_N\tau_N=O(G),\qquad \sum_{N\ {\rm leaf}}\tau_N=O(1),\qquad
 \sum_D|E_D|=O(K). \label{eq:41}
\end{equation}
Ignore the negligible floors and union of strips as before. A child record implies a parent record
since the ends are a subset, the grid coarsens by a dyadic factor, and the backward test extends at
least as far. At a fixed point nodes having at least $2K$ live blocks form a chain. Indeed a left
sibling of that size excludes the point from the right. Along right turns the completed left siblings
have fewer than $2K$ live blocks altogether by nonsaturation on entry. At the chain's end the two
children have fewer than $4K$ in total. Thus only $O(K)$ distinct blocks are live off the chain, also
if it is empty. This proves the last estimate and bounds the total density per depth by $O(1)$. Leaves
occupy at most two depths.

\paragraph{Walk identities.}
In an activation write $\tau$ for parent time and $M_0$ for the largest right-child scale. Label each
component in intervals of width $H^{100}M_0$, clipping the last and assigning boundaries uniquely.
Walks at $t$ may also jump before or after their traversals. Write $\Delta_{uv}X=X(v)-X(u)$ and sign a
traversal positively from its positive end. By \eqref{eq:39}, at any $f\ge t$ a walk from $z$ to $z'$
satisfies
\[
 W_f:=\sum_{\rm traversals}\frac{\pm f q_{fi}}{a_i}
 =X_f^0(z)-X_f^0(z')+\sum_{\rm jumps}\Delta_{uv}X_f^0+B_f Z_W,
 \qquad Z_W=G\sum_{\rm traversals}\frac{\pm f_i}{a_i}.
\]
The same holds on working curves within the activation by agreement at chord ends.

\begin{lemma}\label{thm:3.16}
If a walk uses $h\le4R$ chords with at most $2h+4$ jumps each of length at most $G^{20}t$, and $z,z'$
are active starts in one label, their time distance is at most $H^{150}t$. Except in at most $4h$
larger blocks of the activation, $\Delta_{zz'}X_f$ equals the jump sum plus $B_fZ_W$ up to
$H^{-1800}t$ in every factor.
\end{lemma}
\begin{proof}
Repeat the small-node argument of Section~\ref{sec:3.9.4} with gain one. For terminal distance $d$ and
total travel $b'\le Ht$, \eqref{eq:39} gives $\|Z_W\|\le8hQ\delta t\le Ht$. On every larger block,
including historical ones, $\|\bigoplus_f W_f\|\le H^{10}(d+b'+t)$ by fixed speed and the time
conversion. Lemma~\ref{thm:3.14} leaves at most $4h$ exceptional blocks since the columns have norm at
most $3H^4$. The nearest saturated points are within each other's record margin as before. On one of
the $2K>4h$ witnessing blocks,
\[
 H^{-40}(d-2H^{20}t)\le2H^{24}t+H^4b'+Ht+\sqrt J H^{-2000}(d+b'+t).
\]
Hence $d\le H^{150}t$. Substitution into the factor estimate and the working identity prove the claim.
\end{proof}

\subsubsection{Routes with a charge for travel}\label{sec:3.10.4}
Throughout Sections~\ref{sec:3.10.4}--\ref{sec:3.10.7} use parent time in one activation. Take a start
side and an opposite side for each component. A chord switches sides and a jump stays on one side.
Start labels have independent integer priorities $l$, common to all scales, with $\Pr(l\ge i)=2^{-i}$
up to the cap $L$. Mark $l\ge\lceil L/2\rceil$. Use two terminal classes, writing $S_b$ for the union
of their labels,
\begin{equation}
 \begin{array}{c|cc}
 \text{priority}& b & \sigma=\sigma_b(s)\\\hline
 l<b_0 & b_0 & s/\sqrt G\\
 l\ge b_0 & R & s
 \end{array}
 \qquad \mathbb E|S_R|\le G^{-10}\tau . \label{eq:42}
\end{equation}

\paragraph{The price of a jump.}
Set $\beta=1/32$, $J_0=\lceil8\log_2 G\rceil$ and
\begin{equation}
 \phi(u)=\beta\min_{0\le j\le J_0}\{j+2^{-j}u\},\qquad u\ge0. \label{eq:43}
\end{equation}
Consecutive offers meet at $2^{j+1}$. Thus $\phi$ is increasing, concave, subadditive and linear up to
two, with $\phi'(u)\ge\beta/(1+u)$ almost everywhere and $\phi(u)\le\beta(2+\log_2(1+u))$ up to
$2^{J_0}$. For $h\ge1$, $U=\sum_i u_i$,
\begin{equation}
 \sum_i\big(\phi(hu_i)-\phi(u_i)\big)\ge\beta\log\frac{1+hU}{1+U}, \label{eq:44}
\end{equation}
by integration and subadditivity of the increasing concave function on the right.

A walk to a class $b$ active start earns its terminal priority less one per chord and $\phi(d/\sigma)$
per jump of length $d$. The class score $S_{b,s}(x)$ is the maximum of these values over walks from
$x$. Allow direct jumps, with score $-\infty$ if unreachable. Scores are nondecreasing in $s$.
Prepending a jump shows that a finite class score changes within a component by at most
$\phi(|x-x'|/\sigma)$. The overall score $S_s=\max_b S_{b,s}$ changes by at most one across a chord
and is at least $-1$ at incident endpoints.

Use consistent optimizing routes in each class. A site is either a terminal with its priority, or a
chord departure with value the landing score minus one. Choose the site maximizing value less jump
price, breaking ties by a fixed site order. Consecutive jumps can be combined by subadditivity and
scores increase by at least one per chord, so this realizes the optimum. A route never repeats a
chord. Allow zero jumps and a final jump to a terminal.

\paragraph{Recording an edge.}
Use bins $[a,a+w)$ with $w=\beta\alpha/200$, $a\in w\mathbb Z$, for the larger of a chord's endpoint
scores $S_s$. At the first scale in each new bin, orient toward the higher endpoint with fixed tie
order. Record the chord followed by an optimal route from its landing, fixing a maximizing class
there. Store this walk throughout the bin. Its terminal priority is at least $a$, its origin value at
least $a-1$, and it uses at most $b+2$ chords, at most $R$ in the high class. By \eqref{eq:43} every
jump at birth has length at most $G^{12}\sigma$. Each proper suffix chord has a landing of score at
least $a+1$, hence lies in a higher bin whenever this walk is used.

At any later scale $s$ in the same bin the stored jumps total at most $\alpha\sigma$. Otherwise
\eqref{eq:44} at the landing gives an improvement at least $\beta\log((1+2\alpha)/(1+\alpha))>w$. Also
make available as predecessors all records from lower bins with travel at most $\alpha\sigma$, keeping
their original bins. Thus every available older record satisfies the travel bound.

\paragraph{Selection and volume.}
Group available records by bin, origin side and terminal label, identifying all marked labels. Within
each component sort by origin and split runs at gaps larger than $D_{\rm gap}\sigma$, $D_{\rm
gap}=2^{\lfloor6\log_2 G\rfloor}$. Process bins in decreasing order and each group in run order.
Select a current record if its first column is independent modulo previous selections. Older records
from lower bins already have their first column in the span by the time their bin is processed. Use
$W_s/s$ minus the analogous vector of its immediate predecessor in the run, if present. Such a pair
gives a walk between terminals by reversing one record, crossing the origin gap and following the
other. Except for marked pairs both terminals are in one label. Suffix columns and the predecessor's
first column belong to the earlier span. Thus the full basis transformation, leaving leaf columns
unchanged, is triangular with diagonal magnitudes at least one.

\subsubsection{Counting the lengths}\label{sec:3.10.5}
Give an edge of length $d$ price $\sigma\log_2(1+d/\sigma)$.

\begin{lemma}\label{thm:3.17}
In class $b$ the expected total price of used origin gaps longer than $\alpha\sigma$ is
$O_\alpha(b\tau+H^{-6})$ over all scales. Selected run beginnings cost $O_\alpha(G\tau+H^{-5})$ in
expectation at price $Gs$ in both classes. At each scale the multiplicity of all used origin gaps has
expected squared $L^2$ norm $O_\alpha(G^{10}\tau)$.
\end{lemma}
\begin{proof}
Fix a point $x$, side, class, bin $[a,a+w)$ and $0\le j\le\log_2 D_{\rm gap}$. Count labels ever
contributing a selected record with origin within $2^j\sigma$ of $x$. Put $c_j=\beta(j+4)$. The first
two moments of this count, merging marked labels, are $O(2^{2c_j})$ and $O(2^{4c_j})$.

For the high class condition on the set of high labels and use just these labels with their metric.
For the low class test all labels with the low metric, which can only lower the overall score. In
either experiment the best value to a given label less its additive priority is deterministic and
nondecreasing with scale. When a label contributes, its score at $x$ is at least $a-1-c_j$ by
following the record, and no competitor exceeds $a+w+c_j$ by the bound at the selected origin. Raise
one or two contributing unmarked priorities by $\lceil4+2c_j\rceil$, within the cap. They become the
first one or two distinct labels to exceed $a+w+c_j$ in this experiment. Indeed no unchanged label has
crossed by the latest chosen contribution. As in \eqref{eq:25} this is an injection, with probability
loss at most $2^{\lceil4+2c_j\rceil}$ per raised priority even under the high-class conditioning. This
proves the moment bounds.

Spread each gap price uniformly on the middle half. In range $2^{j-1}\sigma<d\le2^j\sigma$, $j\ge1$,
the density is $O((1+j)2^{-j})$. A fixed group charges a point at most $O_\alpha(1+j)$ times. To see
this compare charges at $t<s$. For $s/t>16$ the earlier selected origin lies strictly inside the later
gap. Its stored walk has improved by at most $1+w+\phi(2^j)$ since birth, by jumping to it from the
later origin. By \eqref{eq:44}, if $\log_2(s/t)>C_\alpha(1+j)$ the walk now has travel at most
$\alpha\sigma_b(s)$, making it available inside that gap, a contradiction. For
$\alpha\sigma<d\le\sigma$ take $j=0$ and require $s/t>16/\alpha$ for containment. Shorter gaps cost
nothing here but remain in the walk identity.

There are $O_\alpha(b)$ bins. Summing $(1+j)^2 2^{-j}2^{2c_j}$ proves the price estimate. For the
squared multiplicity at one scale use disjointness per group and the second moment above with
$2^j=D_{\rm gap}$, including short gaps.

For a selected beginning with room $D_{\rm gap}\sigma$ to its left, spread $Gs$ on the middle half of
that length. The same argument applies with density $O(G(s/\sigma)/D_{\rm gap})$, and
$2^{2c_j}=O(D_{\rm gap}^{1/16})$ at this last level. This costs $O_\alpha(G\tau)$ by \eqref{eq:42}.
For beginnings closer to the boundary use the label count at the left endpoint, with at most one per
group. At most $O(H^{-8}/s)$ components can contain selected origins by Section~\ref{sec:3.10.3}. Over
$H$ scales this costs $O_\alpha(H^{-5})$.
\end{proof}

\begin{lemma}\label{thm:3.18}
The suffixes born at one scale form paths toward roots in a forest, with roots identified by terminal
position. We may give zero length to portions totaling at most $\alpha\sigma$ on each path so the
remaining edge prices sum to $O_\alpha(b\tau)$ over all scales of one class. The full chains have
overlap $O(1+\log G)$ almost everywhere per scale.
\end{lemma}
\begin{proof}
For each chosen site $v$ order its inputs along a line through $v$, pointing toward it on either side.
Connect a departure to its landing input by a zero-length edge. Use only the actual optimal suffixes
of new records, including their continuations, with a single input at each identical point on one side
and component. Each input has a unique successor and scores increase between chord landings. Thus we
have a forest. On an optimal jump from $u$ to $v$ the score at $v$ equals its site value by
subadditivity. Intermediate scores lie between the end scores, by jumping to $v$ for the lower bound
and from $u$ for the upper bound. Hence on each side a single route has disjoint jump interiors.

Consider rightward jumps, the other direction following by reflection. Inputs $u<u'<v<v'$ cannot
choose $v,v'$ respectively. Exchanging assignments only lowers total price by concavity, and ties
respect the same site order. Also two jumps covering a point with the same minimizing index $j$ in
\eqref{eq:43} choose the same site. Both maximize site value minus $\beta2^{-j}v/\sigma$ among the
competing sites, which are to the right of both inputs. A better affine offer could only improve on
minimizing over all indices. This gives the full overlap bound.

Give zero length to the final $\alpha\sigma$ of travel toward each root, or all if shorter,
subdividing at the boundary. This is consistent since remaining travel is well defined. Each positive
piece begins at an actual input $u$, with remaining travel at least $\alpha\sigma$. Write $d$ for the
piece length and $D\ge d$ for the distance from $u$ to its site.

\paragraph{Overlap at a fixed length.}
Group pieces by $d\le\sigma$ or $2^{j-1}\sigma<d\le2^j\sigma$, $j\ge1$. At a point $x$ in the
interiors of rightward pieces of a group, take the least input $u$, and let $u_+$ be the next input
toward its site $v$, or $v$ itself. Every other piece has $u<u'<x<u_+\le v$ and a different site $v'$.
Noncrossing gives $v'\le v$, and if $u_+<v'<v$ the jump would cross the one from $u_+$ to $v$.
Coincident sites have a unique winner. Thus $v'\le u_+$. All but the first full distances are at most
$2^j\sigma+\alpha\sigma$, since at most $\alpha\sigma$ was trimmed off the original gap. Only
constantly many affine indices are possible in each group, also for $j=0$. This proves bounded overlap
per group.

\paragraph{Repetition across scales.}
Spread each price on the first fraction $\kappa$ of its piece from $u$, with $\kappa>0$ sufficiently
small depending on $\alpha$. For $d\le\sigma$, following the same suffix at twice the scale improves
the score at $u$ by at least $\beta\log((1+\alpha)/(1+\alpha/2))$ by \eqref{eq:44}. Moving to any
charged point still leaves a positive improvement depending only on $\alpha$. For $j\ge1$ compare with
$hs$, $h=2^{j+4}$. At a charged point the improvement is at least
\[
 \phi(D/\sigma)-\phi(D/(h\sigma))-\phi(\kappa d/\sigma)-\phi(\kappa d/(h\sigma)).
\]
For dyadic $h$ the function $\phi(u)-\phi(u/h)$ is nondecreasing, by the successive slope halvings in
\eqref{eq:43} for $h=2$, then telescoping. With $z=d/\sigma\ge1$ and $\kappa\le1/2$, the display is at
least
$\phi(z)-\phi(z/2)-\phi(z/h)-\phi(\kappa z/h)\ge\beta/2-2\beta/16$.
For missing scales keep the lists until the next addition.

At charged points the class score lies in $[-1,b]$ and is monotone. Separate the exponents modulo
$j+4$ and use bounded overlap to obtain $O_\alpha(b(1+j))$ charges per point. The density is
$O_\alpha((1+j)2^{-j})$, including $j=0$. Sum in $j$ and integrate.
\end{proof}

\subsubsection{A hierarchy of terminal comparisons}\label{sec:3.10.6}
Fix $s,b$ and the selected pairs with unmarked terminal labels. We compare their terminals through a
sequence of shorter walks. When two walks have a common tail toward a terminal, the common chords and
jumps cancel at every scale.

\paragraph{The trees for the comparisons.}
Take the birth forests of the available records, identifying roots at the same terminal. Use the
trimmed lengths for the current birth and zero lengths for earlier ones, retaining all actual travel
for the identities. At most $\alpha\sigma$ per suffix is omitted. For each pair of terminals $y,z$,
add a pendant edge at each suffix input vertex. Give it the origin gap length if above $\alpha\sigma$,
zero otherwise. Write $T_y$ for the tree rooted at $y$ and $A_y$ for the maximum root distance to an
added endpoint, zero if empty. Prune unused branches without further subdivision. Then $A_y\le
G^{15}\sigma$ and by Lemmas~\ref{thm:3.17} and \ref{thm:3.18}, counting each pendant gap twice,
\begin{equation}
 B_{s,b}=\sum_y\sum_{e\in T_y}\sigma\log_2(1+d_e/\sigma),
 \qquad \mathbb E\sum_s B_{s,b}=O_\alpha(b\tau+H^{-6}), \label{eq:45}
\end{equation}
where $d_e$ is the assigned length.

\begin{lemma}\label{thm:3.19}
Let $p_{s,b}$ count these pairs. We can choose at most $2p_{s,b}$ auxiliary intervals with levels
$j\ge0$, where $v_0=1$ and $v_j=2^{2^j}$ for $j\ge1$.
\begin{enumerate}
\item At level $j$ the total jump length after cancellation and the sum of $G\lambda_i^*/a_i$ on the
remaining traversals are each at most $C\alpha v_j\sigma$ for an absolute $C$.
\item For any vector function $U$ on the labels, if every level $j$ increment has norm at most
$v_js/10^4$, additional contractions of expected weighted cost $O_\alpha((s/\sigma)B_{s,b})$ make all
original paired increments smaller than $s/1000$. The cost bound is uniform in $U$.
\item Write $Z_s^{\rm gap}$ for the origin-gap multiplicity. For any disjoint subfamily of
positive-length auxiliary intervals, the actual jumps after cancellation have multiplicity
$O_\alpha(H^3)(1+Z_s^{\rm gap})$ almost everywhere and each chord occurs $O_\alpha(H^3)$ times.
\end{enumerate}
\end{lemma}
\begin{proof}
If both $A$'s are at most $\alpha\sigma$, compare directly at level zero. Otherwise direct the pair
from a center $y$ of larger $A$ to a leaf terminal $z$, breaking ties consistently. Store the name $z$
at the pendant endpoint in $T_y$. To compare $z$ and $z'$ concatenate the walk from $z$ to $y$ with
the reverse of the one from $z'$ to $y$. Apply Lemma~\ref{thm:3.16} before cancellation, then erase
the common tail, replacing overlapping jumps to one site by the increment between their inputs. There
are $O(b)$ exceptional blocks since there are at most $4(b+2)$ chords and at most $4R$ in the high
class.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=.67cm,thick,font=\small]
\foreach \a in {0,6.4}{
\begin{scope}[xshift=\a cm]
\draw (0,1)--(1,1) (0,-1)--(1,-1) (1.9,1)--(2.9,0)--(1.9,-1);
\draw[line width=1.6pt] (1,1)--(1.9,1) (1,-1)--(1.9,-1);
\foreach \x/\y in {0/1,0/-1,1/1,1/-1,1.9/1,1.9/-1,2.9/0}
 \fill (\x,\y) circle (1.65pt);
\node[left] at (0,1) {$z_1$}; \node[left] at (0,-1) {$z_2$};
\node[above] at (1.9,1) {$u_1$}; \node[below] at (1.9,-1) {$u_2$};
\node[above] at (2.9,0) {$v$};
\end{scope}}
\draw (2.9,0)--(4.1,0) node[right] {$y$};
\fill (4.1,0) circle (1.65pt);
\node at (5.15,0) {$\longrightarrow$};
\end{tikzpicture}

\small The common tail from $v$ to $y$ cancels. The thick segments are the two origin gaps.\\
Each gap occurs twice in the trees but gives just one jump in the comparison.
\end{minipage}\end{center}

\paragraph{Partitions.}
Put $r_j=\alpha v_j\sigma$ and let $j_y$ be the first level with $r_{j_y}\ge A_y$. In $T_y$ cut at
heights $\theta+r_j\mathbb Z$ for $j<j_y$, using the same uniform $\theta\in[0,r_{j_y})$ at each
level. Leave the top uncut. Successive ratios are integers, so the partitions are nested. Each part is
connected of diameter at most $2r_j$. The number $N_j(y)$ of parts with stored endpoints satisfies
\begin{equation}
 \mathbb E N_j(y)\le1+\sum_{e\in T_y}\min(1,d_e/r_j), \label{eq:46}
\end{equation}
since only separation of the two vertices of each edge matters. Contract zero-length edges for this count only.

\paragraph{Joining names.}
A name $z$ enters at the first level with $A_z\le r_j$, no later than $j_y$. In each nonempty part
choose a representative among the new names and the representatives passed up from the previous level.
Compare all others to it and pass it up. At the top compare the survivor to $y$. Each occurrence is
eliminated once or survives to the top, giving the count even with repetitions. Each original pair is
connected by at most one comparison per level and possibly a second at the top.

The path in the center tree has length at most $2r_j$ including pendants, and the two leaf paths have
length at most $r_j$ each. At most four omitted tails and two omitted gaps add $6\alpha\sigma$. Direct
and top comparisons obey the same bound. The coordinate allowance is $O(b\delta s)=O(\alpha\sigma)$ by
\eqref{eq:39}, \eqref{eq:42}.

\paragraph{Additional contractions.}
At each $j\ge1$ shrink the span of the current level increments by $2^{-j}/v_j$, acting on all
vectors. The chain bound and geometric summation give error below $s/1000$. The span is generated by
values at newly entered terminals, earlier representatives and top centers. Count a new terminal value
just once across all trees, at the level determined by its own $A$. Thus the weighted cost is at most
\[
 Cs\sum_{y:A_y>\alpha\sigma}\Big(2^{j_y}+\sum_{j=1}^{j_y}2^j N_{j-1}(y)\Big).
\]
Here $2^{j_y}=O_\alpha(\log(1+A_y/\sigma))$, bounded up to constants by the edge logarithms on a
longest path. This also pays for the ones in \eqref{eq:46}. For each edge split at the first threshold
above $d_e$ and sum the doubly exponential tail to get
$\sum_{j\ge1}2^j\min(1,d_e/(\alpha v_{j-1}\sigma))\le C_\alpha\log_2(1+d_e/\sigma)$.
This proves the uniform expected cost bound.

\paragraph{Overlap in the actual identities.}
Within a part all comparisons share the representative. At most two disjoint intervals of positive
length use it, and center paths stay in that part after cancellation. Leaf paths end at an actual
interval endpoint, again shared at most twice. Thus each abstract edge, including connectors and
pendants, is used a bounded number of times per level. Top and direct comparisons add only a constant.

There are $O_\alpha(1+\log\log G)$ levels. At each birth scale full chains have overlap $O(1+\log G)$,
and each directed chord is used at most once as a site in each class. A first chord has $O_\alpha(G)$
records, each in at most two successive pairs. Pendant gaps have their original multiplicity up to the
level factor. Even summing over $H$ birth scales gives the stated bounds.
\end{proof}

\subsubsection{The terminal scan}\label{sec:3.10.7}
Fix an activation and a class. For a level $j$ auxiliary interval $T$ at $t$ put
\begin{equation}
 v(T)=v_j,\qquad m(T)=C_0\alpha v_j\sigma_b(t) \label{eq:47}
\end{equation}
with an absolute $C_0$ large enough to cover travel and coordinate allowances in Lemma~\ref{thm:3.19}.
Then $G^{-6}t\le m(T)\le G^{O(1)}t$ for large $G$ by the choice of the top level. Use all
positive-length intervals, however short. Each lies in one unmarked label of $S_b$ and has length at
most $H^{150}t$ by Lemma~\ref{thm:3.16}.

Condition on the routes, selections and partitions. Independently sample each such interval with
probability $p/v(T)$, where $p=p_b$ and
\[
 p_{b_0}=G^{-1},\qquad p_R=(R\sqrt J)^{-1}.
\]
If $P_b=\sum_t t p_{t,b}\le P$ is the weight of the original unmarked pairs, the count in Lemma~\ref{thm:3.19} gives
\begin{equation}
 \mathbb E_{\rm sample}\sum_{T\ {\rm sampled}}m(T)
 \le 2 C_0\alpha p\,(\sigma_b(s)/s)P_b. \label{eq:48}
\end{equation}
The ratio $\sigma_b(s)/s$ is constant in each class.

\paragraph{Shortcut measures.}
Use the root construction of Section~\ref{sec:3.8.2}, taking \emph{all} sampled intervals as
candidates. As before insert a disjoint half cover in the measure $\mu_D$ before each block, with
$q(T)=\mu_D(T)$. The mass change estimate on $S_b$ gives
\begin{equation}
 \sum_{\rm inserted}q(T)\le |S_b|+2\sum_{\rm inserted}m(T). \label{eq:49}
\end{equation}
This argument permits densities above one. Even if a new interval lies inside an old root, discard the
old root and restore density one on the uncovered pieces. At most two boundary roots are lost per
insertion at $t$, of total length below $G^{-6}t$ by separation. Temporarily open exceptional roots
for the block as before, writing $\widetilde\mu_D$ for the resulting measure. Each insertion opens in
$O(b)$ blocks by Lemma~\ref{thm:3.16}, adding at most $q(T)+2m(T)$ in positive density change each
time.

Let $k_{D,j}(x)$ count scales of $D$ with a positive-length level $j$ interval covering $x$, and put
\[
 k_D^*=\sum_j v_j^{-1}\sqrt{k_{D,j}}\le2\sqrt J .
\]
Before disjoint selection the probability of coverage is at least
\[
 1-\exp\Big(-p\sum_j k_{D,j}(x)/v_j\Big)\ge c p k_D^*(x)
\]
by taking one witness per scale and level and using $p k_D^*\le2$ for large $G$. Integrate against
$\mu_D$, determined by earlier blocks. Half coverage, \eqref{eq:49} and the opening bound give
\begin{equation}
 \mathbb E_{\rm sample}\sum_D\int k_D^*\,d\widetilde\mu_D
 \le C(p^{-1}+b\sqrt J)\Big(|S_b|+\mathbb E_{\rm sample}\sum_{\rm inserted}m(T)\Big). \label{eq:50}
\end{equation}

\paragraph{The vector function to scan.}
In node time put $X_D'=Y_D'+Z_D'$, assigning the derivative to $Z_D'$ precisely where $D$ is live with
fewer than $K$ live blocks, and to $Y_D'$ elsewhere. Then $Y_D$ has tested excess at one at most
$H^{-100000}$. Let $O_{D,b}$ be the complement of the exposed roots, $\widehat X_D$ the linear
interpolation on those roots, and take a primitive $U_D$ with
\begin{equation}
 U_D'=\widehat X_D'-\mathbf1_{O_{D,b}}Z_D'. \label{eq:51}
\end{equation}
Off the roots put $a_D=1$, $u_D=0$. On each exposed root $T$ use
\[
 a_D=Cm(T)/|T|,\qquad
 u_D=\frac2{|T|}\sum_{\text{jumps }I\text{ of }T}\int_I\nu_D ,
\]
using actual jumps after cancellation. At threshold $a_D+u_D$ the tested excess is at most
\[
 O_\alpha(H^{-48000})\Big(1+\sum_t\|Z_t^{\rm gap}\|_2\Big).
\]
Indeed, on a root the nonexceptional walk identity holds in every factor. The mass in \eqref{eq:47}
covers ordinary jump lengths, coordinate allowances and the error $O(\sqrt JH^{-1800}t)$. For any
admissible list the remaining coordinate excesses sum to at most $\eta$ before multiplicities by
\eqref{eq:40}, with factors $G/a_i\le4G$. The working excess integrand has $L^1$ norm at most
$H^{-100000}$ and $L^2$ norm at most $H^{-49000}$. Apply Lemma~\ref{thm:3.19} to disjoint roots at
each earlier scale and Cauchy--Schwarz to jump multiplicities, including all portions assigned zero
length in the trees. The parenthesis has expectation $O_\alpha(H^2)$ by Lemma~\ref{thm:3.17}.

\paragraph{Cost of the scan.}
Use block interpolation from Section~\ref{sec:3.8.1} at threshold $a_D+u_D$. Its expected weighted
cost is $O_\alpha(H^{-30000})$ summed over blocks. The approximant has block speed at most
$100(a_D+u_D)$ with uniform error $O(\rho_D)$. Also $\|\widehat X_s-X_s\|_\infty=o(G^{-6}s)$ by speed
and separation.

At each $s\in D$ and level $j$ scan the approximant on the components of the union of its
positive-length level $j$ intervals at tolerance $v_js/20000$. With integrated speed as budget,
Cauchy--Schwarz over the $k_{D,j}$ factors bounds the combined weighted cost by
\begin{equation}
 C\sum_D\int k_D^*(a_D+u_D)
 \le C'\sum_D\int k_D^*\,d\widetilde\mu_D+
 C'\sqrt J K\sum_{\rm inserted}m(T). \label{eq:52}
\end{equation}
Indeed $\sum_D\nu_D\le K$ pays for every inserted walk even if charged in every later block.

Now the increments of $U_s$ are at most $v_js/10^4$. Apply Lemma~\ref{thm:3.19} to this one function
per class and scale. The additional expected cost is $O_\alpha(G\tau+H^{-5})$ by \eqref{eq:42},
\eqref{eq:45}, since the partition cost bound is uniform. For an original terminal pair $y,z$ we have
\[
 \Delta_{yz}X_s=\Delta_{yz}U_s+\int_y^z\mathbf1_{O_{D,b}}Z_s'+\Delta_{yz}(X_s-\widehat X_s).
\]
The first and last terms together cost at most $s/900$ in norm. Using a single primitive for all
levels leaves just one masked interval in the middle.

Substituting \eqref{eq:48} and \eqref{eq:50} in \eqref{eq:52} bounds the expected cost before the additional contractions by
\[
 C\Big[(p^{-1}+b\sqrt J)\mathbb E|S_b|+
 \alpha\big(1+(b+K)\sqrt Jp\big)\frac{\sigma_b(s)}s\,\mathbb E P_b\Big]+O_\alpha(H^{-6}).
\]
For $b=b_0$ the first coefficient is $O(G)$ and the $O(\sqrt G)$ in the second is canceled by
$\sigma/s=1/\sqrt G$. For $b=R$ use $\mathbb E|S_R|\le G^{-10}\tau$ and $K=100R$. Thus total expected
terminal cost is
\begin{equation}
 O_\alpha(G\tau+H^{-5})+C\alpha\,\mathbb E P. \label{eq:53}
\end{equation}
The constant multiplying $\alpha$ is absolute, independent of bin width and number of levels.

\subsubsection{One set of increments across the recursion}\label{sec:3.10.8}
We now share the masked terminal increments across depths, and use one unmasked line per factor for
the jumps. Apply each contraction to all data in its factor. All contractions, including the span
contractions below, can be fixed before choosing the edge vectors.

\paragraph{Approximating the fast part.}
In ordinary length, extending by zero outside each node domain, write
\[
 Z_{D,N}'=p_{D,N}^*(X_D^0)'+e_{D,N}^*,\qquad 0\le p_{D,N}^*\le\mathbf1_{E_D},\quad
 \|e_{D,N}^*\|\le H^{-40}.
\]
Partition $E_D\times(0,1]$ by the bits $r\le p_{D,N}^*(x)$ and the terminal masks at each ancestor
$N$. With two activations and two classes there are at most $2^{5N_*}\le H^{10}$ parts,
$N_*=1+\lceil\log_2 H\rceil$. Each part $A$ gives a measure
$d\lambda_A(x)=(\int_0^1\mathbf1_A(x,r)\,dr)\,dx$. Together they sum to $\mathbf1_{E_D}dx$. Taking the
parts with one node bit set recovers $p_{D,N}^*dx$, and requiring its mask bit as well gives the
masked multiplier.

Interpolate the primitive of $(X_D^0)'d\lambda_A$ at threshold one in its own measure time. Its tested
excess is at most $H^{-100000}$ since $d\lambda_A\le dx$. At negligible weighted cost each has speed
at most $100$ and uniform error $O(\rho_D)$. In particular,
\begin{equation}
 \|\Delta_I Z_{D,N}\|\le100|I\cap E_D|+H^{-40}|I|+O(H^{10}\rho_D). \label{eq:54}
\end{equation}
For masked terminal terms subdivide the ordinary line at all used endpoints and on each piece put one
edge per measure carrying its interpolated increment. Use it if both bits are set. Keep the masked
$e^*$ terms on separate lines for their nodes. By Cauchy--Schwarz in each block the total edge length
summed over scales is $O(\sqrt J\sum_D |E_D|+H^{-30})=O(K\sqrt J)$.

For one activation and class the admitted edges in order give a signed interval per column. Hence
order-$d$ coefficient minors are bounded by $C^d$, by the path argument in Section~\ref{sec:3.8.2} and
multilinearity for the error line. For arbitrary columns split into at most $4N_*$ groups of sizes
$d_i$. On $d$ selected rows each group has volume at most $C^{d_i}\binom d{d_i}^{1/2}$ by
Cauchy--Binet. Multiply, using $\binom d{d_i}\le(ed/d_i)^{d_i}$ and weighted AM--GM, to obtain
$(C'\sqrt{N_*})^d$.

\paragraph{A common line for the jumps.}
Interpolate $Y_{D,N}$ at threshold one in node time, with error $O(\rho_D)$ at negligible cost. Take
an ordinary grid of step $q_D=H^{-100}\min D$. Every node grid for $N$ containing $D$ refines it. On a
full cell $I$ in an activation domain the contracted fixed displacement $z_I=\Delta_I X_D^0$ agrees
with the working one. By \eqref{eq:54},
\[
 \|z_I\|\le100|I\cap E_D|+H^{-40}|I|+100\int_I\mu_N+O(H^{10}\rho_D).
\]
Clip $z_I$ radially at $100|I\cap E_D|$ to obtain $c_I$, independently of the node. Then
$\|z_I-c_I\|\le102\int_I\mu_N$ since $\mu_N\ge H^{-2}$ and $H^{10}\rho_D=o(H^{-2}q_D)$.

Interpolate $c_I$ uniformly on each full cell of $[0,1]$, including those outside the domains. Use the
complement linearly in node time on full cells of the node, zero on incomplete cells. This local curve
has speed at most $102$. Each jump equals a common increment plus a local one up to $O(H^2q_D)$ from
the two boundary cells, by ordinary speed. The common lines have total length over all factors at most
\begin{equation}
 100\sqrt J\sum_D|E_D|=O(K\sqrt J). \label{eq:55}
\end{equation}
Subdivide only at grid cuts and used endpoints. A column on the common line uses at most two routes,
their origin gap and two short marked moves. Its coefficients before division by $s$ sum $O(R)$ signed
intervals and are bounded pointwise by a constant since a route's actual jumps on one side have
disjoint interiors, including for old records. On any $d$ selected rows in order, take first
differences starting at zero. The determinant is unchanged and each column changes $O(R)$ times.
Hadamard's inequality bounds every such minor by
\begin{equation}
 (C\sqrt R)^d. \label{eq:56}
\end{equation}

\subsubsection{Finishing the rank estimate}\label{sec:3.10.9}
\paragraph{Local edges.}
On each positive piece of a new suffix forest use its local increment as one edge vector, even for a
long piece. An older suffix needs no local edge since its entire travel is at most $\alpha\sigma$. The
omitted travel for a new suffix has the same bound. For each origin gap longer than $\alpha\sigma$
take a private edge with the local increment. For edge norms $\ell_e$ and any fixed absolute $C$,
Lemmas~\ref{thm:3.17} and \ref{thm:3.18} give per activation
\begin{equation}
 \mathbb E\sum_s\sum_{e\ {\rm local}}s\log_2(1+C\ell_e/s)
 =O_\alpha(G\tau+H^{-5}). \label{eq:57}
\end{equation}
Indeed $\ell_e\le102d_e$ and $s\ge\sigma$, so the bound is proportional to
$\sum_b(s/\sigma_b(s))(b\tau+H^{-6})$. A column uses at most two forest paths and one private edge. As
in Section~\ref{sec:3.8.2} the coefficient minors are bounded by $C_1^d$ in order $d$.

\paragraph{Marked labels and beginnings.}
Move each marked terminal to one active start per fine cell of width at most $G^{-6}s$ in its label.
Shrink the span of representative values by $H^{-10}$. Before routing there are
$O(G^6\tau/s+H^{-8}/s)$ relevant cells by the component count and label width. Mark probability at
most $H^{-20}$ gives expected weighted cost $O(H^{-6})$ per activation. Keep the moves on the common
line only. Shrink the images of run beginnings by the same factor. Their normalized walks have initial
norm at most $H^6$ by \eqref{eq:39} and the value bound. Lemma~\ref{thm:3.17} gives expected cost
$O_\alpha(G\tau+H^{-5})$.

\paragraph{Leaf columns.}
As in Section~\ref{sec:3.9.3} interpolate a leaf $D$ at threshold $1+\nu_D$, giving total factor
length at most $100\sqrt J(K+1)\tau_N$. Scan within components at $s/1000$ and shrink by $H^{-10}$ the
span of one basepoint value per component with a remaining basis end at $s$. The latter costs
$O(G(s+dH^{-20}))$ after weighting at depth $d$. Thus leaf costs total $O(K\sqrt J+1)$ by
\eqref{eq:41}. Each normalized leaf column has norm below $1/32$ including the coordinate term in
\eqref{eq:39}.

\paragraph{Remainders.}
Each normalized pair is now a combination of edge vectors divided by $s$, up to a remainder of norm at
most $1/32$. For unmarked terminals the error is at most $1/900$. Omitted local travel costs at most
$306\alpha$, plus $O(G^{-6})$ at marked terminals, including shrunken values. Coordinate terms
contribute $O(R\delta)=O(\alpha)$ by \eqref{eq:39}, and grid and measure errors are $O(RH^2
q_D/s+H^{10}\rho_D/s)=o(1)$. Take $\alpha$ sufficiently small. Run beginnings and leaf columns are
wholly remainder.

\paragraph{Volume.}
Multiply common vectors by $\sqrt R$ and masked ones by $\sqrt{N_*}$, dividing coefficients
accordingly. By \eqref{eq:56} and the other minor bounds the combined coefficient matrix has order-$d$
minors bounded by $C_2^d$, expanding by the three row types. Write $\ell_e$ for the resulting norms,
including local edges, and $c_s$ for the total unweighted log determinant cost. By triangularity and
the determinant bound the contracted volume is at least $2^{-k_s-c_s}$. The exterior product estimate
of Section~\ref{sec:3.8.2} gives
\begin{equation}
 2^{-k_s-c_s}\le16^{-k_s}\prod_e(1+32C_2\ell_e/s),
 \qquad sk_s\le C\Big(sc_s+\sum_e s\log_2(1+32C_2\ell_e/s)\Big). \label{eq:58}
\end{equation}
For common and masked vectors use total length, $O((\sqrt R+\sqrt{N_*})K\sqrt J)=O(G^2)$ by
\eqref{eq:54}--\eqref{eq:56}. For long local jumps retain the logarithm and use \eqref{eq:57}. Sum
\eqref{eq:58} using \eqref{eq:41}, \eqref{eq:53} and $\sum P\le P_{\rm tot}$. In expectation,
\[
 P_{\rm tot}\le C_\alpha G^2+C'\alpha P_{\rm tot}.
\]
Since $C'$ is absolute, fix $\alpha$ sufficiently small and then take $G$ large. This proves
\eqref{eq:38}, hence \eqref{eq:37} after restoring the preliminary losses and summing the ten classes.

\paragraph{Integer rounding and signing.}
Section~\ref{sec:3.7.4} now gives
\[
 \|Aw\|_\infty\le\|Mw\|_\infty=O(g^{5/2}),\qquad
 \|w\|_\infty\le G^{-1}\|Mw\|_\infty=O(g^{3/2}),
\]
proving \eqref{eq:19} and completing Lemma~\ref{thm:3.11}. The two bounds have distinct roles in
Section~\ref{sec:3.4.4}. The coordinate error fits into $K=2\lceil C_* I/g+1\rceil$ copies, so
rounding $(K+f_i)/2$ gives a feasible count of positive signs. The prefix error is $O(I)$, and the
$O(g/\log g)$ objects at a local boundary cost only $O(Kg/\log g)=O(I)$ more.

With $\Delta=I$ we have $g^2\le I\le g^4$ as required in \eqref{eq:8}. The $O(g/\log g)$ corrections
in Section~\ref{sec:3.3} give $O(g^{7/2}/\log g)$ in Lemma~\ref{thm:3.8} and thus
Theorems~\ref{thm:2.1} and \ref{thm:2.3}. For independent magnitudes use $\Delta=D_0$ in the same
iteration and normalize by Section~\ref{sec:3.1}. This proves Theorem~\ref{thm:3.1}.\hfill$\square$

\section{The Morell--Skutella problem for general terminals}\label{sec:4}

Build each path backwards. A \emph{label} is a demand with a fixed suffix, its \emph{site} the start
of that suffix. Several sites at one vertex may use separate withdrawal arcs. Labels in a
\emph{bucket} travel together until we split it. We call the remaining fractional flow the
\emph{reference} and charge each step for the change in the reference plus the fixed loads. These
changes telescope. We use only the current support, so acyclicity makes every concatenation a path.

Use the original number $k$ of demands throughout and put
\[
 m=\log(2+k),\qquad g=2+\log m,\qquad I=\lceil g^{5/2}\rceil,\qquad
 h=\left\lceil g^{7/2}/\log g\right\rceil .
\]
We assume $k$ large. For bounded $k$ any supported paths suffice before the cost reduction.

The proof of Theorem~\ref{thm:1.1} in Section~\ref{sec:4.11} has four main steps. We collect labels at
large sites (Lemma~\ref{thm:4.10}), separate types onto disjoint arcs (Lemma~\ref{thm:4.13}), and
round two bands at a cost depending on their gap (Lemma~\ref{thm:4.27}). Lemma~\ref{thm:4.28} chooses
the bands so that these costs sum to the desired bound.

\paragraph{Flows and cuts.}
Use head-positive incidence $\partial$. A vertex subscript denotes a withdrawal, so $x(U)$ sums
withdrawals in $U$. Write $\delta U$ for the cut in both directions and $\delta F$ for the number or
weight of its crossings in a list $F$. We use two standard facts \cite{Sch03}. For $b(V)=0$, a flow
with $\partial f=b$ and $\ell\le f\le u$ exists precisely when
\[
 -b(X)\le u(\delta^+ X)-\ell(\delta^- X)\qquad(X\subseteq V).
\]
Indeed, subtract $\ell$ and apply max-flow min-cut to the residual supplies and demands. In
particular, $|f|\le u$ is possible exactly when $|b(X)|\le u(\delta X)$ for every $X$. Also, a flow
with integer balances is a convex combination of integral flows between its floors and ceilings. Its
fractional edges have no vertex of degree one, so one can push in either direction around an
undirected cycle until another edge becomes integral, then use induction.

\subsection{Rounding supplies on a common tree}\label{sec:4.1}

Call the arcs leaving a source its \emph{feeds}. In several networks attach their tails to vertices of
a common rooted tree $E$. Each tree edge carries the sum of the feeds below it. A change costs $b$ on
$E$ if each such sum changes by at most $b$. Equivalently, balancing the changes at the root gives the
incidence of a tree flow bounded by $b$.

\begin{lemma}[Simultaneous rounding at sources]\label{thm:4.1}
In each network take a possibly signed flow with integral balances and a multiplier $d$. No arc enters
the source, and at most $k^{O(1)}$ feeds in all attach away from the root. One can round to integral
flows preserving balances with the following bounds.
\begin{itemize}
\item For $|d|\le1$, rounding within floors and ceilings costs $O(h)$ in combined weighted changes on $E$.
\item For $|d|\asymp1$, allowing error $O(I/g)$ per physical arc reduces this cost to $O(I)$.
\end{itemize}
\end{lemma}
\begin{proof}
At mesh $\lambda=2^{-j}$, $j\ge1$, the edges with odd numerators have even degrees. Pair their ends
everywhere except at sources. Each resulting trail joining source ends transfers supply along the tree
path between their attachments, of weight $|d|$ after choosing the orientation. There are at most
$k^{O(1)}$ nontrivial paths.

For the first bound push $\pm\lambda$ on the trails, signing the paths jointly by
Theorem~\ref{thm:2.3} for $O(\lambda h)$. For the second push $\lambda(2z-1)$, rounding $1/2$ to an
integer $z$ on each path. Indeed arbitrary real path coefficients can be rounded to integers within
$O(I/g)$ at cost $O(I)$ on the tree. List both ends with opposite signs in preorder and apply
Lemma~\ref{thm:3.11} in constantly many dyadic weight classes. Each subtree is an interval, and
replacing $k$ by a fixed power changes $g$ by $O(1)$. Thus each arc changes by $O(\lambda I/g)$ at
tree cost $O(\lambda I)$.

On circuits and trivial paths push $\lambda$ either way. The mesh doubles, balances are preserved and
in the first case no entry crosses an integer. Sum over meshes. For real inputs approximate the convex
combinations above by dyadic ones and take a subsequence with fixed integral outcome.
\end{proof}

Write $u_*=\lceil C_u I/g\rceil$ with $C_u$ large enough to bound both kinds of integer rounding
error, on arcs and on individual path coefficients, by $u_*/100$. We freely rescale bounded weights by
absolute constants.

\subsubsection{Station graphs and signed comparisons}\label{sec:4.1.1}
Each \emph{station} has two ports, pre and post, joined by a \emph{high} arc, the only exit of the pre
and only entrance of the post. Unit \emph{links} run from $s$ or a post to a pre. These arcs form an
acyclic \emph{core}. An integral flow $K$ has positive counts on highs, unit counts on links and
nonnegative post withdrawals $D_v=K_v$. Each withdrawn unit gives a delivery to a dummy sink. A
delivery from $s$ has empty prefix.

The count $K$ fixes the number of paths on each arc. A signed flow $Y$, the \emph{comparison}, gives
their desired total value, with the true label sums as withdrawals. A relative bound $B$ means $|Y|\le
BK$.

\paragraph{Representation.}
Make a station for each positive edge and one for each nonsource intake. Connect consecutive stations
by parallel unit links sharing the signed amount equally. Only the edge highs project to original
edges. To \emph{suppress} a station, pair paths through it and replace each segment by a link,
recording its route for expansion. Count every occurrence on expansion.

We can include $E$ in the core. Tree counts decrease down branches, so the edges retained above any
threshold form a rooted subtree. Each tree station has parallel entrances from its parent post or the
root. If a feed includes a suppressed tree segment, round at the current tail and restore the actual
attachment on expansion. A label on the tree has a unique prefix.

\paragraph{Cuts and transfers.}
On a cut let $\nu$ count crossing highs, $\ell$ crossing links, and $\kappa=K(\delta U)$ the total
crossing count. For $s\notin U$ at least $\kappa/2$ enters and $D(U)\le\kappa$. With minimum high
count $L$, the auxiliary weight $\nu+\ell/L$ has minimum cut at least one. When $\nu=0$ the earliest
station on the side missing $s$ receives its whole intake across the cut.

Suppose two link lists $P,F$ on the same ports satisfy on every cut
\begin{equation}
 \ell_P\le a\ell_F+c\nu . \label{eq:59}
\end{equation}
A signed flow bounded by $B$ on $P$ can be moved to $F$ and the highs, preserving incidence, for at
most $aB$ per new link and $cB$ per high. Indeed its net incidence across the cut is at most $B\ell_P$
in magnitude. Apply signed transshipment. For a comparison move just its link part and add back the
old high values. Summing entrances now bounds each high by $aB$ times its new count. Exterior tree
edges may be included in $\nu$ for the absolute error.

\begin{lemma}[Parent tree]\label{thm:4.2}
For large $L$ there is a spanning tree $T$ directed out of $s$, containing all highs, with $\delta
T\le C(\nu+\ell/L)\le C\kappa/L$ on every cut.
\end{lemma}
\begin{proof}
Sample links by Lemma~\ref{thm:A.2} at dyadic rate in $[C_0/L,2C_0/L]$ with the auxiliary weight
above. On a singleton pre, $\nu=1$ and $\ell\ge L$, so for large $C_0$ some entrance survives. Keep
one per pre and all highs. Acyclicity gives the tree and the sampling upper bound gives the estimate.
\end{proof}

\paragraph{Forcing and forbidding links.}
To round $pK$, $0<p\le1/2$, allow $pK_e\pm r_e$ on highs, rounded outwards, with $r_e\le pK_e$.
Require links $A$, forbid disjoint links $B$ and allow $[0,1]$ on the rest. Each directed cut test has
slack over $pK$ at least
\begin{equation}
 \sum_{e\in\delta U\ {\rm high}} r_e+p\ell-2\delta A-2p\delta B. \label{eq:60}
\end{equation}
A free link gives at least $p$, a required one loses at most one, and a forbidden one at most $p$. For
$pL$ large use Lemma~\ref{thm:A.2} twice, first sampling $A$ at dyadic rate in $[p/128,p/64]$, then
$B$ from the rest at rate $1/64$. With the same auxiliary weight,
\begin{equation}
 cp\ell-O(\nu)\le\delta A\le p\ell/16+O(\nu),\qquad
 c\ell-O(\nu)\le\delta B\le\ell/16+O(\nu). \label{eq:61}
\end{equation}
This leaves at least $p\ell/2-O(\nu)$ of link slack.

\begin{lemma}[Halving]\label{thm:4.3}
For large $L$ split $K$ integrally into two parts with withdrawals rounded within floors and ceilings
of half and high counts within $O(1)$ of half. Each part satisfies
\[
 \ell_i\ge c_0\ell-C_0\nu,\qquad \nu+\ell\le A_0(\nu+\ell_i).
\]
The first part may be required to contain $S$ if $\delta S\le\epsilon\ell+C\nu$ on all cuts for small
absolute $\epsilon$ and fixed $C$. Constants may depend on $C$.
\end{lemma}
\begin{proof}
Set $p=1/2$, add $S$ to $A$ and remove it from $B$. Both lower bounds in \eqref{eq:61} persist with
smaller constants. A large constant $r_e$ covers the $O(\nu)$ loss in \eqref{eq:60}. Close the flow
through a dummy sink with one withdrawal arc per post and a return arc to $s$. Floors and ceilings of
half on these arcs only add slack.
\end{proof}

\begin{lemma}[Signs on paths]\label{thm:4.4}
Suppose the minimum high count is sufficiently large, $|Y|\le AK$ on arcs and withdrawals, and $K_v\ge
N$ at occupied posts for a large absolute integer $N$. We can decompose $K$ into unit paths carrying
constant signed values of magnitude at most $2A$, preserving signed withdrawals and changing $Y$ by
$O(A)$ per high and link. Up to $K_v/N$ values of magnitude at most $A$ may be prescribed at $v$, with
routes free.
\end{lemma}
\begin{proof}
Take $A>0$. After a constant $j$ halvings one part $S$ has $\ell_S\le\ell_K/16+O(\nu)$, by the lower
bound for the discarded parts. For $N\ge4\cdot2^j$ it has $S_v\ge2K_v/N$. From a decomposition of $S$
take the prescribed paths at each occupied $v$ and one extra. Write $Q$ for their union, $Z$ for their
signed flow and $P=K-Q$. Choose the extra value in $[-2A,2A]$ so that $(Y_v-Z_v)/(2A)$ is integral of
parity $P_v$.

Move the link values of $Y-Z$ on $Q$ to $P$ by \eqref{eq:59}. They are bounded by $3A$ and
$3\ell_Q\le\ell_P+O(\nu)$, so this adds at most $A$ per remaining link and $O(A)$ per high. The result
$Y'$ satisfies $|Y'|\le2AP$, also at withdrawals since $Q_v\le2K_v/N$. Thus $(P+Y'/(2A))/2$ lies
between zero and $P$ with integral withdrawals. Round between floors and ceilings, put $+2A$ on its
paths and $-2A$ on the rest of $P$, and restore $Q$.
\end{proof}

Cutting such paths at retained stations gives new links and final segments to sites, called
deliveries, possibly empty. Each segment inherits the path's sign.

\begin{lemma}[Prescribing a small remaining flow]\label{thm:4.5}
For $0<p\le1/4$ and $pL$ large let nonnegative integral post withdrawals $w$ satisfy
\begin{equation}
 |w(X)-pD(X)|\le p\kappa(X)/40\qquad(s\notin X). \label{eq:62}
\end{equation}
There is an integral $0\le W\le K$ on core arcs with withdrawals $w$, possibly exceeding $D$ at some
posts, and $pK_e/2\le W_e\le2pK_e$ on highs. For absolute $C,\gamma>0$,
\begin{equation}
 \ell_K\le Cp^{-1}(\ell_W+\nu),\qquad
 \ell_K\le C(\ell_{K-W}+\nu),\qquad
 (K-W)(\delta X)\ge\gamma\kappa(X). \label{eq:63}
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{eq:61} and $r_e=pK_e/3$. The slack in \eqref{eq:60} is at least $p\kappa/5$, covering
\eqref{eq:62}. The samples give both link bounds. The second bound and retention of at least half of
every high in $K-W$ give the last inequality.
\end{proof}

\begin{lemma}[Collecting groups]\label{thm:4.6}
Let $a,f,N$ be positive integers, $0<p\le1/4$, $4pf\le a\gamma$ and $L\ge CN/p$ for large $C$. Post
$v\ne s$ offers $aD_v$ groups, of which $G_v$ are marked, with $NG(X)\le p\kappa(X)/100$ for $s\notin
X$. We may take $G=0$.

We can choose $W$ as in Lemma~\ref{thm:4.5} with $w_v\in N\mathbb Z$, $w_v\ge NG_v$, and collect
$fw_v$ distinct groups at each $v$, including its marks. Paths from $v$ to the old posts of these
groups, empty for marks, use at most $a(K-W)$ in total.
\end{lemma}
\begin{proof}
Send $pD_v/N$ down the parent tree, returning it to $s$ on private arcs. Round this circulation,
obtaining return counts $z_v$. For $w_v=N(z_v+G_v)$ the left side of \eqref{eq:62} is at most $N\delta
T+NG(X)\le p\kappa/40$.

Use $F=K-W$. To collect the unmarked groups route $fw-G$ starts to capacities $aD-G$ on $aF$. For $s\notin X$,
\[
 F(\delta^+X)+D(X)=\tfrac12\big(F(\delta X)+D(X)+w(X)\big)\ge\gamma\kappa(X)/2.
\]
Since $fw(X)\le(41/40)fp\kappa(X)\le a\gamma\kappa(X)/2$, subtracting $G(X)$ on both sides gives the
integral max-flow test. Cuts containing $s$ follow by deleting it since no arc enters $s$.
\end{proof}

\subsection{Collecting demands into large groups}\label{sec:4.2}

Cut paths where the intake is large. The last pieces have bounded loads, and the earlier pieces can
absorb changes in their supplies.

\begin{lemma}[Lifting changes between marks]\label{thm:4.7}
Mark $s$ and all vertices of intake at least $t>0$ in an acyclic reference $x$. Let $v$ be the flow
between successive marks in a path decomposition. There is a tree on the marks such that any
withdrawal change costing $b$ on the tree can be supplied by a signed change $z$ on these segments
with
\[
 |z_e|\le Cb\min\{1,v_e/t\}.
\]
\end{lemma}
\begin{proof}
Replace each segment of mass $w$ by a link of weight $\min(1,w/t)$, merging uses of the same direct
edge first. The earliest mark on the side missing $s$ shows every nontrivial cut weighs at least one.
Use Proposition~\ref{thm:3.10}. The change across a cut is bounded by $b$ times its tree crossings, so
signed transshipment works with $Cb$ times the link weights as capacities. Expansion costs at most
$Cbv_e/t$. If either endpoint is unmarked then $v_e<t$, and otherwise $e$ is a single merged link.
\end{proof}

\paragraph{Rounding part of a flow.}
For withdrawals at marks, return them on private arcs to a copy of the tree and up to $s$, the only
shared vertex. Round the circulation in units of $b$, splitting marks by intake arcs. This costs at
most $b$ per arc and on the tree. When all withdrawals are at marks, $v=x$. Round half of $x$ this way
and offset the withdrawal changes on the other half by Lemma~\ref{thm:4.7}. For $t\ge C_0b$ the offset
costs at most $x_e/4$, so both parts stay nonnegative on arcs. We pay $O(b)$ per edge and the rounded
half brings at least $t/2-b$ to every nonsource mark.

\begin{lemma}[Raising small arc amounts]\label{thm:4.8}
If every positive nonsource withdrawal is at least $C_1r$, $r>0$, we can preserve withdrawals and make
all positive amounts at least $2r$ for $O(r)$ per edge. Call this operation \emph{warming}.
\end{lemma}
\begin{proof}
Mark at $C_1r$ and round half in units of $8r$. Choose one entrance at each vertex reached by this
part, giving an outward tree reaching every site. Round the entire new flow in units of $2r$,
returning withdrawals on a copy of this tree. Offset their changes on the tree itself. Its edges
started at least at $8r$, so retain at least $6r$. All other amounts are multiples of $2r$.
\end{proof}

\paragraph{Making site counts divisible.}
For labels weighing at most one at marks with $t\ge C_2N$, round half in units of eight and cut at
marks. At least $(t/2-8)/8\ge N$ units enter each nonsource mark. In reverse topological order, at a
mark with $n$ labels send $n\bmod N$ back along distinct entering units to preceding marks. Extend
their suffixes and subtract their weights. Each unit loses at most one out of eight. Complete labels
reaching $s$. The only error is the $O(1)$ from rounding.

\begin{lemma}[Bounded physical amounts]\label{thm:4.9}
Let at most $k$ labels of weights in $[1/2,1]$ be supplied from origins with no entering arcs,
attached to a tree $T$. If physical loads are at most $U\ge1$, we can choose whole supported paths,
allowing new origins, for $O(h(1+\log U/\log g))$ per physical edge and jointly on $T$. Tree loads are
unrestricted.
\end{lemma}
\begin{proof}
First obtain $O(1+x_e)$ paths per physical edge of load $x_e$ with supply error $O(h)$ on $T$. Split
off half a unit along each label's fractional paths. Give each label a private arm and round both
parts in units of $1/2$, closing them by returning terminal masses to $T$ and using signed flows
there.

In the first part return everything to the root. Each label $i$ gets a path from some attachment
$a_i$. In the second return $d_i-1/2$ to $a_i$. Rounding gives at most one further path. Offset the
change on this return arc by the opposite change in the first path's mass. The masses remain
nonnegative and sum to $d_i$. The changes at return vertices cancel in descendant sums, so the two
roundings cost at most one on $T$. They give $O(1+x_e)$ path occurrences per physical edge. For labels
with two paths choose between them in proportion to their masses, using Theorem~\ref{thm:2.3} with
weight $d_i$ between their attachments. This costs $O(h)$ on $T$.

To improve the physical bound, keep $T$ and the feeds as actual edges, with loads given by descendant
sums. Set $q=\lceil g\rceil$. Each step reduces the physical maximum to $5U/q+O(h)$ for $O(h)$ per
edge. Mark at $t=C_3h$. Apply the preceding two-path construction after the last mark, with an origin
copy per mark and empty suffixes allowed, balancing on the tree of Lemma~\ref{thm:4.7}. Each suffix
edge has unmarked head, hence costs $O(h)$. Lift the changes on the earlier segments for $O(h)$,
retaining intake at least $3t/4$ at nonsource marks for large $C_3$.

Mark afresh at $t/2$ and make site counts divisible by $h$. At each remaining site keep $\lceil
n/q\rceil$ of its $n$ labels, a mass fraction in $[1/(2q),4/q]$. Lemma~\ref{thm:4.11} below completes
the rest, leaving at most $5/q$ of each warmed amount. Its cost and minimum mass requirement are
$O(q^2)=o(h)$.

After $O(1+\log U/\log g)$ steps the physical maximum is $O(h)$. Complete tree labels by their unique
prefixes and use the two-path construction once more on the remaining physical flow.
\end{proof}

\begin{lemma}[Collecting large groups]\label{thm:4.10}
Let $M=g^{O(1)}$ be an integer with $h=o(M)$. For weights in $[1/2,1]$ in a single-source reference we
can fix suffixes and complete some labels, leaving a multiple of $M$ labels at each remaining site for
$O(h)$ per edge.

The same holds for designated groups if each site of mass $f$ has $f\ge C_0h$ and $\lfloor\delta
f/R\rfloor$ disjoint groups of weight in $[aR,2R]$, with fixed $a>0$, $1\le R\le10g^{1/4}$, small
$\delta>0$ and large $C_0$. We complete all ungrouped labels and keep each group together.
\end{lemma}
\begin{proof}
Mark at $U=CMR$, using $R=1$ for individuals. Round suffixes after the last mark, including empty
ones, balancing on the tree of Lemma~\ref{thm:4.7}. Suffix loads are at most $U$ by the unmarked
heads, so Lemma~\ref{thm:4.9} suffices for individuals.

For groups add a feed per mark as a leaf edge of the lifting tree and a private arm per site. Warm the
combined flow at scale $C_1h$ with $C_0$ large after $C_1$. Trace group counts backwards
proportionally to mass. Counts per unit mass lie in $[\delta/(2R),\delta/R]$ at sites and hence by
averaging on each positive edge. Identify feed tails, round group counts within floors and ceilings
with exact withdrawals and assign the groups. On a positive suffix edge or feed of warmed load
$x\ge2C_1h\gg R$ their true load lies between $c\delta x$ and $3\delta x\le x/2$. Subtract it and its
tree extension. Apply Lemma~\ref{thm:4.9} to the rest, treating feeds as tree edges and dropping
private arms. Physical loads are at most $U+O(h)$. Thus the combined error is $O(h)$ physically and on
the tree. For large $C_1$ each used feed carries between $x/2$ and $3x/2$, a fixed fraction in groups.

In both cases lift the changes for $O(h)$ per edge and relative cost $O(h/U)$. Fix suffixes and
complete labels at $s$. In the group case trim away ungrouped labels by Lemma~\ref{thm:4.11}, giving
nonsource marks private intake arcs. Each intake was at least $U/2$, so remains at least $c_0U$ for a
constant $c_0>0$. All withdrawals are now at marks for threshold $c_0U$. Divide by $2R$ and make
counts divisible by $M$ as above, since $c_0U/(2R)=c_0CM/2$. Scaling back costs $O(R)$.
\end{proof}

\begin{lemma}[Trimming a site]\label{thm:4.11}
For weights at most one suppose designated labels account for a fraction in $[\alpha,\beta]$ of each
occupied site's mass, $0<\alpha\le\beta\le1$. For site masses at least $C/\alpha^2$ we can complete
the others at cost $O(1/\alpha^2)$ per edge, leaving amounts between $\alpha x/2$ and
$(\beta+\alpha/2)x$ on the warmed flow $x$ below.
\end{lemma}
\begin{proof}
Warm at scale $100/\alpha^2$ and trace labels backwards proportionally to mass. The designated
fraction stays in $[\alpha,\beta]$ by averaging. Group other labels into intervals $((1-\epsilon)v,v]$
with $\epsilon=\alpha/16$, $v=(1-\epsilon)^j$, $j\ge0$. Round each count flow within floors and
ceilings with exact withdrawals and assign labels to paths. At fractional count $a$ this changes mass
by at most $v+\epsilon va$. On a positive arc the errors sum to at most $1/\epsilon+\epsilon
x_e/(1-\epsilon)\le\alpha x_e/2$. Subtract the paths.
\end{proof}

For weights in $[aP,AP]$ with fixed $0<a\le A$, divide by $AP$. Trimming a fixed fraction costs
$O(P)$. To retain a specified share of at least $1/S$ by count, remove up to half per step with
$\alpha=a/(2A)$. This costs $O(P(1+\log S))$ for sufficiently large final lists.

\subsection{Thinning buckets and separating types}\label{sec:4.3}

We reduce large counts by a constant factor. The key is to replace all discrepancies at a site by a
few opposite pairs. Fix $p\le\gamma/4$ small, $N$ large as in Lemma~\ref{thm:4.4}, then $L$
sufficiently large that even $pL/2$ suffices there.

Initially all buckets end at ordinary posts. During thinning each occupied nonsource post $u$
withdraws $w_u\ge N$ buckets. At most $w_u/N$ of them continue along individual terminal links to
private sinks, with no restriction at $s$. True signed values have magnitude at most $A$, and the
comparison has relative bound $A$ on the core, withdrawals and terminal links. It gives the true
totals at ordinary sites and sinks. At each sink the links come in pairs with opposite errors of
magnitude at most $A$.

\begin{lemma}[Thinning balanced buckets]\label{thm:4.12}
Suppose the minimum high count suffices for Lemma~\ref{thm:4.4}. Retain the highs of count at least
$L$. There is a new core on them satisfying the same conditions with $A$ replaced by $\Gamma A$, for a
constant $\Gamma$ independent of $L$. Each retained count falls to between $p/2$ and $2p$ times its
old value. Fixed and remaining paths together use each occurrence exactly once, changing signed totals
by at most $\Gamma A$ per retained high. A dropped high has fewer than $L$ remaining occurrences.
\end{lemma}
\begin{proof}
Detach terminal links, counting their signs at their tails. Prescribe these signs in
Lemma~\ref{thm:4.4}. Cut paths at retained stations and reattach the links to the prescribed
deliveries. If no station survives simply complete the buckets. Otherwise assign ordinary buckets
arbitrarily to the other deliveries at their sites. The discrepancy $e_j$ of delivery $j$ is its
assigned sign minus the true value. Thus $|e_j|\le3A$ and the discrepancies sum to zero at each site.
At ordinary tree sites use true values since all origins coincide.

\paragraph{Pairing deliveries.}
Join two copies of the retained core's parent tree $T$ at their roots. Put $B=1000NA/p$. For $e_j>0$
send $e_j/B$ from the first copy of the delivery origin to its site, and for $e_j<0$ send $-e_j/B$
from the site to the second copy of the origin. Give each site a separate vertex. Close to a signed
circulation on the doubled tree and round within floors and ceilings. Mark the deliveries rounded to
one, pairing equal numbers of opposite signs at each site. Replace the discrepancies by $+B,-B$ on
each marked pair and zero elsewhere. Projecting both trees to $T$ corrects origin totals in the core
comparison at cost at most $2B$ per tree edge. With $D_u,G_u$ counting all and marked deliveries from
$u$, for $s\notin X$ we have
\[
 G(X)\le \frac{3p}{1000N}D(X)+2\delta T(X)\le\frac{p\kappa(X)}{100N}
\]
by Lemma~\ref{thm:4.2} and large $L$. For $A=0$ mark nothing.

\paragraph{Choosing the next buckets.}
Apply Lemma~\ref{thm:4.6} with $a=f=1$, one group per delivery. At the root keep only marks and
complete the rest. Marks become new terminal links. For other collected deliveries fix their
collection paths and deliveries as suffixes, leaving ordinary withdrawals at the starts. Subtracting
these disjoint occurrences and $W$ leaves exactly the unused deliveries to complete by decomposition.

\paragraph{Correcting the signs.}
Let $y$ be the corrected core comparison and $v$ the flow of new delivery signs on the chosen paths,
including provisional paths on $W$. Then $Z=v-y$ is a circulation bounded by $O(B)$ on links. By
\eqref{eq:63} and \eqref{eq:59} transfer it to $W$, obtaining $\widetilde Z$ with relative bound
$O(B/p)$ and change $O(B/p)$ per whole high. Subtract $\widetilde Z$ from the part of $v$ on $W$. This
leaves the required withdrawals and charges just $Z-\widetilde Z$ for the transfer.
\end{proof}

We can keep several rows of labels together in each bucket. A balanced bucket has fixed nominal weight
within each physical network. Every feed retains its own attachment and nominal weight, even if pairs
from different networks share an ordinary tree bucket. Their unique tree prefixes preserve the nominal
totals by descendant sums.

\subsubsection{Separating types of demand}\label{sec:4.3.1}

\begin{lemma}[Exposing one type per arc]\label{thm:4.13}
Give each site of a single-source reference a type and mass at least $C_0t$ for large $C_0$. We can
expose one network per type on disjoint physical arcs, with feeds of mass at least $t$ attached to a
common tree. Suppose these networks can be rounded for $\epsilon_0t$ physically and jointly on the
tree, with $\epsilon_0$ small. Then we can fix the rounded suffixes for $O(t)$ per edge, leaving a
nonnegative reference supplying only meetings of different types. At each meeting the two original
masses were at least $t$ each and within a factor two, and each changes by at most $\epsilon_0t$.
\end{lemma}
\begin{proof}
Warm at scale $t$. Trace mass backwards, pooling each type at a vertex. While two types are present,
stop equal amounts of both, exhausting the smaller. If the remainder is below $t$, stop it too. This
creates one meeting. Send the surviving type backwards, filling one entering arc at a time. If the
last piece is below $t$, raise it to $t$ from the preceding full arc. Full arcs carry at least $2t$,
so each positive stream has mass at least $t$.

Keep direct source feeds and add a feed per side of each meeting. The unused flow supplies their joint
masses. Give meetings private withdrawal arms and use Lemma~\ref{thm:4.7} at threshold $t$ on this
flow. Attach both sides at the end of their arm and direct feeds at the root. There are at most the
total mass divided by $t$ feeds. After rounding, lift the supply changes for $O(\epsilon_0t)$ per arc
and relative change at most $1/4$. Each arc also pays for warming and at most one type's rounding.
Complete direct feeds.
\end{proof}

\subsection{Splitting a circulation by terminal class}\label{sec:4.4}

We must partition a count flow before seeing the circulation. For a binary split we give each station
a class and each link in a small subflow its head's class. Each change of class requires extra paths
to the tail. To pay for them, contract the highs of a single-source flow $G$ with private sinks. Write
$O_G(X)$ for flow leaving $X$, $D_{G,i}(X)$ for withdrawals of class $i$ there and $\ell_G(X)$ for the
total crossing flow.

\begin{lemma}[Assigning stations to two classes]\label{thm:4.14}
There is an assignment $c(v)\in\{0,1\}$ off $s$, respecting terminal classes, such that for both
classes and all $X$ missing $s$,
\[
 \ell_G(X\cap\{c=i\})\le A\big(O_G(X)+D_{G,i}(X)\big)
\]
for an absolute $A$.
\end{lemma}
\begin{proof}
Let $V(f)$ be variation weighted by $G$, with increases and decreases $V^\pm(f)$. Conservation gives
$V(f)=2V^-(f)+\sum_tG_tf(t)$ for $f(s)=0$, summing over terminals. First find fractional classes
$b_0+b_1=1$, $b_i\ge0$, respecting terminals with
\begin{equation}
 V(\mathbf1_X b_i)\le C\big(O_G(X)+D_{G,i}(X)\big). \label{eq:64}
\end{equation}
The upper closure of the left sides is closed and convex. By separation it suffices to satisfy each
nonnegative priced sum. For prices $\lambda_{i,X}$ put
\[
 p_i(v)=\sum_{X\ni v}\lambda_{i,X},\qquad P=\sum_{i,X}\lambda_{i,X}(O_G(X)+D_{G,i}(X)).
\]
Raise the wrong price at each sink above twice the correct price. This only reduces decreases, and
each decrease is covered by sets the arc leaves. Thus
\[
 V^-(p_0)+V^-(p_1)+\sum_tG_tp_{c(t)}(t)\le P.
\]
Set $a=\min(p_0,p_1)$ and $z=(2a-p_0)_+$. Then $V(a)\le2P$ and $V(z)\le2V^+(z)\le4V(a)+2V^-(p_0)$.
Take $b_0=z/a$ when $a>0$ and choose a cheapest class otherwise. This respects terminals and uses only
prices at most $2a$. On an arc $uv$ the priced internal decreases are bounded by
\[
 \sum_i p_i(u)(b_i(u)-b_i(v))_+
 \le2a(u)|b_0(u)-b_0(v)|\le2|z(u)-z(v)|+2|a(u)-a(v)|.
\]
Summing costs $O(P)$. Exits and terminal terms cost at most $P$ before doubling decreases, proving \eqref{eq:64}.

Fix class $i$ wherever $b_i\ge2/3$ and extend to minimize crossing weight between classes, ignoring
arcs from $s$. To test $X,i$, reassign $X$ by thresholding $b_i$ at one uniform value in $[1/3,2/3]$.
This respects fixed classes and expected internal crossings cost at most three times internal
variation. An entrance can change only at a head with $b_i\ge1/3$. Hence by minimality the old
internal crossings cost at most $3V(\mathbf1_Xb_i)+O_G(X)$. Entrances into $X\cap\{c=i\}$ also have
$b_i\ge1/3$ at the head. Add these and the exits and apply \eqref{eq:64}.
\end{proof}

\begin{theorem}[Splitting by class]\label{thm:4.15}
Let $K$ be an integral single-source flow on an acyclic station graph with private sinks in $q$
classes. For absolute $C,d$ and $B_0\ge1$, suppose all throughputs are at least $Cq^d B_0$. There is
an integral partition $K=\sum_i N_i$ by terminal class with fixed pairings through suppressed stations
and remaining throughputs at least $B_0$. At most $Cq^d B_0$ occurrences per high are suppressed
across all classes. Every circulation $|Z|\le K$ admits circulations $Z_i$ on the compressed flows
satisfying, after expansion,
\[
 |Z_i|\le Cq^dN_i,\qquad \left|Z-\sum_i Z_i\right|\le Cq^d B_0
\]
on all links and highs.
\end{theorem}
\begin{proof}
For one binary split start with throughputs at least $C_*T$ and in each child keep stations of
throughput at least $T$, for large $T,C_*$. We show constant relative bounds with $O(T)$ absolute
error.

\paragraph{Paying for changes of class.}
Fix a large even constant $L$, then a small $\epsilon$. By Lemma~\ref{thm:4.3} take disjoint portions
$G,S,H$ of $K$, a half, a quarter and a sufficiently deep descendant of the remaining quarter. On
whole-station cuts $\ell_S\asymp\ell_G\asymp\ell_K$ and $\ell_H\le\epsilon\ell_G$. On all port cuts
$\ell_K\le C(\ell_H+\nu)$. The depth is constant, so $H$ retains throughput at least $T$ for large
$C_*$.

Apply Lemma~\ref{thm:4.14} to $G$. An $H$ link changing class from $i$ to $1-i$ is a \emph{switch}.
Let $w_i$ count these by tail, excluding $s$. For $s\notin X$,
\begin{equation}
 w_i(X)\le\ell_H(X\cap\{c=i\})\le\epsilon A(O_G(X)+D_{G,i}(X)). \label{eq:65}
\end{equation}
Route $L$ link-disjoint unit prefixes in $S$ to each switch tail. Indeed $L\sum_i w_i(X)\le L\epsilon
A\ell_G(X)\le S(\delta^- X)$, the integral max-flow test.

\paragraph{Partitioning the counts.}
Give $H$ links the class of their head. For a switch from $i$, assign one prefix to $1-i$ and the
other $L-1$ to $i$. The new class now balances at the tail. Class $i$ loses one exit and gains $L-1$
prefixes. The unused flow $F$ therefore has extra starts $Lw_i$ of class $i$. Since it contains $G$,
\eqref{eq:65} implies
\begin{equation}
 Lw_i(X)\le O_F(X)+D_{F,i}(X)\qquad(i=0,1). \label{eq:66}
\end{equation}
These are the two cut tests for routing class zero inside $F$ with its prescribed starts and
withdrawals, using subtraction for complementary cuts. Integrality completes the partition. Each
station survives in its own class by the $H$ entrances.

\paragraph{Pairing the prefixes.}
For prefixes to switches from $i$, retain endpoints and stations of throughput at least $4T$, pairing
through the rest. Remaining throughputs are at least $L$ and withdrawals even. Halve exactly by
Lemma~\ref{thm:4.3}. Choose one path per switch to its tail from one half. These paths $B$ get class
$1-i$. The other prefixes $A$ contain the entire other half, so
\begin{equation}
 \ell_B\le C(\ell_A+\nu). \label{eq:67}
\end{equation}
All retained prefix stations survive in child $i$, by class at endpoints and by throughput in $A$
elsewhere. In each suppressed child preserve the pairings in $A$ and paths in $B$, continuing
terminating $B$ paths onto their switches. These prescriptions for both directions are disjoint and
cover every incident $H$ link in the suppressed child, since none enters. Pair the rest arbitrarily.

\paragraph{Splitting the circulation.}
Move $Z$ onto $H$ by \eqref{eq:59} for $O(1)$ per link and whole high. Assign high currents to the
station classes and link currents to head classes. For each switch send its current along the matched
$B$ path in the new class and transfer the negative of this prefix current to $A$ in the old class by
\eqref{eq:67} and \eqref{eq:59}. This corrects all switch tails and balances $s$ by summation. The two
currents together cost $O(1)$ per retained prefix high and $O(T)$ elsewhere since fewer than $4T$
prefix occurrences were suppressed there. They respect all pairings. Summing entering link bounds
gives the relative bound on highs.

\paragraph{Recursion.}
Fix partitions and pairings in a balanced hierarchy of height $j=\lceil\log_2 q\rceil$. Start at
$C_*^jT_0$ for $T_0$ a large constant times $B_0$ and divide the threshold by $C_*$ at each level.
Relative bounds multiply to at most $C^j$. Each split costs $O(C^j C_*^jT_0)$ per explicit high. Once
a high is suppressed in a branch at most $C_*^jT_0$ occurrences remain there, each costing $O(C^j)$
for all later changes. A link has one occurrence. Summing over fewer than $2q$ nodes proves the
bounds.
\end{proof}

\subsection{Keeping a fraction of the labels}\label{sec:4.5}

We route most labels and leave balanced buckets for later. Their nominal signs cancel, so the next
comparison depends only on small deviations.

\paragraph{Cuts with a common exterior.}
For networks attached to $E$ count crossing highs and tree edges in $\nu$, physical links in $\ell$.
With minimum physical high count $M$, the weight $\nu+\ell/M$ has minimum cut at least one by the
earliest station argument. Sample jointly in Lemmas~\ref{thm:4.3} and \ref{thm:4.5}, then solve
separately in each network. Indeed a cut in one network extends by giving $E$ and all other networks
the source bit. Thus the withdrawal tests and the last bound of \eqref{eq:63} are needed only
separately, while both link bounds hold jointly.

\paragraph{Two rounding rules.}
In network $i$ write signs as $\pm d_i+\xi$, with nominal values $\pm d_i$, $1/4\le d_i\le3$, and
deviations $|\xi|\le\eta$. Use either $(u,J)=(1,h)$ or $(u_*,I)$, with $k^{O(1)}$ labels in total.

\emph{Counts.} For $2F$ slots on an integral flow $F$, nominal target $Z$ requires upper count
\begin{equation}
 P=F+Z/(2d_i). \label{eq:68}
\end{equation}
Suppose $P$ has the prescribed upper withdrawals, $|Z|\le d_iF$ and each positive $F_e\ge u$. Round
$P$ to $P'$ by Lemma~\ref{thm:4.1} with multipliers $2d_i$. Both $P'$ and $2F-P'$ are nonnegative
since $F/2\le P\le3F/2$ and we round within floors and ceilings or within $u/100$. The error
$2d_i(P'-P)$ costs $O(u)$ physically and $O(J)$ jointly on $E$. For a circulation $Z$ we may round
$Z/(2d_i)$ on its support alone and add $F$.

\emph{Exchanges.} To change two deliveries to the same site by opposite amounts of magnitude at most
$1/8$, reserve $u$ unused labels per band on each side. A swap acts on the tree path between their
origins. For $\eta$ small and, when $u>1$, $u\eta h=o(1)$, all transfers can be made jointly within
$O(J)$ on the tree and $O(u)$ per transfer. For $u=1$ round a fraction of one swap in the required
direction by Theorem~\ref{thm:2.3}.

For $u>1$ form $2u$ opposite-band pairs across deliveries, half facing each way. Their gaps have mean
$\bar d\asymp1$ and range at most $4\eta$. Giving the first side each upper label with fraction $1/2$
changes its load by $O(u\eta)$. Fraction $t/(2u)$ instead adds $(t-u)\bar d$, so $t=u+O(1)$ achieves
the desired change. Round these $t$ on tree paths with weights $\bar d$ by Section~\ref{sec:4.1} for
$O(I)$, moving each by at most $u/100$. For rounded $t'\in[0,2u]$, interpolate between the $t'$
smallest and $t'$ largest gaps to get sum $t'\bar d$. The two sums differ by at most $8u\eta$, so
rounding this binary choice by Theorem~\ref{thm:2.3} costs $O(u\eta h)=o(1)$.

For any zero-sum list of changes at a site in $[-1/8,1/8]$, repeatedly take a change opposite to the
running sum. Each prefix sum stays in that interval. Transfer it across the corresponding boundary.
This uses at most $2u$ labels per band per delivery, with the same joint error.

\subsubsection{Gathering buckets and routing the rest}\label{sec:4.5.1}

Post $v$ has $2bD_v$ labels with signs $\pm d_i+\xi$, $1/2\le d_i\le2$. The comparison $Y$ has their
withdrawals and $|Y|\le cbK$ physically, for small $c$, $\eta\le c$ and $b$ sufficiently large
compared with $u$.

\paragraph{Collecting balanced groups.}
Offer $aD_v$ disjoint groups of $l$ labels per band, $al\le b/4$. Collect $f$ groups per bucket,
$fl\ge b$, keeping $b$ labels per band and leaving the excess at the new site. Our choices are
\[
\begin{array}{lccc}
 &l&a&f\\
 \text{Unrestricted quadruples}&2&\lfloor b/40\rfloor&b/2\\
 \text{Choosing a width in Section~\ref{sec:4.7}}&2&\lfloor b/40\rfloor&rb/2\\
 \text{Bundles in Section~\ref{sec:4.9}}&2r&1&F_0
\end{array}
\]
Use Lemma~\ref{thm:4.6} with no marks, modulus $N$, $4pf\le a\gamma$ and minimum high count $CN/p$.
This collects $fw_v$ groups at $v$. Fix the borrowed paths as suffixes. Write $Q$ for $l$ times the
borrowing flow and $q^*$ for its signed load. Then
\[
 Q\le(b/4)(K-W),\qquad |q^*|\le2\eta Q,\qquad
 F=b(K-W)-Q\ge(3b/4)(K-W).
\]
The remaining ordinary labels use $2F$ slots. Indeed, if $t_v$ borrowed paths end at $v$, then
$F_v=bD_v-lt_v+(lf-b)w_v$, including the excess at the new site.

\paragraph{Filling the remaining slots.}
Give buckets provisional paths on $W$ with signed flow $V$, so $|V|\le2\eta bW$. The target
$U_0=Y-q^*-V$ has the ordinary withdrawals. Use \eqref{eq:63} and \eqref{eq:59} jointly with the
exterior to move its link values to $K-W$ for $O(cb)$ per edge. For small $c$ the result satisfies
$|U|\le F/10$ by the link bound and summing entrances.

Give ordinary labels provisional paths on $2F$ with deviation flow $z$. Apply \eqref{eq:68} to $U-z$.
Withdrawals prescribe the actual upper counts, $|z|\le2\eta F$, and positive counts in $F$ are at
least $3b/4$. Assign the bands to paths of $P'$ and $2F-P'$. Their signed flow is
\[
 U+2d_i(P'-P)+Z,\qquad Z=z_{\rm actual}-z .
\]
The circulation $Z$ is bounded by $4\eta b$ on links. Transfer it to $W$ by \eqref{eq:59} and
\eqref{eq:63} at cost $O(\eta b/p)$, obtaining $\widetilde Z$. The next comparison $V-\widetilde Z$
has the bucket withdrawals and relative bound $O(\eta b/p)$. Counts add to $2F+2Q+2bW=2bK$, and signed
changes sum to
\[
 (U-U_0)+2d_i(P'-P)+(Z-\widetilde Z).
\]
This costs $O(b+J+\eta b/p)$ per high, link and tree edge, omitting $J$ without exterior edges. For
private terminals append a link per bucket carrying its true sign and a high carrying their sum.

On a link of $W$ all $2b$ slots remain free. If $|Y|\le BK$, the signed load on a physical link outside $W$ is
\begin{equation}
 O(B+u+\eta b). \label{eq:69}
\end{equation}
Indeed $U_0$ and hence $U$ are $O(B+\eta b)$ on links by the second bound in \eqref{eq:63}. Borrowed
labels and $Z$ add $O(\eta b)$, rounding $O(u)$.

\subsubsection{Two bands with constant width}\label{sec:4.5.2}

\begin{lemma}[Two bands]\label{thm:4.16}
Let $K$ be a single-source station flow of minimum throughput at least $Ch$. Each private terminal $v$
has $bK_v$ labels per band $\pm1+\xi$, $b=2048$, $|\xi|\le\eta$, with at most $k^2$ labels in all.
Suppose $x$ has their signed withdrawals and $|x|\le cbK$. For small $c,\eta$ and large $C$ there are
supported paths using exactly $2b$ slots per unit with signed error $O(hm)$ per high and link.
\end{lemma}
\begin{proof}
Allow withdrawals at arbitrary posts with at least $bK_v/2$ labels per band. Maintain relative bound
$cb$ and minimum count $L=\lceil Ch\rceil$. Use Section~\ref{sec:4.5.1} with unrestricted quadruples,
fixed small $p$, modulus $N$ of Lemma~\ref{thm:4.4} and no exterior. This costs $O(b)$ and leaves
balanced buckets with relative bound $O(\eta b/p)$ and minimum count $pL/2$.

Cut the signed paths of Lemma~\ref{thm:4.4} at highs of count at least $L$. If none survive, finish
along those paths. Otherwise assign buckets to deliveries at each site. The required changes sum to
zero and are $O(\eta b/p)\le1/8$. Exchange with $u=1$ on the retained parent tree for $O(h)$.
Lemma~\ref{thm:4.2} and signed transshipment lift this for $O(h)$ per high and $O(h/L)$ per link. Fix
deliveries, completing those from $s$. Each retains at least $b-2$ labels per band and the relative
bound returns to $O(\eta b/p+h/L)\le cb$.

Each round costs $O(h)$ and reduces surviving counts by a factor of at least $1/(2p)$. Below $L$,
exact counts bound all future changes by $O(bL)$. There are $O(m)$ rounds.
\end{proof}

\subsubsection{Saving separated pairs for a later correction}\label{sec:4.5.3}

\begin{lemma}[Separated pairs in one band]\label{thm:4.17}
Take $D>0$ and either
\[
 R\ge m^2,\quad V=4096,\qquad\text{or}\qquad
 g^{C_1}\le R<m^2,\quad V=2b_* ,
\]
where $C_1$ is large and the second case assumes Proposition~\ref{thm:4.21}. Let $F$ be a station core
of minimum count $T$ for a sufficiently large polynomial in $R$. Give each post $V$ labels per unit
withdrawn, of values in $[0,D]$, paired there with gaps at least $D/R$. Allow $k^2$ labels in the
first case and $O(k)$ in the second.

We can choose a comparison $0\le Y\le VDF$ with the true withdrawals so that for any subsequent
circulation $|U|\le DR^{-d}F$, for sufficiently large constant $d$, we can realize $Y-U$ within
$DR^{O(1)}$ per high and link using exactly $V$ slots per unit.
\end{lemma}
\begin{proof}
Use Lemma~\ref{thm:4.16} in the first case and Proposition~\ref{thm:4.21} in the second. Both accept
$V/2$ labels of each sign per unit and width $O(R^{-2})$ for large $C_1$, with minimum count $B_0$ and
error bounded by $R^{O(1)}$.

\paragraph{Choosing the comparison.}
Normalize by $D$ and bin at mesh $R^{-3}/100$. There are $n=O(R^6)$ ordered bin pairs. Offer one group
of $V/2$ pairs per unit. Use Lemma~\ref{thm:4.6} with $f=n$, no marks, $p=\gamma/(4n)$ and modulus $N$
large enough for Theorem~\ref{thm:4.15} with $n$ classes and leaf count $B_0$. This requires only
$T=R^{O(1)}$.

At each resulting site $v$, some bin pair contains at least $Vw_v/2$ of the $nVw_v/2$ collected pairs.
Keep that many for $W$ and give $v$ a private terminal arm. The class $i$ specifies centers
$\alpha_i\pm\delta_i$ with $\delta_i\ge1/(4R)$. Fix collection paths as suffixes. If $t_v$ paths end
at $v$, the flow left after subtracting $W$ and these paths withdraws $D_v-t_v+(n-1)w_v$ groups. Route
remaining labels on it arbitrarily.

Partition $W$ by Theorem~\ref{thm:4.15}. Throughputs suffice by $T$ and the modulus on new arms. On
class $N_i$ send $V$ times each terminal's mean in original units along its paths, giving
$|Y_i-VD\alpha_iN_i|\le VDR^{-3}N_i$. Together with fixed paths this defines $Y$.

\paragraph{Making the correction.}
Move $U$ to $W$ by \eqref{eq:63} and \eqref{eq:59} at cost and relative bound $O(nDR^{-d})$, extending
by zero on new arms. Split it into circulations $U_i$ on the fixed classes. For large $d$ their
relative bounds and the absolute splitting error are at most $DR^{-3}$. Apply the chosen result in
class $i$ to values and comparison
\[
 \theta=\frac{\xi/D-\alpha_i}{\delta_i},\qquad
 x_i=\frac{Y_i-VD\alpha_iN_i-U_i}{D\delta_i}.
\]
Indeed $\theta=\pm1+O(R^{-2})$ and $x_i$ has the correct withdrawals and relative bound $O(VR^{-2})$.
Exact counts restore centers for free. Scaling by $D\delta_i$ and summing costs $DR^{O(1)}$, also on
expansion since only $R^{O(1)}$ occurrences per high are suppressed, each costing $O(VD)$.
\end{proof}

\subsection{Rounding two narrow bands with exact counts}\label{sec:4.6}

We first prove the fixed-size case below using only the first case of Lemma~\ref{thm:4.17}.
Sections~\ref{sec:4.8} and \ref{sec:4.9} then deduce Proposition~\ref{thm:4.21}. This makes both cases
of Lemma~\ref{thm:4.17} available for the variable-size proof.

\begin{proposition}[Exact counts]\label{thm:4.18}
In the attached networks of Section~\ref{sec:4.5} give each private terminal $v$ of network $i$
exactly $2bK_v$ labels of values
\[
 p_i\pm d_i+\xi,\qquad 1/2\le d_i\le2,\qquad 0\le\xi\le\eta .
\]
Suppose $x$ has the true withdrawals, $|x-2bp_iK|\le cbK$ physically, and every physical high count
exceeds a sufficiently large absolute constant. In either regime below there are supported paths
filling exactly $2b$ slots per unit on every physical high and link with signed error $O(gJ)$ there
and jointly on $E$.
\[
\begin{array}{lcccc}
 & b&\eta&\text{Number of labels}&(u,J)\\
 \text{Fixed size}&\text{constant}&m^{-C_*}&\le k^2&(1,h)\\
 \text{Variable size}&\asymp I&g^{-2A}&O(k)&(u_*,I)
\end{array}
\]
\end{proposition}

Take $c$ small. In the fixed case choose a large even $b$, then $C_*$ large. The fixed-size proof
gives $b_*\le C_{\rm wide} I$ in Proposition~\ref{thm:4.21}. For the variable case take $b$ the next
even integer above $C_bI$, with $C_b>120(C_{\rm wide}+1)$ sufficiently large, then choose $A$ large.

Subtract $p_i$ per label and its descendant sums on $E$. Exact counts restore these offsets for free.
We first handle sites with many separated pairs. Section~\ref{sec:4.7} finds these pairs at the right
scale.

\subsubsection{Using separated pairs}\label{sec:4.6.1}

\begin{lemma}[Separated pairs]\label{thm:4.19}
Use either regime of Proposition~\ref{thm:4.18}. The minimum high count need only suffice for
Lemma~\ref{thm:4.4} and an ordinary halving. Give each terminal $v$ in network $i$ exactly $bK_v$
labels per band
\[
 \pm d_i+\xi,\qquad 1/4\le d_i\le3,\qquad 0\le\xi\le D\le20\eta .
\]
Assume $K_v\ge N$ as in Lemma~\ref{thm:4.12}, true withdrawals and $|x|\le uK$ physically. If $D>0$,
put $R=D^{-a}$ for a small absolute $a>0$. In one specified band per network require at least
$0.4bK_v$ disjoint pairs of gap at least $D/R$ at every terminal.

There are supported paths filling $2b$ slots per unit within $O(J)$ on all highs, links and jointly on
$E$. Each physical link carries signed load $O(u)$ and at least $0.4b$ labels of each band.
\end{lemma}
\begin{proof}
Process the two choices of band separately. Say it is the plus band. Include the exterior as in
Section~\ref{sec:4.1}, counting its highs in $\nu$ and parallel entrances in $\ell$. Contract branches
below the constant threshold at cost $O(b)$ by exact counts. The relative bound extends by descendant
sums. Detach physical networks for source rounding, where only feed changes affect the tree since tree
withdrawals have unique prefixes.

For $D=0$ use \eqref{eq:68} with $F=bK$, $Z=x$. Each link has $b+O(u)$ upper labels. For $D>0$ a
change of deviations as small as $4bD$ per link can accumulate on a high. Lemma~\ref{thm:4.17} can
absorb a circulation of size $DR^{-d}$ per link. To bridge the gap, make the last choices on a small
subflow and spread their deviation errors over a larger one. The small flow depends on the first
rounding, so we reserve the larger flow in advance to cover every possible set of surviving stations.

\paragraph{Parameters.}
Take $V=4096$ for $R\ge m^2$ and $V=2b_*$ otherwise. Only the variable case needs the latter. Set
\[
 r=2u,\qquad r_0=C'r,\qquad L=\lceil CJ/r\rceil
\]
for large fixed $C,C'$. Then $rL=O(J)$ and $3V+3r+r_0\le b/10$ by the choice of $b$ and $u_*/I=o(1)$.
We call a bound $DR^{O(1)}$ \emph{small} if the exponent is independent of $a,C_*,A$. Take $a$ small
enough that all such bounds below are $O(\sqrt D)$, then $C_*$ or $A$ large enough for
Lemma~\ref{thm:4.17}, with $R\ge m^2$ in the fixed case and $b,L,J,h\le R^4$ in both cases.

\paragraph{An adjustable row.}
A row sets aside the same number of labels per band per unit. On a core $F$ of minimum count $T$ as in
Lemma~\ref{thm:4.17}, use $V$ per band. Apply that lemma to the plus deviations, preserving separated
pairs, and assign minus labels arbitrarily with the same counts. This gives $Y_F$ of relative bound
$2VD$. For any later circulation $|U|\le DR^{-d}F$ we can realize $Y_F-U$ to small error.

Nominal signs cancel on physical links. Tree posts receive buckets balanced within each network, so
descendant sums give zero nominal total on tree highs. Match bands by network on parallel tree
entrances at cost $O(VD)$ per link.

\paragraph{Halving and lifting.}
Follow one child of Lemma~\ref{thm:4.3} with free withdrawals, fixing balanced buckets on the other.
After each step suppress stations below $L$ by arbitrary pairings, fixing delivery suffixes and moving
their buckets to the origins. After $i$ steps from $F$ surviving counts are $2^{-i}F_e+O(1)$. For cuts
on the original ports the final links of the surviving flow $W$ satisfy
\begin{equation}
 \ell_W\le \rho^i\ell_F+O(L\nu)\qquad(\rho<1). \label{eq:70}
\end{equation}
Indeed each step discards a constant fraction of crossings up to $O(\nu)$, and each split station
costs at most $L$ crossings once, at suppression. Regard $W$ links as shortcuts on the original ports.
A circulation $|U|\le BW$ thus transfers to $F$ by \eqref{eq:59} with relative bound $O(B\rho^i)$ and
absolute change $O(BL)$ per high and link. The same estimate holds against the expansion of $U$ since
fewer than $L$ passages remain at suppression.

\paragraph{The flows and rows.}
Choose $j=O(\log R)$ with $\rho^j\le R^{-d-10}$ and increase $T$ so $T\ge C_0^jL$ for a large absolute
$C_0$, allowing the prescribed sample below in the halving constants. Take $i=O(\log R)$ halvings from
$K$ so each survivor had original count at least $T$. Call the result $P$. Compress $K$ to these
stations, keeping the links of $P$ and pairing the complement by conservation. This gives
$K_0\supseteq P$. Take $j$ further halvings of $P$ to get $H$, then suppress stations below $T$ in $H$
by fixed pairings to obtain $H^c$.

After rounding the bulk we obtain $G$ from $K$ by $j'=O(\log R)$ steps of Lemma~\ref{thm:4.12} at
threshold $L$. We can choose $j'$ now so every possible $G$ uses only stations of $H^c$. Indeed
$pL/2\le G_e\le(2p)^{j'}K_e$ at survivors, while $H_e=2^{-i-j}K_e+O(1)$ whenever $K_e\ge2^{i+j+1}T$.
Empty flows require no choices.

Use the following allocation per band per unit of $K$, with balanced buckets on each complement and on fixed suffixes.
\[
\begin{array}{lccccc}
 &\text{Adjustable}&\text{Auxiliary}&\text{Fixed}&\text{Adaptive}&\text{Bulk}\\
 \text{Labels}& V&r_0&V+r&V+2r&b_0\\
 \text{Flow}& K_0&H&H^c&K\text{ reduced to }G&K
\end{array}
\]
Here $b_0=b-3V-3r-r_0\ge0.9b$. Keep $3V/2$ separated plus pairs per unit intact for the three sets of $V$ slots.

\paragraph{First correction.}
Fix $Y_{K_0}$ and give all other rows provisional balanced paths. Write $Y_H,Y_G$ for provisional
signs of the fixed and adaptive groups on their working flows, the latter still on $K$. Subtract all
provisional contributions, including bulk deviations, from $x$. Round the resulting bulk target of
relative bound $u+O(bD)$ by \eqref{eq:68}. The nominal error costs $O(J)$ and the change of deviations
is a circulation $|E_1|\le4bDK$.

Give the adaptive group target $Y_G-E_1$. Form $G$ by the $j'$ steps, keeping its rows together. All
relative bounds, transfers and errors on surviving highs stay small since $\Gamma^{j'}=R^{O(1)}$. A
dropped high has fewer than $L$ remaining occurrences, each changing by $O(r)$ since the $V$ pairs
stay nominally balanced and $bD$ is small. This costs $O(rL)$. If $G$ is empty keep the other
provisional paths and realize $Y_{K_0}$ with zero correction.

Otherwise each final terminal pair calls for a small transfer between deliveries to the same physical
site. Use the last $r$ pairs per delivery for exchanges on the parent tree of $G$, costing $O(J)$
since $uDh=o(1)$. Its minimum count is at least $pL/2$. Lemma~\ref{thm:4.2} lifts the imbalance for
$O(J)$ per high and $O(J/L)$ per link. Fix terminal links and subtract provisional deviations after
exchanges. What remains has the nominal withdrawals of the exchange row and relative bound $O(J/L)$
plus a small term, at most $rd_i$ for large $C$. Round this row by \eqref{eq:68}. Subtract its
deviation change, a circulation bounded by $4rDG$, from the provisional signs of the untouched $V+r$
pairs. Their comparison $Y'_G$ now has relative bound $O(bD)$.

\paragraph{Second correction.}
Combine the fixed and remaining adaptive groups on $A=H^c+G$, keeping parallel links distinct. Both
have $V+r$ pairs per unit. Since every station of $G$ occurs in $H^c$, $A$ has minimum count $T$. Use
$V$ pairs for an adjustable row $Y_A$. The other $r$ pairs have target $Y_H+Y'_G-Y_A$ with true
withdrawals and relative bound $O(bD)$.

A high suppressed in $H^c$ may carry nearly $T$ links. To cancel their combined effect on expansion we
allow nonzero nominal signs only on a sample of these links. Sample $H^c$ links at dyadic rate in
$[C_4/T,2C_4/T]$ with auxiliary weight $\nu+\ell_{H^c}/T$. For large absolute $C_4$,
Lemma~\ref{thm:A.2} gives $S$ satisfying
\[
 \delta S\le C_1(\nu+\ell_{H^c}/T),\qquad \ell_{H^c}\le C'_3T(\nu+\delta S).
\]
Keep $S$ through $j$ halvings of $A$ to get $W$. No station is suppressed since $T\ge C_0^jL$. Indeed
$\ell_A\le A_0^j(\nu+\ell_{\rm current})$ by Lemma~\ref{thm:4.3}, so $\delta S\le\epsilon\ell_{\rm
current}+2C_1\nu$ for large $C_0$, allowing the prescription inductively. Put $M=S\cup(W\cap G)$. Then
\[
 \ell_A\le A_0^j(\nu+\ell_W)\le O(A_0^jT)(\nu+\delta M).
\]
Give the $r$ pairs provisional paths on $W$ and its complement. Subtract their deviations from the
target. Transfer this small circulation to $M$ and the highs by \eqref{eq:59}, still at small cost and
small relative bound on $W$. Round by \eqref{eq:68} on this support alone and assign labels on $W$.
Apart from a deviation change $|U_W|\le4rDW$ the error on explicit highs is $O(J)$, and the nominal
sign on physical links of $H^c$ vanishes outside $S$.

\paragraph{Canceling the nominal sign inside compressed links.}
Restrict this nominal sign to physical links of $H^c$, obtaining $e$ supported on $S$ with $|e|\le6r$.
The sample upper bound and \eqref{eq:59} move $e$ to $Q$ on $H^c$ with the same incidence, bounded by
$O(r/T)$ per link and $O(r)$ per high. Expand $Q-e$ to $H$ as the auxiliary nominal target. Its link
bound $O(r)$ suffices in \eqref{eq:68} by the choice of $r_0$.

At explicit highs the target costs $O(r)$. At each high suppressed in forming $H^c$ the $e$ terms
cancel and fewer than $T$ occurrences of $Q$ cost $O(r)$. This includes omitted tree branches, which
have no retained descendant and receive $e$ only through physical feeds. Earlier omissions in $H$ and
bypasses in $G$ each hide only $O(L)$ passages per high, costing $O(rL)$. Auxiliary rounding costs
$O(J)$ and leaves a deviation change $|U_H|\le4r_0DH$.

\paragraph{Canceling the deviations.}
Lift $U_W$ to $A$ and $U_H$ to $P\subseteq K_0$ by \eqref{eq:70}. The relative bounds are
$O(rD\rho^j)$ and $O(r_0D\rho^j)$, both at most $DR^{-d}$. Subtract these circulations from
$Y_A,Y_{K_0}$ and realize both targets by the adjustable rows. On expansion $K_0$ hides $O(2^i L)$
occurrences per high, $P$ hides $O(L)$ and $A$ hides $O(T+L)$, so all small errors stay small. The
total is $O(J+rL)=O(J)$ with exact slots.

The bulk supplies at least $0.4b$ labels per band on each physical link since $b_0\ge0.9b$ and its
nominal sign is $O(u+bD)$. Adjustable rows are nominally balanced. The other rows have only $O(r)$
labels per link and deviations cost at most $2bD$ in all, giving signed load $O(u)$.
\end{proof}

\subsection{Selecting a width by pairing labels}\label{sec:4.7}

We choose the width and the separated pairs together when gathering labels. Each meeting of different
types then supplies pairs for a strictly larger width.

\begin{lemma}[Signs on unit paths]\label{thm:4.20}
In attached networks with private sinks, a sufficiently large constant minimum physical high count and
$|y|\le AK$ physically, $K$ decomposes into unit paths of constant signed values of magnitude at most
$2A$, with exact signed withdrawals and error $O(A)$ per physical high, link and exterior edge.
\end{lemma}
\begin{proof}
Include the exterior, contracting branches below the constant threshold. The bound extends by
descendant sums and private withdrawals equal their high counts. Use Lemma~\ref{thm:4.4} without
prescriptions. Each contracted edge has only a bounded number of occurrences.
\end{proof}

\subsubsection{The meeting rule}\label{sec:4.7.1}

Here and in Section~\ref{sec:4.9} apply Lemma~\ref{thm:4.20} once per new flow, storing the signed
paths unchanged until their turn. In each pass use just the paths now due. Their types specify, in
particular, their physical networks.

Trace these paths backwards, identifying copies of each explicit station. At each post match paths of
different types until at most one type continues. Cut matched pairs there. Their suffixes are
\emph{active}, their prefixes \emph{residual}. Unmatched paths reaching feeds are active in full.
Constant signs give exact comparisons on both parts.

Keep active private terminals and stations of count at least $L_A$ in each active type and $L_R$ in
the residual flow. Join through other stations along the paths. On retained residual ports and
exterior $E$, Proposition~\ref{thm:3.10} gives a tree $T$ with $\delta T\le C(\nu+\ell_{\rm res}/L_R)$
as in Section~\ref{sec:4.5}. With no residual stations take $T=E$. The last residual segment from a
retained post or actual exterior attachment to a meeting is its delivery, possibly empty. Attach the
active suffix to $T$ by a feed link at the delivery origin. Direct feeds keep their attachments.

Two bounds suffice on expansion.
\begin{itemize}
\item Supply changes costing $P$ on $T$ lift by signed transshipment for $O(P)$ per residual high and
exterior edge, and $O(P/L_R)$ per residual link, hence also per unit on highs by summing entrances.
\item Only one active type crosses a high after matching at its post. Thus fewer than $L_A+L_R$
occurrences per high become hidden in one pass. If the current and final signs per such unit are
bounded by $B$, charge $O(B(L_A+L_R))$ once for all subsequent changes there.
\end{itemize}

\subsubsection{Choosing a width during collection}\label{sec:4.7.2}

\begin{proof}[Proof of Proposition~\ref{thm:4.18}]
Subtract offsets. With $a,u,J$ from Lemma~\ref{thm:4.19} put
\[
 D_0=10\eta,\qquad D_{j+1}=D_j^{1+a/2},\qquad n=\min\{j:D_j\le k^{-4}\},\qquad r=8(n+1).
\]
Then $n=O(g)$. Round deviations down to the $D_n$ grid and adjust the comparison along arbitrary paths
of the given counts. Rounding and restoration cost $O(k^2D_n)$ with initial relative change at most
$2bD_n$. Process indices from $n$ down to zero.

\paragraph{Collecting and selecting.}
At a retained post with $d$ residual deliveries suppose we have $2bd$ labels including $\lfloor
b/40\rfloor d$ disjoint quadruples, two labels per band. If we require a gap $D_i$, each quadruple
must contain a same-band pair of gap at least $D_i$. Assume a comparison with true withdrawals and
relative bound $O(u)$.

Use Section~\ref{sec:4.5.1} with $f=rb/2$, rate $p=c'/r$ for small $c'$ and modulus $N$ large enough
for Lemmas~\ref{thm:4.12}, \ref{thm:4.19} and \ref{thm:4.20}. Set
\[
 L_R=\lceil C(rN+J/u)\rceil .
\]
This suffices for Lemma~\ref{thm:4.6} and for Lemma~\ref{thm:4.20} after collection. Since $gu=O(J)$,
we have $uL_R=O(J)$ in both regimes.

At a new site of count $w$ sort each band of the $rbw/2$ quadruples and pair corresponding ranks of
its two halves. Each pair straddles a median. Match the two lists of pairs arbitrarily into new
quadruples. Classify each by the band of the larger gap $\Delta$, breaking ties arbitrarily, and the
index $j$ with
\[
 D_{j+1}/2\le\Delta<D_j/2,\qquad\text{or } j=n\text{ if }\Delta=0.
\]
The grid covers all gaps. If $D_i$ was required, every old quadruple had a label at distance at least
$D_i/2$ from its band median. At least a quarter of the new quadruples thus have $\Delta\ge D_i/2$,
hence $j<i$. Restrict to these when required. Among $2(n+1)$ classes some class supplies $bw/2$
quadruples. Their labels lie within $D_j/2$ of the respective medians, equaling them at $n$.

Keep these as $w$ balanced buckets and finish all other labels by the same collection operation. This
costs $O(J)$ since $b=O(J)$ and $\eta b/p=o(1)$. Give buckets private terminals and apply
Lemma~\ref{thm:4.20}. Store the paths of signs $O(r\eta b)=o(1)$ at index $j$ with the designated band
and the two medians.

\paragraph{Starting the process.}
The initial relative bound $cb$ gives at least $0.9b$ labels per unit per band. To reduce this bound
use unrestricted quadruples in Section~\ref{sec:4.5.1} at a small constant rate with modulus $N$. This
needs only a large constant minimum count, costs $O(J)$ and gives balanced buckets of relative bound
$O(\eta b)$. Apply Lemma~\ref{thm:4.20} and treat every path as residual with delivery ending at its
terminal.

Assign one bucket per delivery. The prescribed minus actual signs sum to zero at each site and are
$O(\eta b)$. Exchange on $T$ for $O(J)$, leaving sign $O(u)$ and at least $b-2u$ labels per band per
delivery. Fix deliveries, completing those from the exterior. Lifting costs $O(J)$ and leaves relative
bound $O(\eta b+J/L_R)=O(u)$. Now collect and select without a required gap.

\paragraph{Processing one index.}
At index $j$ use cells $[tD_j,(t+1)D_j)$ on deviations, or individual grid points at $n$. Group by
designated band and both median cell indices modulo four, giving constantly many passes. Within a pass
the type specifies both cells and the physical network. Use the meeting rule with $L_A$ the constant
threshold of Lemma~\ref{thm:4.19}.

In one active type each band has width at most $D=2D_j$ and designated gaps are at least $D_{j+1}/2\ge
D^{1+a}$ for $j<n$. At $n$ take $D=0$. Subtract the midpoint of the two lower endpoints, an offset
$O(\eta)$ restored exactly by counts. The half-gap lies in $[1/4,3]$ and the relative bound stays
$o(1)$. Terminal counts are multiples of $N$ and all $bK_v/2$ designated pairs qualify. Apply
Lemma~\ref{thm:4.19} jointly on $T$ for $O(J)$ there and on each active high. Each active link,
including each feed, carries sign $O(u)$ after restoring the offset and at least $0.4b$ labels per
band. Complete direct feeds.

At a meeting within a network, one median cell index differs. In that band the medians differ by at
least $3D_j$, so every cross-pair has gap at least $D_j$. Exchange $\lfloor b/8\rfloor$ labels of that
band between deliveries, keeping suffixes from the meeting fixed. At least $0.4b-\lfloor b/8\rfloor$
original labels of the band remain. Match these to incoming labels to get $\lfloor b/40\rfloor$
disjoint quadruples of gap at least $D_j$ on each delivery. Its sign changes by $O(b\eta)$. Restore it
fractionally with opposite-band pairs outside these quadruples and round as at initialization for
$O(J)$ on $T$ and $O(u)$ per delivery.

Fix deliveries and lift as before. With relative bound $O(u)$ collect again, requiring gap $D_j$. New
indices are strictly smaller. At zero all medians are in the first cell, so there is no meeting.

\paragraph{Accounting for hidden occurrences.}
Work backwards over passes. Each link reserved by the initial collection has final sign $O(u)$. Indeed
this holds on fixed active suffixes and deliveries, and on residual links outside the next reserve by
\eqref{eq:69}. A reserved link passes on all its slots, inheriting the next bound without adding
error. Joining links copies the path sign to every occurrence. Waiting paths are unchanged.

Stored signs are $o(1)$, so hidden occurrences cost $O(u(L_A+L_R))=O(J)$ per high per pass, including
initialization. Explicit changes cost $O(J)$ per pass on each high and jointly on $E$. Original links
cost $O(b)$ directly. Sum over $O(g)$ passes and restore the grid.
\end{proof}

\subsection{From very narrow bands to wider bands}\label{sec:4.8}

The fixed-size case of Proposition~\ref{thm:4.18} handles widths polynomially small in $m$. For
Lemma~\ref{thm:4.17} we need widths polynomially small in $g$. We can afford polynomial losses in the
minimum count and error, but must control the number of labels per unit.

\begin{proposition}[Wider bands]\label{thm:4.21}
For some integer $b_*=O(g^{5/2})$ and absolute $A_0,A_1,A_2,c>0$ the following holds. Let $K$ be a
single-source acyclic station flow of minimum high count at least $g^{A_0}$. Give each private sink
$v$ exactly $b_*K_v$ labels per band $\pm1+\xi$, $|\xi|\le g^{-A_1}$, with $O(k)$ labels in all. If
$x$ has their signed withdrawals and $|x|\le cb_*K$, supported paths can fill exactly $2b_*K$ slots
within $O(g^{A_2})$ on every high and link.
\end{proposition}

We want buckets of equal size and nearly equal weight at many sites. Round deviations to a grid and
seek equal integer sums. We first allow signed repetitions, then realize each signed use by changing a
subset. Lemma~\ref{thm:4.24} combines these steps so that each label is used at most once.

\subsubsection{Short integer representations}\label{sec:4.8.1}

A \emph{palette} $A$ consists of tokens of integer values $a\in[Q'/2,Q']$, with $Q'$ large.
Equal-valued tokens remain distinct. Put
\[
 v_a=(a,1),\qquad \ell=\log(8Q'),\qquad 10\sqrt\ell\le t\le Q',\qquad t_0=5t .
\]
We take $t=10\sqrt\ell$ here and a larger value in Section~\ref{sec:4.10}. We track sum and
cardinality in a lattice of rank $O(\ell)$ where short real representations have short integral
replacements.

\paragraph{Removing relations.}
Start with the unit vectors of $\mathbb Z^A$. At each step columns $w_a$ generate a lattice $\Gamma$
and map linearly to $v_a$. For a probability vector $p$ call $\Sigma=\sum_a p_aw_aw_a^\top$ a moment.
Use on its range the norm given by the least Euclidean length of coefficients representing $x$ on
columns $\sqrt{p_a}w_a$. Projection gives the quotient norm. If $\Sigma h=x$, the minimizing
coefficients $\sqrt{p_a}w_a^\top h$ are orthogonal to the kernel. Hence by Cauchy--Schwarz
\begin{equation}
 \|x\|_\Sigma^2=x^\top h,\qquad x=\sum_a y_aw_a,\qquad
 y_a=p_aw_a^\top h,\qquad \sum_a|y_a|\le\|x\|_\Sigma . \label{eq:71}
\end{equation}
Write $c_\Sigma(K)$ for the covolume of $\Gamma\cap K$ in this norm for rational $K$ in the range.
Quotienting by a rational $E\subseteq K$ leaves covolume $c_\Sigma(K)/c_\Sigma(E)$ in $K/E$ by
Section~\ref{sec:3.7}. For invertible $\Sigma$ the full covolume in lattice coordinates is
$1/\sqrt{\det\Sigma}$. Thus quotienting by $K$ gives
\begin{equation}
 \sqrt{\det\overline\Sigma}=c_\Sigma(K)\sqrt{\det\Sigma}. \label{eq:72}
\end{equation}
Quotient by any nonzero rational $K$ in the kernel of the target map lying in the range of a moment with
\begin{equation}
 c_\Sigma(K)/c_\Sigma(E)<t_0^{\dim K-\dim E}
 \qquad(E\subsetneq K\text{ rational}). \label{eq:73}
\end{equation}
Rank decreases. At termination $c_\Sigma(K)\ge t_0^{\dim K}$ for every moment and every such kernel
subspace, since a violation of least dimension would satisfy \eqref{eq:73}.

\paragraph{Compatibility.}
For $A\subseteq U$, the map $\phi$ to the final lattice $\Gamma_U$ taking columns to their namesakes
factors through every step on $A$. Otherwise $E=K\cap\ker\phi$ is proper at some step. With the same
probabilities on $U$, the norm on $\phi K$ is at most the quotient norm on $K/E$ by minimizing over
all preimages. Also $\Gamma_U\cap\phi K$ contains the image of $\Gamma\cap K$. Its covolume is
therefore at most $c_\Sigma(K)/c_\Sigma(E)$, contradicting termination on $U$. Taking $U=A$ both ways
proves uniqueness. Steps on a subpalette can always be taken first by giving the other columns zero
mass.

\paragraph{Rank and growth.}
The rank $d$ of $\Gamma_A$ is at most $4\ell$. Otherwise take $q=\lceil4\ell\rceil$ independent
columns with uniform probabilities. In the lattice they generate the moment determinant is $q^{-q}$.
In the target lattice it is at most $(Q')^2$ by coordinate bounds, and one in rank one. By
\eqref{eq:72} the kernel covolume is at most $Q'q^{q/2}<t_0^{q-2}$, still an upper bound in the full
lattice. This contradicts termination.

Let $\Sigma_A$ maximize moment determinant and put
\[
 R_1(A)=\log\big(t^d\sqrt{\det\Sigma_A}\big).
\]
Then $0\le R_1(A)=O(\ell)$. Indeed use uniform mass on $d$ independent columns for the lower bound. By
\eqref{eq:72} and termination, projecting to any image through which the target factors gains a factor
at least $t_0/t$ per lost dimension inside the logarithm. Projection to the target gives the upper
bound.

Under inclusion $R_1$ never decreases and gains at least $\log 2$ unless the induced map is an
isomorphism. After projection extend the rank-$e$ image by $s$ independent columns to full rank in
$\Gamma_U$. For $s=0$ a proper image contributes its index to the square root determinant. For $s>0$
give each added column mass $1/(e+s)$ and the old distribution the balance. The lattice index is at
least one, giving a factor at least
\[
 t^s\left(\frac e{e+s}\right)^{e/2}(e+s)^{-s/2}
 \ge\left(\frac t{\sqrt{\exp(1)(e+s)}}\right)^s\ge2^s.
\]

\paragraph{Keeping few tokens.}
Start $D$ with one token and add any $a$ for which $\Gamma_D\to\Gamma_{D\cup\{a\}}$ fails to be an
isomorphism. Thus $|D|=O(\ell)$. After processing $D$, each other token attaches by one quotient of
dimension one, leaving $\Gamma_D$ unchanged. Attach them in any order, giving earlier additions zero
mass. Further quotients of total dimension at most $\operatorname{rank}\Gamma_D$ give $\Gamma_A$.

Keep $D$ and record the moments for these further quotients. For a step of dimension $b$ in rank $e$
let the columns of $X$ be a basis of $K$ and solve $\Sigma Y=X$. By Carathéodory's theorem $X$ is a
convex combination of at most $1+eb$ matrices $w_aw_a^\top Y$. Keeping those tokens preserves a moment
sending $Y$ to $X$, hence by \eqref{eq:71} the norm on $K$. We can repeat all further steps.
Termination persists since every remaining moment was available on $A$. Including at most $1+d(d+1)/2$
tokens realizing $\Sigma_A$ preserves both lattice and score with $O(\ell^2)$ tokens.

\paragraph{Undoing a quotient.}
Suppose a real coefficient vector has integral image after a quotient of dimension $b$. To make its
previous image integral without changing its projection, we need a correction in a translate of
$\Gamma\cap K$. Every quotient of rank $q>0$ of this lattice has covolume below $t_0^q$ by
\eqref{eq:73}. Two points of a cube of side $2t_0$ agree modulo the lattice by volume, giving a
nonzero vector of length at most $2t_0\sqrt q$. Project off a shortest vector successively and round
back in reverse. Orthogonal errors of length at most $t_0\sqrt b$ give norm at most $t_0b$. By
\eqref{eq:71} undoing quotients of dimensions $b_j$ costs
\begin{equation}
 \sum_a|\Delta y_a|\le t_0\sum_j b_j . \label{eq:74}
\end{equation}
For the final column matrix $W$ this gives
\begin{equation}
 Wy\in\Gamma_A\ \Longrightarrow\ Wn=Wy\ \text{for some }n\in\mathbb Z^A,\quad
 \|n\|_1\le\|y\|_1+O(t_0\ell). \label{eq:75}
\end{equation}
Indeed undo the further quotients back to $\Gamma_D$ for $O(t_0\ell)$. Represent the resulting point
on all attached columns and $D$ with minimum $\ell_1$ norm. Splitting signs, a basic optimum uses at
most $\operatorname{rank}\Gamma_D$ columns. Keep just these and $D$. Each attachment uses only its own
token and $D$, so the remaining quotients to undo have total dimension $O(\ell)$.

\subsubsection{Shifting subset sums}\label{sec:4.8.2}

For independent fair bits $\epsilon_b$ let
\[
 X_D=\sum_{b\in D}\epsilon_bv_b,\qquad F(D)=H(X_D),\qquad
 \Phi(A)=\max_{D\subseteq A,\ |D|=M}F(D)
\]
where $H$ denotes entropy in natural units. Take $M=\lceil C_M\ell\rceil$ with $C_M$ large and $\eta_0=10^{-4}$.

\begin{lemma}[Shifting a subset sum]\label{thm:4.22}
If $|D|=M$, $a\notin D$ and $\Phi(D\cup\{a\})\le F(D)+\eta_0$, then with probability at least $0.99$
both $X_D\pm v_a$ are subset sums of $D$.
\end{lemma}
\begin{proof}
For $U=D\cup\{a\}$ the gain $F(U)-F(U\setminus\{b\})$ equals $\log 2-H(\epsilon_b\mid X_U)$. These
gains sum to at most $F(U)$ by conditional subadditivity. Counting sums gives
$F(U)\le\log((M+2)((M+1)Q'+1))\le2\ell$. Delete a bit of least gain to obtain
\[
 F(U)-F(D)\le 2\ell/(M+1)+\Phi(U)-F(D)\le 2/C_M+\eta_0.
\]
The left side is at least $\log 2$ times the probability that $X_U$ determines $\epsilon_a$. If either
shift fails, at least one choice of $\epsilon_a$ makes it determined. Thus failure has probability at
most $2(2/C_M+\eta_0)/\log 2<0.01$.
\end{proof}

\begin{lemma}[Realizing several shifts]\label{thm:4.23}
Let $A_*,A_1,\ldots,A_N$ be disjoint palettes of size at least $M$, with $N\ge20(d+\log(2|A_*|))$.
Give their tokens columns $w_a\in\mathbb R^d$ of norm at most $L$ mapping to $v_a$ under one linear
map. Suppose $\nu_i$ is a convex combination of column means on sets $D\subseteq A_i$ of size $M$ with
$F(D)\ge\Phi(A_i\cup A_*)-\eta_0$. There are subsets $T_i\subseteq A_i$ with
\begin{equation}
 \left\|\sum_i\sum_{b\in T_i}w_b-\frac M2\sum_i\nu_i\right\|\le dL. \label{eq:76}
\end{equation}
Their total in the two target coordinates can be changed by any list of at most $N/2$ shifts $\pm
v_a$, $a\in A_*$, allowing repetitions, by reselecting subsets.
\end{lemma}
\begin{proof}
In a sum of convex combinations in $\mathbb R^d$, a basic solution preserving the sum has at most $d$
positive entries beyond one per combination. Apply this to $\sum_i\nu_i$. All but $d$ indices now have
one set $D_i$. Take independent uniform random subsets of these sets. For a fixed $a\in A_*$, call an
index bad if either shift fails. By Lemma~\ref{thm:4.22} the probability of more than $N/4$ bad
indices is at most $2^N(0.01)^{N/4}$. A union bound gives an outcome working for every $a$.

Complementing a subset in $D_i$ interchanges the shifts. The two sums average half the full column
sum. Apply the basic solution argument to these binary choices, leaving at most $d$ more undecided
indices. On undecided indices of either step fractional inclusions give the correct total. Make all
but $d$ individual inclusions integral the same way and round the rest, proving \eqref{eq:76}. Every
token still admits both shifts at $3N/4-2d>N/2$ or more decided indices. Assign requests greedily to
distinct indices.
\end{proof}

\subsubsection{Choosing a common sum}\label{sec:4.8.3}

\begin{lemma}[A common target]\label{thm:4.24}
There are integers $r=O(\ell^2)$, $B=O(\ell^{5/2})$ and $J,T_0=\ell^{O(1)}$ with these properties.
\begin{enumerate}
\item Each palette of size at least $M$ has a level monotone under inclusion and contains a subpalette
of the same level of size in $[M,r]$.
\item Each palette of size in $[M,r]$ has a stage in $\{0,\ldots,J\}$, ordered first by level, and a
target in $[BQ'/2,BQ']$. If two palettes of the same stage have different targets, their disjoint
union has higher level.
\item If $T_0$ disjoint palettes have the same stage and their union has the same level as each, their
common target is a sum of $B$ distinct tokens of the union.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose the means for Lemma~\ref{thm:4.23} so they change little under inclusions at the same level.
The remaining correction will then have a short integer representation.

\paragraph{Defining the level.}
Set $j=\lfloor\Phi(A)/\eta_0\rfloor$. In $\Gamma_A$ let $C_A$ be the convex hull of column means on
$M$-sets $D\subseteq A$ with $F(D)\ge j\eta_0$. Over moments $S$ and $\nu\in C_A$ maximize the
determinant of the positive definite block
\[
 G(S,\nu)=\begin{pmatrix} S&\nu\\ \nu^\top&H_0\end{pmatrix},
 \qquad H_0=16\ell .
\]
Write $G_A=G(S_A,\nu_A)$ at the maximum, $R(A)=\log(t^d\sqrt{\det G_A/H_0})$ and $\rho=\ell^{-40}$.
Varying $\log\det$ at $\Sigma_A$ towards $w_aw_a^\top$ gives $\|w_a\|_{\Sigma_A}^2\le d$. Thus
$\|\nu\|_{\Sigma_A}^2\le d\le H_0/4$ throughout $C_A$. Since $\det G/H_0=\det S(1-\|\nu\|_S^2/H_0)$,
compactness gives a positive definite optimum and
\[
 R_1(A)-\tfrac12\log(4/3)\le R(A)\le R_1(A).
\]
Use the lexicographic rank of $(j,\lfloor R(A)/\rho\rfloor)$ among polynomially many possibilities as
level. Under inclusion $j$ cannot decrease. With $j$ fixed, a nonisomorphism raises $R_1$ by at least
$\log 2$, raising the level. For an isomorphism all feasible blocks remain feasible. To preserve the
level keep the $O(\ell^2)$ tokens preserving the lattice, one maximizing set for $\Phi$ and, by
Carathéodory, at most $1+d(d+1)/2$ tokens for $S_A$ and $d+1$ sets of size $M$ for $\nu_A$.

\paragraph{Stability.}
If $V$ maximizes $\log\det$ over a convex set and $U$ is feasible within $2\rho$ of the optimum, the
eigenvalues $\beta_i$ of $U$ relative to $V$ satisfy
\[
 \sum_i(\beta_i-1-\log\beta_i)\le2\rho,
\]
since the derivative towards $U$ gives $\sum_i(\beta_i-1)\le0$. Thus $U$ lies between $(1\pm
O(\sqrt\rho))V$. With constant tolerance, $\det S_A\ge(3/4)\det\Sigma_A$ likewise gives comparable
norms, so $\|w_a\|_{S_A}=O(\sqrt d)$. For $A\subseteq U$ of equal level identify their lattices.
Comparing $G_A,G_U$ gives $S$ blocks within factors $1\pm O(\sqrt\rho)$ and
\[
 \|\nu_A-\nu_U\|_{S_U}=O(\sqrt{H_0\rho})
\]
by testing the difference between $(x,0)$ and $(0,1)$ with $x^\top S_Ux=1$.

\paragraph{Coordinating the targets.}
Take $N$ the least even integer at least $C_N\ell^{3/2}$, $B=NM/2$, $T_0=N+1$. Make a graph on value
multisets of palettes of size in $[M,r]$, joining two when both levels agree with that of their
disjoint union. There are at most $n=(Q'+1)^{r+1}$ vertices.

In one round partition at least half the remaining vertices into mutually nonadjacent balls of radius
at most $\lceil\log_2 n\rceil$. Grow a ball until the next layer is no larger than the ball, which
takes at most this radius by doubling. Keep the ball, defer that layer to the next round and repeat on
the remaining induced graph. There are $O(\log n)=O(\ell^3)$ rounds.

Use level then round as stage. At each ball center $A$ choose a sum $z$ of $B$ columns, allowing
repetitions, within $O(d^{3/2})$ of $B\nu_A$ in the $S_A$ norm. Indeed express the mean by at most
$d+1$ columns of norm $O(\sqrt d)$ and round multiplicities between floors and ceilings preserving
$B$. Give the entire ball the value coordinate of $z$ as target. Along each edge identify lattices
through the union. Norms change by factors $1+O(\ell^{-20})$ and means by $O(\ell^{-19})$. Transport
$z$ to any palette $V$ of the ball along $O(\ell^3)$ edges. It still maps to the same value and
cardinality, with
\begin{equation}
 \|z-B\nu_V\|_{S_V}=O(d^{3/2})+O(B\ell^{-16}). \label{eq:77}
\end{equation}

\paragraph{Realizing the sum.}
Let $A_*,A_1,\ldots,A_N$ satisfy part 3. All pairwise unions have their level by monotonicity, so
targets agree. Identify lattices through the full union and use \eqref{eq:77} at $A_*$. In its norm
all columns have length $O(\sqrt d)$ and all $\nu_{A_i}$ are within $O(\ell^{-19})$ of $\nu_{A_*}$.

Since $\Phi(A_i\cup A_*)<(j+1)\eta_0$, Lemma~\ref{thm:4.23} applies. The difference between $z$ and
its subset sum is a lattice point of norm $O(d^{3/2})+O(B\ell^{-16})$. By \eqref{eq:71} and
\eqref{eq:75} it is a sum of at most $C\ell^{3/2}+O(B\ell^{-16})$ signed columns of $A_*$, with $C$
independent of $C_N$. This is at most $N/2$ for large $C_N$, then large $\ell$. Implement these shifts
by Lemma~\ref{thm:4.23} to make both target coordinates exact.
\end{proof}

\subsection{Routing buckets with exact counts}\label{sec:4.9}

Take the fixed size $b_0$ and exponent $C_*$ in Proposition~\ref{thm:4.18}. Put $Q=\lceil
m^{C_*+2}\rceil$. For each label $\sigma+\xi$, $\sigma=\pm1$, $|\xi|\le\eta=g^{-A_1}$, give its band
the token $3Q+\lfloor Q\xi\rfloor$. Apply Lemma~\ref{thm:4.24} with $Q'=4Q$, so $\ell=O(g)$.

A \emph{block} has $r$ labels per band with a designated palette of size in $[M,r]$ in each. Its type
is the target pair $(s_+,s_-)$ and its stage the pair of stages, ordered first by the sum of levels,
then lexicographically. Call the sum its level. There are at most $S=(J+1)^2=g^{O(1)}$ stages. A
\emph{bundle} has $2r$ labels per band, with level computed on its full palettes. Two blocks of
different types at one stage form a bundle of higher level.

A bucket of sign $\sigma$ consists of $B$ labels of that band with token sum $s_\sigma$. Its average weight lies in
\[
 [a_\sigma,a_\sigma+1/Q),\qquad a_\sigma=\sigma+\frac{s_\sigma-3BQ}{BQ}.
\]
For one stage and type take two blocks and $r$ spare labels per band as an \emph{anchor}. A unit
consists of an anchor and $b_0$ buckets of each sign for those targets, all disjoint. Thus there are
$b_*=b=3r+b_0B=O(g^{5/2})$ labels per band per unit. The anchor travels intact until a meeting.

\begin{lemma}[Forming units]\label{thm:4.25}
From $F_0z$ disjoint bundles at a site one can form $z$ units of one stage and type, of level at least
the minimum bundle level, where $F_0=2rS(2+b_0T_0)$.
\end{lemma}
\begin{proof}
Choose in each band a subpalette of size in $[M,r]$ preserving the full union's level. Reserve and
remove the bundles touched, at most $2r$, and repeat to exhaustion. Every pair selected has the
required level. A most frequent stage supplies at least $(2+b_0T_0)z$ pairs.

In each band these palettes together have their common level since they lie in the union available at
the first retained selection. Thus they have one type, and any $T_0$ pairs supply a bucket of each
sign by Lemma~\ref{thm:4.24}. For each unit take $b_0$ disjoint groups of $T_0$ pairs for buckets and
two further pairs for the anchor. Their reserved bundles supply at least $4r$ labels per band to fill
its blocks and provide spares.
\end{proof}

\subsubsection{Storing paths}\label{sec:4.9.1}

Fix small $\delta>0$, a constant $n$ large enough for Proposition~\ref{thm:4.18} and
Lemma~\ref{thm:4.20}, and $p=c_1/F_0$ for small $c_1$. Take $A_1$ large enough for $4r\eta\le1/8$ and
$\eta/p=o(1)$.

\begin{lemma}[Gathering units]\label{thm:4.26}
Suppose high counts are at least $L\ge Cn/p$. At each post give $2bD_v$ labels including $D_v$
disjoint bundles. Assume a comparison with their signed withdrawals bounded by $2\delta bK$ on arcs.
We can complete some labels and leave unit paths to private terminals. Each terminal takes a multiple
of $n$ units of one stage and type, with level at least the minimum bundle level. Each path carries a
constant sign of magnitude at most $\delta b$, giving the correct terminal totals. Counts are exact
and the cost is $O(b)$ per high and link.
\end{lemma}
\begin{proof}
Use the bundle line of Section~\ref{sec:4.5.1} with modulus $n$, $u=1$ and no exterior. Indeed
$4pF_0\le\gamma$ and $2r\le b/4$ since $B\asymp\ell^{5/2}$. Apply Lemma~\ref{thm:4.25} to the $F_0w_v$
bundles collected at each new site. Completing other labels costs $O(b+\eta b/p)=O(b)$ with relative
bound $O(\eta b/p)$ left. New terminal counts are multiples of $n$ and other highs retain at least
$pL/2$. Lemma~\ref{thm:4.20} gives the claimed signed paths for another $O(b)$.
\end{proof}

\subsubsection{Processing the stages}\label{sec:4.9.2}

\begin{proof}[Proof of Proposition~\ref{thm:4.21}]
Each sink initially supplies the bundles needed for Lemma~\ref{thm:4.26}. Apply it with $c\le2\delta$
and $g^{A_0}\ge L$ for a polynomial $L$ chosen below. Process stages in increasing order, keeping
later paths unchanged. Use the meeting rule of Section~\ref{sec:4.7.1} with $L_A=n$, $L_R=L$ and tree
$T$ on the residual core, possibly just $s$.

For each active type with count $F$ and comparison $X$, send one anchor per unit by any decomposition.
Its signed flow satisfies $|Y|\le6r\eta F$. For bucket averages take comparison $(X-Y)/B$. Write
$a_\pm=p_i\pm d_i$ with $|p_i|+|d_i-1|=O(\eta+1/Q)$. Then
\[
 |(X-Y)/B-2b_0p_iF|\le C(\delta+\eta+1/Q)b_0F .
\]
For small $\delta$ use Proposition~\ref{thm:4.18} jointly on $T$, since $1/Q\le m^{-C_*}$ and there
are at most $k^2$ buckets. Each feed and physical unit carries $2b_0$ buckets and an anchor, hence
$2b$ labels. Restoring $B$ costs $O(Bgh)$ on active highs and jointly on $T$. Complete direct feeds.

Exchange one block between anchors at each meeting. Each delivery now contains a bundle of strictly
higher level and its sign changes by at most $4r\eta\le1/8$. Correct this with spare labels by the
exchange rule of Section~\ref{sec:4.5} with $u=1$ for $O(h)$ on $T$, preserving suffixes and counts.
Disassemble buckets and complete deliveries from $s$.

\paragraph{Returning to the residual core.}
Origin changes cost $P=O(Bgh)$ on $T$ independently of $L$. Lifting restores withdrawals for $O(P)$
per high and $O(P/L)$ per link and per unit on highs. Choose $L$ polynomial in $g$ large enough for
Lemma~\ref{thm:4.26} and to make this relative cost at most $\delta b$. The remaining comparison is
bounded by $2\delta b$ per unit. If residual stations remain, apply Lemma~\ref{thm:4.26} and store the
new paths. Every returning site advances strictly.

The meeting rule charges $O(b(n+L))$ per high per pass for hidden occurrences. Explicit changes cost
$O(b+P)$ and original links cost $O(b)$ directly. Summing over $S$ stages and initialization gives a
fixed polynomial in $g$.
\end{proof}

\subsection{Buckets with a small difference in weight}\label{sec:4.10}

Proposition~\ref{thm:4.21} completes the variable-size case of Proposition~\ref{thm:4.18}. We now
return to weights in $[1/2,1]$. For buckets of weight about $P$ we pay $O(PI)$ once to round the
counts. When the two band centers differ by $O(\lambda)$, each of the $O(g)$ further passes costs only
$O(\lambda I)$.

\begin{lemma}[Paying for the gap]\label{thm:4.27}
Let $1\le P\le10g^{1/4}$ and $0<\lambda\le2$. In separate networks on a common exterior tree suppose
weights in network $i$ are
\[
 P_i\pm\lambda_i+\xi,\qquad P_i\asymp P,\qquad
 \lambda/2\le\lambda_i\le\lambda,\qquad 0\le\xi\le\lambda g^{-C_0}.
\]
Assume weights comparable to $P$, at most $k$ labels in all and equal numbers per band at each site,
at least $g^{C_2}$ each. For sufficiently large $C_0,C_2$ whole supported paths cost $O(PI+\lambda
gI)$ per physical edge and jointly on the exterior.
\end{lemma}
\begin{proof}
Take $b\asymp I$ from Proposition~\ref{thm:4.18}. Trim both populations at each site to the same
multiple of $2b$, keeping at least half for $O(P)$. Warm the reference including the exterior at scale
$CbP$ for large $C$. In this flow $x$ trace labels backwards proportionally to mass. The two bands
have the same fractional count $f$ on each arc, so physically $0\le x-2P_if\le2\lambda g^{-C_0}f$.

Round $f/(2b)$ between floors and ceilings to $K$, then $f-bK$ to $N$ by the second part of
Lemma~\ref{thm:4.1} with multipliers $2P_i/P$. Withdrawals $K_v=f_v/(2b)$ and $N_v=f_v/2$ are
integral. Warming leaves $O(k/(Cb))$ physical feeds and $f\ge cCb$ on its support. Hence $K\ge c'C$
there and $N\asymp bK\asymp f$. Only the second rounding affects the baseline $2P_i(N+bK-f)$, costing
$O(PI/g)$ physically and $O(PI)$ jointly.

Send one pair per unit path of $N$, with total deviation flow $Z$. The remaining $bK_v$ labels per
band have normalized signs $\pm\lambda_i/\lambda+\xi/\lambda$ and comparison
\[
 Y=(x-2P_if-Z)/\lambda .
\]
Its withdrawals are exact and $|Y|\le O(bg^{-C_0})K$ since $|Z|\le2\lambda g^{-C_0}N$. Represent $K$
by stations including private sink arms, sharing $Y$ equally on parallel links.
Proposition~\ref{thm:4.18} with zero offsets gives a sign flow $\widehat Y$ filling $2bK$ slots. The
total error is
\[
 2P_i(N+bK-f)+\lambda(\widehat Y-Y)
\]
with descendant sums on the tree. The second term costs $O(\lambda gI)$.
\end{proof}

\paragraph{The choice of bucket weights.}
Set $u=\lceil\log g\rceil$ and take $Q$ even of order $g^{C_Q}$ for a large fixed $C_Q$. A raw label
of weight $d$ has generator $a=\lfloor Qd\rfloor/Q$. A palette is a nonempty set of generators. A
bucket uses each generator of its palette with positive integral multiplicity. If its length is $l$
and generator sum $z$, its true weight, used throughout, lies in $[z,z+l/Q]$.

\begin{lemma}[Choosing the two sums]\label{thm:4.28}
For fixed sufficiently large $C_0$ there is a rule assigning each palette of size at most $r$, for
suitable $r=O(u^6)$, one of $O(u)$ ordered stages and a type there.
\begin{enumerate}
\item At stage $j$ buckets have length at most $R_j$ and mass comparable to $R_j$, where $1\le
R_j\le10g^{1/4}$. Each type specifies two bands as in Lemma~\ref{thm:4.27}, each realizable using
every generator. Their half-gaps lie in $[g^{-C_3}/2,\Lambda_j]$ for fixed $C_3$, with
$\sum_j\Lambda_j=O(1)$. Half-gaps in a stage need not be comparable.
\item Two palettes of different types at one stage have a union containing a palette of size at most
$r$ at a strictly later stage.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $\eta=g^{-C_3}$ with $C_3>C_0+10$ and take $C_Q>C_3+C_0+10$. Call $A$ \emph{fine} if some integers $z_a$ satisfy
\begin{equation}
 \eta\le\sum_{a\in A} z_a a\le2/u,\qquad \sum_{a\in A}|z_a|\le u^6. \label{eq:78}
\end{equation}
This property persists under inclusion.

\paragraph{Palettes without a small difference.}
Suppose $A$ is not fine and put $\alpha=\min A$. Two of $0,a,\ldots,ua$ modulo $\alpha$ are within
$\alpha/u$. Thus $|qa-p\alpha|\le1/u$ for $1\le q\le u$, $p\le3q$. Since \eqref{eq:78} fails, the
difference is below $\eta$. The reduced fraction within $2\eta$ of $a/\alpha$ is unique among
denominators at most $u$, which give spacing at least $u^{-2}$.

In any subpalette containing $\alpha$ let $D$ be the least common denominator. Heights $h_a=Dp/q$ have gcd one and
\[
 |a-h_a\alpha/D|<\eta,\qquad 1\le h_a\le3D,\qquad h_\alpha=D.
\]
Every residue modulo $D$ is a sum of at most $D-1$ heights since a shortest sum has distinct partial
residues. Subtract copies of $D$ to express one as at most $5D$ signed heights, also for $D=1$.

If $D$ first exceeded $u$ while adding generators, we would have $u<D\le u^2$. The corresponding
signed generator sum is within $5D\eta=o(u^{-2})$ of $\alpha/D\in[1/(2u^2),1/u)$, witnessing
\eqref{eq:78} since $5D\le u^6$. Thus $D\le u$ and $\tau_A=\alpha/D$ is preserved by keeping $\alpha$
and only generators that increased $D$. For $A\subseteq U$ both nonfine, use the same representation
of one in $A$ to see $|\tau_A-l\tau_U|\le10u\eta$ for an integer $l\ge1$.

Group $\tau_A$ by intervals $((2/3)^{j+1},(2/3)^j]$ in increasing $j$, using cells of length $u^3\eta$
as types and cell parity as two successive stages per interval. Different types at one stage have
spacings at least $u^3\eta$ apart. If the union is nonfine, one multiplier $l$ is at least two, so its
spacing lies in a later interval. Otherwise keep a witness of \eqref{eq:78} for the fine stages below.

Take $L=\lceil u^{10}\rceil$. Form buckets of heights $L,L+1$ by using each generator once, adding at
most $D-1$ heights to reach the desired residue and filling with copies of $\alpha$. There is room
since $3D(r+D)=o(L)$. For cell midpoint $v$, true masses are within $O(Lu^3\eta)$ of $Lv,(L+1)v$,
including rounding. Both lengths and masses are comparable to $L(2/3)^j$, and
$R_j=\lceil4L(2/3)^j\rceil$ suffices for both parities. Use equal intervals about the targets of width
at most $(v/2)g^{-C_0-1}$, taking $P_i$ midway between lower endpoints. The half-gap $v/2$ gives
geometrically summable stage bounds.

\paragraph{Fine palettes.}
These stages come last. Apply Section~\ref{sec:4.8.1} to integers $Qa$ with $B=\lceil g^{1/4}\rceil$
and $t=B^{1/3}$. Rank is bounded by a constant $d_0$ since for $d_0>2+12C_Q$ we have
$Qd_0^{d_0/2}<t_0^{d_0-2}$, excluding $d_0$ independent columns by the uniform moment argument. Keep
the $O(\log^2Q)$ tokens preserving $\Gamma_A,R_1(A)$ and a witness of \eqref{eq:78}, giving
$r=O(u^6)$.

\paragraph{Choosing centers.}
Fix small $\delta>0$ and take level $\lfloor R_1/\rho\rfloor$ for sufficiently small constant
$\rho>0$. Join small fine palettes at the same level when some lattice isomorphism
$\phi:\Gamma_C\to\Gamma_A$ preserves both target coordinates and
\[
 e^{-\delta}\Sigma_A\preceq\phi\Sigma_C\phi^\top\preceq e^\delta\Sigma_A .
\]
Palettes at the level of their union are joined, since inclusion induces isomorphisms and
Section~\ref{sec:4.8.3} compares each moment to the union's within $e^{\pm\delta/2}$.

Take a maximal independent set of centers and assign each palette to itself or an adjacent center.
Color centers within three steps differently. A bounded number of colors suffices. Transport all
centers within three steps to the central lattice and normalize its moment to the identity. The
transported moments lie in the compact set $e^{-3\delta}\operatorname{Id}\preceq S\preceq
e^{3\delta}\operatorname{Id}$ in bounded dimension. Two sufficiently close matrices give an edge by
the identity map, so a finite cover bounds the number of centers there. Use level then color as stage.
Adjacent palettes at one stage now share a center.

\paragraph{Two sums at each center.}
For the cardinality functional $\lambda$ and any moment $S$, $S\lambda$ is the mean column and
$\|S\lambda\|_S^2=\lambda^\top S\lambda=1$. At center $C$ round multiplicities in $B\Sigma_C\lambda$
as in Section~\ref{sec:4.8.3} to get a sum $z_-$ of $B$ columns within $O(1)$ in its norm. With a
witness of \eqref{eq:78} set $z_+=z_-+\sum_{a\in C}z_aw_a$. Their values divided by $Q$ differ by a
quantity in $[\eta,2/u]$.

Transport either point to an assigned palette $A$, calling it $z$. Mix a maximizing distribution there
with a fraction $\delta$ of the uniform distribution to get probabilities $p_a$ and moment $S$. Since
$\|w_a\|_{\Sigma_A}\le\sqrt{d_0}$, both $S$ and the transported center moment lie between $(1\pm
O(\delta))\Sigma_A$. Thus
\[
 \|z-BS\lambda\|_S=O(1+u^6+B\delta).
\]
Indeed the witness costs $O(u^6)$ and applying the two moments to $\lambda$ gives vectors within
$O(\delta)$ in this norm. Since $w_a^\top\lambda=1$ and $\|w_a\|_S=O(1)$, for small $\delta$ and large
$g$ the lift \eqref{eq:71} satisfies
\[
 y_a=p_aw_a^\top S^{-1}z\ge Bp_a/2\ge\delta B/(2r).
\]
Undoing all quotients by \eqref{eq:74} costs $O(t_0r)=o(B/r)$, leaving positive integer multiplicities
summing to the cardinality of $z$, within $u^6$ of $B$.

Take $R_j=2B$ and use the two values divided by $Q$ as lower endpoints of bands of width
$2B/Q\le(\eta/2)g^{-C_0}$. These bands define the type. Different types at one stage force a level
increase on union, preserved by the compression above. There are $O(u)$ stages, each with
$\Lambda_j=1/u$.
\end{proof}

\subsection{Rounding arbitrary demands}\label{sec:4.11}

\begin{proof}[Proof of Theorem~\ref{thm:1.1}]
First suppose all demands lie in $[1/2,1]$ and ignore costs. Use Lemma~\ref{thm:4.28} and take
$M=Q^{C_4}$ large enough that $M/(100Qg^{1/4})\ge g^{C_2}$. Each waiting site has a palette of size at
most $r$ and at least $g^{C_2}$ bucket pairs, one bucket of each band per pair. Labels in a bucket
travel together until regrouped.

Collect at least $M$ raw labels per surviving site by Lemma~\ref{thm:4.10} for $O(h)$. At a site of
size $n$ the most frequent generator occurs at least $n/Q$ times. Use its singleton palette to form as
many pairs as possible. This keeps at least $n/(2Q)$ labels and gives at least $g^{C_2}$ pairs.
Complete the rest by repeated trimming for $O(\log Q)$.

\paragraph{One stage.}
Process stages in order. At stage $j$ put $R=R_j$, $T=h+\Lambda_jgI$. Split off the reference for its
sites and expose types by Lemma~\ref{thm:4.13} at threshold $t=CT$. Regard buckets as labels. Divide
half-gaps into dyadic ranges $(\lambda/2,\lambda]$ starting at $\Lambda_j$. There are $O(\log g)$
ranges by the lower bound $g^{-C_3}/2$. Apply Lemma~\ref{thm:4.27} jointly within each range with
$P=R$. Since the upper endpoints sum to at most $2\Lambda_j$ and $R\le10g^{1/4}$,
\[
 RI\log g/h=O((\log g)^2/g^{3/4})=o(1).
\]
The total on the lifting tree is therefore $O(RI\log g+\Lambda_jgI)=O(T)$, small enough for large $C$.

After lifting and completing direct feeds, each meeting has mass $f\ge t$ with at least $f/4$ on each
side. Choose $\lfloor\delta f/R\rfloor$ new pairs for small fixed $\delta$, taking one bucket from
each side. Each weighs $\asymp R$ and contains all generators of both meeting palettes. Disassemble
the other buckets. Since $f\ge Ch$, Lemma~\ref{thm:4.10} with these pairs as groups completes unpaired
labels and leaves a multiple of $M$ pairs at each remaining site for $O(h)$ per edge.

\paragraph{Regrouping.}
At a site with $v\ge M$ pairs call a generator rare if fewer than $v/(2Q)$ raw labels have it. At most
$v/2$ pairs contain a rare generator. Pick a pair containing none. Its two palettes have different
types at the same stage, so their union contains a small palette of strictly later stage. Every
generator there occurs at least $v/(2Q)$ times.

Disassemble all pairs. The new stage uses at most $20g^{1/4}$ copies of any generator per bucket pair.
Thus we can form at least $\lfloor v/(40Qg^{1/4})\rfloor\ge g^{C_2}$ pairs, retaining a fraction at
least $g^{-O(1)}$ of labels. Repeated trimming costs $O(\log g)$. Add the new reference to the waiting
one. Regrouping at common vertices preserves paths by acyclicity.

Every returning site advances strictly. Changes telescope over $O(\log g)$ stages, giving
\[
 O\left(h\log g+gI\sum_j\Lambda_j\right)=O(gI)=O(g^{7/2}).
\]

\paragraph{Scaling and costs.}
Split a path decomposition into classes $2^{-j-1}<d_i\le2^{-j}$, $j\ge0$. Scale each class and its
reference by $2^j$, use the same $k$, and scale back. The errors sum with factor
$\sum_{j\ge0}2^{-j}=2$. For bounded $k$ any supported paths suffice.

Let $b$ be the resulting bound. Following \cite{STVZ26}, for any real $c$ minimize $c^\top z$ over
nonnegative flows supported on $x$ with its balances and $\|z-x\|_\infty\le b$. This compact set
contains $x$. Round a minimizer $z$ to an unsplittable $y$ supported on $z$ within $b$. For
sufficiently small $\alpha>0$, $z+\alpha(x-y)$ is nonnegative by support, preserves balances and
remains in the box since
\[
 z+\alpha(x-y)-x=(1-\alpha)(z-x)+\alpha(z-y).
\]
Optimality gives $c^\top y\le c^\top x$ and the triangle inequality gives $\|y-x\|_\infty\le2b$.
\end{proof}

\paragraph{Rounding with a prescribed mean.}
The supported unsplittable loads within $2b$ of $x$ form a finite set. By the cost argument no linear
functional strictly separates $x$ from this set. Hence $x$ is a convex combination of its loads,
giving a distribution on routings with mean $x$.

\appendix

\section{Signing and sampling cuts}\label{sec:A}
The tree in Section~\ref{sec:3.6} and the flow corrections in Section~\ref{sec:4} need one sample that works
for every cut. We deduce this from a signing theorem and then prove the theorem.

\subsection{From signs to samples}\label{sec:A.1}
Let $E$ be a list of undirected edges on $V$, with parallel copies distinguished and loops
discarded. A labeling $y:V\to\{0,1\}$ cuts $W_y=\{uv\in E:y(u)\ne y(v)\}$.
Fix nonnegative weights $c_{uv}$ on vertex pairs such that for every nonconstant $y$,
\[
                   r_y=\sum_{\{u,v\}} c_{uv}|y(u)-y(v)|\ge1.
\]

\begin{theorem}[Signing cuts]\label{thm:A.1}
For $0<\varepsilon\le1$ there are signs $\chi_e$ such that, for every $y$,
\[
           \left|\sum_{e\in W_y}\chi_e\right|
                \le\varepsilon |W_y|+C\varepsilon^{-4}r_y
\]
with an absolute constant $C$.
\end{theorem}

For a fixed cut write $\delta F$ for its number of crossings in an edge list $F$ and
$\delta A$ for its weight in a graph $A$.

\begin{lemma}[Cut sampling]\label{thm:A.2}
Let $A$ be a nonnegatively weighted undirected graph of minimum cut at least one
and $F$ an edge list on its vertices. For $q=2^{-j}$, $j\ge0$ integral, some sublist
$I\subseteq F$ satisfies on every cut
\[
               \tfrac34 q\,\delta F-C\delta A
                    \le\delta I\le\tfrac54 q\,\delta F+C\delta A.
\]
\end{lemma}
\begin{proof}
Start with $F_0=F$. At step $i$ keep the positive edges given by Theorem~\ref{thm:A.1} on
$F_{i-1}$ with auxiliary graph $A$ and $\varepsilon_i=c\,2^{-(j-i)/5}$. Then
\[
          |2\delta F_i-\delta F_{i-1}|
             \le\varepsilon_i\delta F_{i-1}+C\varepsilon_i^{-4}\delta A.
\]
Since $\sum_i\varepsilon_i=O(c)$, all products of factors $1\pm\varepsilon_i$
over suffixes lie in $[3/4,5/4]$ for small absolute $c$. Iteration gives the claim
for $I=F_j$, since $\sum_i2^{-(j-i)}\varepsilon_i^{-4}
\le c^{-4}\sum_{t\ge0}2^{-t/5}=O(1)$.
\end{proof}

\subsection{Two ways to control a cut}\label{sec:A.2}
Orient $E$ arbitrarily. The gradient $z_y(uv)=y(u)-y(v)$ has square
$w_y(e)=z_y(e)^2=\mathbf1_{W_y}(e)$. We transfer part of each indicator to later edges
in a fixed order. On the rest we approximate the gradients and round their squares
by matrix signing.

For an orthogonal projection $P$ on $\mathbb R^E$ put
\[
 U(P)=\operatorname{im}P\cap\{-1,0,1\}^E,\qquad
 D_y(P)=\min_{u\in U(P)}\|z_y-u\|_2^2.
\]
Set $\delta=\varepsilon/64$ and $\tau=\delta^2$. A marking $h\in\{0,1\}^E$ is
compatible with $P$ if $P_{ff}\le\tau$ whenever $h_f=0$.

\begin{proposition}\label{thm:A.3}
There are an order of $E$, a finitely supported distribution on compatible pairs
$(P,h)$ and a nonnegative matrix $\lambda$ with $\lambda_{ef}=0$ unless $e$ precedes $f$.
Writing $p_f=\mathbb E h_f$ and $B_y=\delta|W_y|+Lr_y$ for some $L=O(\varepsilon^{-4})$, we have
\[
 \sum_e\lambda_{ef}\le p_f,\qquad
 \sum_e\left|p_e w_y(e)-\sum_f\lambda_{ef}w_y(f)\right|\le B_y,\qquad
 \mathbb E D_y(P)\le B_y
\]
for all $f,y$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:A.1} from Proposition~\ref{thm:A.3}]
Put $E_1=\{e:p_e\ge1/2\}$, $E_0=E\setminus E_1$.
In order, compute $\rho_f=\sum_{e\in E_1}\lambda_{ef}g_e$ from previous edges.
On $E_1$ choose $\chi_f$ opposite to $\rho_f$ (either sign in a tie) and set
$g_f=(\chi_f+\rho_f)/p_f$. On $E_0$ provisionally use $-\rho_f$.
Inductively $|\rho_f|\le2p_f$, so $|\chi_f+\rho_f|\le1$ and $|g_f|\le2$
on $E_1$, while $|\rho_f|\le1$ on $E_0$. The provisional cut sum is
\[
              \sum_{e\in E_1}g_e\left(p_e w_y(e)-\sum_f\lambda_{ef}w_y(f)\right),
\]
of magnitude at most $2B_y$.

Let $(P_i,h_i)$ have probabilities $a_i$. For $f\in E_0$ write
$\ell_f=1-p_f>1/2$ and, with $e_f$ the coordinate vector, put
\[
 v_f=\bigoplus_i\frac{\sqrt{a_i}(1-h_{if})}{\ell_f}P_i e_f.
\]
Compatibility gives $\|v_f\|^2\le\tau/\ell_f\le2\tau$. Dropping the projections
can only increase norms, so
$\|\sum_{f\in E_0}b_f v_f\|^2\le\sum_{f\in E_0}b_f^2/\ell_f\le2\|b\|^2$.
Thus $\sum_{f\in E_0}v_fv_f^\top\preceq2I$.

Choose $u_i$ attaining $D_y(P_i)$ and set $x_y=\bigoplus_i\sqrt{a_i}\,u_i$.
Each nonzero entry off the cut costs one unit of error, so $\|x_y\|^2\le|W_y|+B_y$.
Since $P_i u_i=u_i$, $\langle v_f,x_y\rangle$ is the conditional mean of $u_i(f)$
given $h_{if}=0$. Squaring is $2$-Lipschitz on $[-1,1]$ and the errors are integral.
Hence
\begin{equation}
 \sum_{f\in E_0}|\langle v_f,x_y\rangle^2-w_y(f)|
 \le\sum_{f\in E_0}\frac2{\ell_f}\sum_i a_i |u_i(f)-z_y(f)|^2\le4B_y. \label{eq:79}
\end{equation}

Independently place $v_f/\sqrt2$ in the first of two orthogonal copies with probability
$(1-\rho_f)/2$ and in the second otherwise. The expected sum of outer products is
at most the identity. Complete it to the identity with deterministic vectors, splitting
spectral terms so that all squared norms are at most $\tau$.
By Marcus, Spielman and Srivastava \cite[Theorem 1.4]{MSS15} some outcome has sum
at most $(1+\sqrt\tau)^2 I$. Set $\chi_f=1$ in the first copy and $-1$ in the second.
The two blocks deviate from their expectations by opposite matrices, giving
\[
 \left\|\sum_{f\in E_0}(\chi_f+\rho_f)v_f v_f^\top\right\|_{\rm op}
                  \le4(2\sqrt\tau+\tau)\le9\delta .
\]
Testing on $x_y$ and using \eqref{eq:79}, the change is at most $9\delta(|W_y|+B_y)+8B_y$.
Adding $2B_y$ gives at most $\varepsilon |W_y|+11Lr_y$.
\end{proof}

\subsection{Two estimates for finite metrics}\label{sec:A.3}
Both estimates use the same potential. For terminals in a finite metric space $(X,d)$
take the minimum length of a tree connecting them, allowing all points of $X$ as
extra vertices. The potential starts at zero and can only increase when we add terminals
or increase distances. All scale families below are finite and dyadic.

\begin{lemma}[Crowded points]\label{thm:A.4}
Suppose $(X,d)$ has a spanning tree of length $R$ and $0<\alpha\le1$.
At scale $h$ let $Q_h$ be $\alpha h$-separated. A point of $Q_h$ is crowded if
its closed $5h$-ball contains at least $B=\lceil1000/\alpha\rceil$ points of $Q_h$.
Then
\[
          \sum_h h\,|\{q\in Q_h:q\text{ is crowded}\}|
           =O\bigl(\alpha^{-1}\log(2/\alpha)\bigr)R.
\]
\end{lemma}
\begin{proof}
Take maximal crowded centers at distances greater than $10h$. Their disjoint $5h$-balls
in $Q_h$ form clusters. Assign remaining crowded points to centers within $10h$.
Every cluster has diameter at most $20h$ and size at least $B$.

Separate exponents modulo $a=\lceil\log_2(2B)\rceil$. Within each class add cluster
points as terminals from large scales to small. With $n$ old terminals and $m$ clusters
of total size $N$ (including repeats from earlier scales), the increase is at least
\begin{equation}
                       \alpha hN/3-48h(m+n). \label{eq:80}
\end{equation}
Indeed, in an optimal enlarged tree viewed as line segments, the $N$ balls of radius
$\alpha h/3$ around current points are disjoint, each containing that much length.
Contract the balls, identify centers in each cluster, and prune to a tree connecting
the old terminals. Take the empty tree if there are none. The surviving cluster
vertices have total degree at most $2m+n$, since all leaves are old terminals.
Restore the path to a ball center for each cluster incidence and each old terminal
in a ball. Join the required centers in each cluster by a star. This uses at most
$2m+2n$ paths of length at most $\alpha h/3$ and as many edges of length at most
$20h$. Suppress subdivision points. We have recovered a tree for the old terminals
at the cost claimed in \eqref{eq:80}.

Within a class $m\le N/B$ and $\sum_h h n_h\le(2^a-1)^{-1}\sum_h hN_h$,
by charging each old terminal to its first appearance. Thus
\[
 R\ge\left(\frac\alpha3-\frac{48}B-\frac{48}{2^a-1}\right)\sum_h hN_h
       \ge\frac\alpha5\sum_h hN_h .
\]
Sum over the $a$ classes.
\end{proof}

\begin{lemma}[Packing increases in distance]\label{thm:A.5}
Suppose $(X,d)$ has a spanning tree of length $R$, and metrics satisfy
\[
         d\le D_h^-\le D_h^+\le2d,\qquad D_h^+\le D_{h'}^-\quad(h>h').
\]
Let $0<\beta\le1$. At scale $h$ take pairs $xy\in E_h$ with $h\le d(x,y)\le2h$
and $D_h^+(x,y)-D_h^-(x,y)\ge\beta h$. If endpoints of distinct pairs at the
same scale are at $d$-distance at least $20h$, then $\sum_h h|E_h|\le100R/\beta$.
\end{lemma}
\begin{proof}
Separate exponents modulo four. Within each class go from large to small, adding
all pair endpoints as terminals and passing from $D^-=D_h^-$ to $D^+=D_h^+$.
For $n$ old terminals, $N=|E_h|$ and $r=\beta h/8$, we claim an increase of at least
\begin{equation}
                             r(N-2n). \label{eq:81}
\end{equation}

Take an optimal new tree. If $n=0$, the first $r$ units on the path of each pair
are disjoint and suffice. Otherwise prune to the subtree $T$ joining the old terminals
and project each endpoint to its nearest vertex of $T$. Whenever one endpoint
loses at least $r$ on projection, pruning saves $r$ on a segment disjoint from the
others. Mark the old terminals and branch vertices of $T$, at most $2n$ vertices.
Ignore remaining pairs with a projection within tree distance $5h$ of a mark.
Each mark excludes at most one pair since $2(5h+r)<20h$.

For any surviving pair $xy$ its projections $a,b$ are distinct degree-two vertices.
Insert $ab$ at cost $D^-(a,b)\le D^-(x,y)+2r\le4h+2r$.
On the previous path from $a$ to $b$, delete the initial segment up to $b$ or the first
vertex at distance at least $5h$, whichever comes first. Its interior has degree two
and is unmarked, so can be deleted too. Indeed, projections of different surviving
pairs are separated by at least $20h-2r$ in the original tree. Thus no earlier
shortcut can start in this initial open $5h$ neighborhood, nor can another projection
be deleted. This justifies performing the replacements successively.

Deleting at least $5h$ saves $h-2r\ge r$. Otherwise the entire old path was removed,
of length at least $D^+(x,y)-2r$, saving $\beta h-4r\ge r$. Repricing the original
edges at $D^-$ can only help. This proves \eqref{eq:81}.

The potential never exceeds $2R$. Each pair adds at most two terminals and the
smaller scales in its class sum to at most $h/15$. Hence
$2R\ge(\beta/8)(1-4/15)\sum_h h|E_h|$ in that class. Summing proves the bound.
\end{proof}

\subsection{Choosing one order and a distribution of projections}\label{sec:A.4}

\begin{proof}[Proof of Proposition~\ref{thm:A.3}]
Assume $n=|E|\ge1$. We first respond to a distribution of tests. That distribution
itself determines the edge order. At the end we choose it so that the response works
against every test in this one order.

\paragraph{The tests.}
For a single response $(P,h,\lambda)$ take the two kinds of tests
\[
     \sum_e s_e\left(h_e w_y(e)-\sum_f\lambda_{ef} w_y(f)\right),
     \qquad D_y(P),
\]
where $y$ is nonconstant and $s\in\{-1,1\}^E$. Subtract $\delta |W_y|$ from either
test and divide by $r_y$ to get its \emph{payoff}. For a probability vector $x$ on
these tests, denote the probabilities divided by their respective $r_y$ by $\mu_{y,s}$
and $q_y$. Set $\nu_y=q_y+\sum_s\mu_{y,s}$, so $\sum_y\nu_y r_y=1$.
Write
\[
 d(u,v)=\sum_y\nu_y |y(u)-y(v)|,\quad d_e=d(u,v)\ (e=uv),\quad
 a_{ef}=\sum_{y,s}\mu_{y,s}s_e w_y(f),\quad m_e=a_{ee}.
\]
Then $|a_{ef}|\le d_f\le1$ and $\sum_e d_e=\sum_y\nu_y|W_y|$.

Identify points at zero distance. This metric has a spanning tree of length at most two.
Indeed, $\sum_{\{u,v\}}c_{uv}d(u,v)=1$. If the graph of pairs at distance less than $t$
has $j>1$ components, their cuts give total weight at least $j/2$ between components.
Kruskal's tree has $j-1$ edges of length at least $t$. Integrating in $t$ gives the claim.

\paragraph{Ordering the edges.}
Order edges by decreasing $d_e$, breaking ties arbitrarily.
In column $f$ either transfer nothing or choose one $e$ and put
\[
            \lambda_{ef}=h_f\phi(d_e,d_f),\qquad
            \phi(u,v)=\min\{1,\max\{0,n(u-2v)\}\}.
\]
All other entries vanish. Each fixed choice depends continuously on $x$ and transfers
strictly forward. Optimizing columns reduces the contribution of the first kind of test,
before subtracting the allowance, to $\sum_f h_f(m_f-b_f)$, where
$b_f=\max\{0,\max_e\phi(d_e,d_f)a_{ef}\}$. Edges of length below $1/n$ cost at most
one in total. Set $\beta=\delta/2$. Among the other edges, those costing more than
$\beta d_f$ must belong to
\[
           \mathcal D=\{f:d_f\ge1/n,\ m_f-b_f>\beta d_f\}.
\]
We will project onto a space spanned by ternary vectors so that
\begin{equation}
       \sum_{\substack{f\in\mathcal D\\P_{ff}>\tau}}d_f
                +\sum_y q_y D_y(P)\le\frac{\delta}4\sum_e d_e+O(\varepsilon^{-4}).
       \label{eq:82}
\end{equation}

\paragraph{The projection.}
At each dyadic scale $h$ take $\mathcal D_h=\{f\in\mathcal D:h\le d_f<2h\}$.
For $\alpha=\delta/16$ map vertices by $\pi_h$ to a maximal $\alpha h$-separated
set $Q_h$, moving each by at most $\alpha h$.
On $\mathcal D_h$ project onto the gradients
\[
             \big(t(\pi_h(u))-t(\pi_h(v))\big)_{uv\in\mathcal D_h},
                         \qquad t:Q_h\to\mathbb R.
\]
Take the direct sum over scales and the identity elsewhere. Coordinate potentials
give ternary spanning vectors. For positive-mass $y$ use $t=y|_{Q_h}$ at each
scale and $z_y$ elsewhere. On $uv\in\mathcal D_h$ its squared error averaged with
weights $q_y$ is at most
$2d(u,\pi_h(u))+2d(v,\pi_h(v))\le4\alpha h$.
This pays for the second sum of \eqref{eq:82}.

Put $F_h=\{f\in\mathcal D_h:P_{ff}>\tau\}$. For $J\subseteq F_h$ let $N_h(J)$
be its mapped endpoints. The principal submatrix $P_{JJ}$ is a positive contraction
with image in the restricted gradient space. Thus
\begin{equation}
            \tau |J|\le\operatorname{tr} P_{JJ}\le\operatorname{rank}P_{JJ}
                           \le |N_h(J)|. \label{eq:83}
\end{equation}
Call a net point crowded if at least $B=\lceil8000/\alpha\rceil$ net points lie
within $40h$. Lemma~\ref{thm:A.4} at scales $8h$ with parameter $\alpha/8$, followed by \eqref{eq:83},
bounds the total length of edges of $F_h$ with both images crowded by
$O(\log(2/\alpha)/(\tau\alpha))$ over all scales.

From the other edges repeatedly select one and delete it and all edges with an
endpoint within $20h$ of one of its endpoints. All deleted images lie within $40h$
of a noncrowded image of the chosen edge, as the edges have length at most $2h$.
By \eqref{eq:83} at most $B/\tau$ edges are deleted per selection. Call the selected pairs $E_h$.

\paragraph{Charging the selected pairs.}
For $T\subseteq E$ define the pointwise maximum
\[
 L_e(u,v)=\sum_{y,s}\mu_{y,s}s_e |y(u)-y(v)|,\qquad
 D_T=\max\bigl(\{d\}\cup\{d+L_e:e\in T\}\bigr).
\]
Each $d+L_e$ is a nonnegative sum of cut metrics since its coefficients are
$q_y+\sum_s\mu_{y,s}(1+s_e)$. Thus $d\le D_T\le2d$ and $D_T$ increases with $T$.

Split scale exponents modulo three. Within each class let $T$ contain the pairs
already selected at larger scales and take $D_h^-=D_T$, $D_h^+=D_{T\cup E_h}$.
If $f=uv\in E_h$ and $e\in T$, then $d_e\ge8h>4d_f$ and $d_f\ge1/n$, so
$\phi(d_e,d_f)=1$. Consequently $L_e(u,v)=a_{ef}\le b_f$, whereas
$L_f(u,v)=m_f>b_f+\beta d_f$. Hence $D_h^+(u,v)-D_h^-(u,v)\ge\beta h$.
Lemma~\ref{thm:A.5} gives $\sum_h h|E_h|=O(1/\beta)$. Including crowded edges, the total is
$O(\log(2/\alpha)/(\tau\alpha)+B/(\tau\beta))=O(\varepsilon^{-4})$, proving \eqref{eq:82}.

\paragraph{One order for all tests.}
There are finitely many rules $a$ consisting of a projection onto a space spanned by
ternary vectors, a compatible marking and a choice in each transfer column.
Write $v_{ia}(x)$ for the payoff of test $i$ under rule $a$ at $x$.
It is continuous even at ties. Marking exactly the edges with $P_{ff}>\tau$
and choosing the best columns gives, by \eqref{eq:82},
\begin{align}
   \min_a V_a(x)&\le C\varepsilon^{-4},\notag\\
   V_a(x)&=\sum_i x_i v_{ia}(x)
      =\sum_e h_e m_e-\sum_{e,f}a_{ef}\lambda_{ef}
        +\sum_y q_y D_y(P)-\delta\sum_e d_e. \label{eq:84}
\end{align}
Indeed the short edges cost at most one and the remaining allowance absorbs
$(\beta+\delta/4)\sum_e d_e$.

Put $L=C\varepsilon^{-4}+1$. Mix the rules with probabilities proportional to
$(L-V_a(x))_+$. Their sum before normalization is positive by \eqref{eq:84}. The resulting
expected payoffs $v_i(x)$ are continuous and $\sum_i x_i v_i(x)<L$.
By Brouwer's theorem the simplex map
\[
              x_i\longmapsto
              \frac{x_i+(v_i(x)-L)_+}{1+\sum_j(v_j(x)-L)_+}
\]
has a fixed point. If the denominator exceeded one there, every $i$ with $x_i>0$
would satisfy $v_i(x)>L$, contrary to the average bound. Thus all payoffs are at
most $L$. Fix this order and average the transfer matrices. They remain strictly
forward with column sums at most $\mathbb E h_f$. Undo the normalization and maximize
over $s$ to obtain the absolute values. Constant labelings give zero throughout.
\end{proof}

\end{document}